\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{wireblue}{HTML}{1A4B7C}
\definecolor{pinred}{HTML}{B8432E}
\definecolor{tealink}{HTML}{1A6F63}
\definecolor{tealfill}{HTML}{E7F4F1}
\definecolor{amberink}{HTML}{9C5E0C}
\definecolor{amberfill}{HTML}{FBF1DC}
\definecolor{slatefill}{HTML}{EEF2F6}
\definecolor{plumink}{HTML}{65337A}

\newcommand{\papertitle}{Infinite and Macroscopic Cycles in Random Interchange\\[0.14em]
  in Dimensions Three and Four}
\newcommand{\pdfpapertitle}{Infinite and Macroscopic Cycles in Random Interchange in Dimensions Three and Four}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 23, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Existence of infinite cycles and macroscopic torus cycles in unweighted random interchange in dimensions three and four},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.55\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.22\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.45\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}

\numberwithin{equation}{section}
\newtheoremstyle{interchangethm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{interchangerem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{interchangethm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{interchangerem}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{definition}[theorem]{Definition}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.8\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{9mm}%
    \setlength{\rightmargin}{9mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.06}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.75\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\Nat}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Prb}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\1}{\mathbf 1}
\newcommand{\ee}{\mathrm e}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Orb}{\operatorname{Orb}}
\newcommand{\pmass}{\operatorname{pairMass}}
\newcommand{\pprob}{\operatorname{pairProb}}
\newcommand{\cE}{\mathcal E}
\newcommand{\cH}{\mathcal H}
\newcommand{\cR}{\mathcal R}
\newcommand{\cF}{\mathcal F}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{14.6pt}{19.4pt}\selectfont\papertitle\par}
  \vspace{0.75\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.16\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.20\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
We prove the existence of infinite cycles and macroscopic torus cycles for the unweighted random interchange process (random stirring) on the integer lattice $\Z^d$ in dimensions $d = 3$ and $d = 4$. Starting from the identity permutation, each undirected nearest-neighbor edge carries an independent rate-one Poisson clock, and every ring exchanges the labels at its endpoints without reweighting by cycle counts. Fixing a real time $s > 0$, we freeze the resulting random permutation $\pi_s$ and iterate that single realization without resampling the clocks. For each $d \in \{3, 4\}$, we establish a finite threshold $s_0(d) > 0$ such that for every real time $s \ge s_0(d)$,
\[
  0 < \liminf_{N \to \infty} \E_{N,s}\!\left[\sum_C \left(\frac{\abs{C}}{N^d}\right)^2\right]
    \le \Prb_{\Z^d, s}\bigl(\forall n \ge 1,\ \pi_s^n(0) \ne 0\bigr),
\]
where $N$ runs over all integers $N \ge 3$, each distinct cycle $C$ on the periodic torus $(\Z / N\Z)^d$ is counted once (including fixed points), and the finite-volume expectation equals the probability that two independent uniformly chosen torus vertices lie in the same cycle. In particular, at every fixed $s \ge s_0(d)$, the origin lies on an infinite cycle with strictly positive probability, and the largest cycle on $(\Z / N\Z)^d$ occupies a positive fraction of the volume with probability bounded below uniformly for all sufficiently large tori. A switch-port coupling reduces simultaneous pin avoidance to a one-point return bound; a conditioned harmonic equation and a multiscale energy estimate over sparse obstacles in dimensions three and four then yield a lower bound uniform in the torus volume, which transfers to $\Z^d$. Together with the companion two-dimensional absence theorem and the theorem of Elboim and Sly for $d \ge 5$, this gives a proof of the large-time dimensional dichotomy for infinite cycles on $\Z^d$. The model construction, finite-to-infinite transfer, and main existence theorems are formally verified from first principles in Lean~4.36.0.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

In the random interchange process, also known as random stirring, every undirected nearest-neighbor edge of a graph carries an independent rate-one Poisson clock, and each ring exchanges the labels at its endpoints. Originating in Harris's graphical construction of symmetric exclusion~\cite{Harris} and Powers's random walk on the permutation group~\cite{Powers}, the process entered quantum statistical mechanics through T\'oth's representation of the spin-$1/2$ Heisenberg ferromagnet at zero field~\cite{T93}, which weights each realization by $2^{\#\text{cycles}}$ in the spirit of Feynman's exchange-cycle theory of the $\lambda$-transition~\cite{Feynman1953}. Here we start from the identity permutation and assign every cycle weight one, corresponding to the unweighted pure-transposition case of Ueltschi's random loop model~\cite{Ueltschi}.

Fix a real time $s > 0$ and compose the swaps on $\Z^d$ in chronological order up to time $s$ to obtain the random permutation $\pi_s$. Repeating this same clock record with period $s$ defines the cyclic time random walk of T\'oth~\cite{T93} and Angel~\cite[Proposition~7]{Angel}, whose position at time $ns$ is $\pi_s^n(x)$; a vertex $x$ lies on an infinite cycle precisely when this walk never returns to $x$ at a positive multiple of $s$. On a finite periodic torus $(\Z / N\Z)^d$, the analogous macroscopic question asks whether cycles of order $N^d$ occur with probability bounded away from zero as $N \to \infty$ at fixed $s$.

For sufficiently small $s$, the active edges that ring by time $s$ form subcritical Bernoulli percolation with parameter $1 - \ee^{-s}$ on any bounded-degree graph~\cite{Angel,GUW}. Since each cycle stays within a single active component, this rules out infinite cycles on $\Z$ at every finite time. On $\Z^d$ ($d \ge 2$), there is even a strictly supercritical percolation window in which the cycle length at the origin still has an exponential tail~\cite[Corollary~2.2]{Muehlbacher}; see also Betz, Klippel and Kraft~\cite{BKK} for a quantitative comparison of loop and bond percolation.

On the complete graph, results above the giant-component threshold include polynomial lower bounds on cycle lengths~\cite[Theorem~5]{BD} and the emergence of macroscopic cycles~\cite{Schramm,Berestycki}. Above the threshold on the Hamming graph $K_n\square K_n$, Mi\l o\'s and \c{S}eng\"ul~\cite{MS} obtained cycles of length at least $n^{2-\varepsilon}$ for any fixed $\varepsilon>0$. Adamczak, Kotowski and Mi\l o\'s~\cite{AKM} improved this to order $n^2$. On the hypercube, Koteck\'y, Mi\l o\'s and Ueltschi~\cite{KMU} proved the emergence of cycles of diverging length. Using the comparison of Alon and Kozma~\cite{AKOct}, Hermon and Salez~\cite{HS} obtained macroscopic cycles in bounded time at unit edge rates. Time-averaged bounds hold for macroscopic cycles on random regular graphs of degree greater than four~\cite[Theorem~2]{Poudevigne} and for macroscopic loop supports on more general sparse random graphs~\cite[Theorem~2.2]{Klippel}. On regular trees of sufficiently large degree, infinite cycles appear above a sharp critical time~\cite{Angel,Hammond2013,Hammond2015}.

On $\Z^d$, T\'oth's conjecture as stated by Elboim and Sly~\cite[p.~1]{ES} predicts only finite cycles in two dimensions and infinite cycles at sufficiently large fixed times for $d\ge3$. The companion paper~\cite{Misaki2D} proves the two-dimensional assertion and the disappearance of macroscopic torus cycles, settling the square-lattice case of Angel's Conjecture~9~\cite{Angel} and Conjecture~1(i) of Ioffe and T\'oth~\cite{IT}. For $d\ge5$, Elboim and Sly~\cite[Theorem~1]{ES} proved almost-sure existence of infinite cycles at sufficiently large fixed times by a multiscale analysis of the cyclic time random walk. Armstrong and Bou-Rabee~\cite{AB2026} formalized this result in Lean.

A December 2026 preprint by the AI agents of the SauersML project~\cite[Theorem~1]{SauersML} states the infinite-volume existence result for every $d \ge 3$ by estimating the probability that a cycle reaches the boundary of a cube, which by itself gives no lower bound on cycle lengths proportional to the volume on periodic tori. On periodic tori, Barp et al.~\cite{BBBU} found numerical evidence for macroscopic cycles in three dimensions. Here, for $d \in \{3, 4\}$ and every sufficiently large fixed $s$, we prove that two independent uniformly chosen torus sites belong to the same cycle with probability bounded uniformly away from zero for all sufficiently large integer side lengths, and then transfer this bound to $\Z^d$.

\subsection{Main results}\label{subsec:main-results}

To formulate both the finite-volume and infinite-volume statements on a single probability space, Section~\ref{sec:clocks} partitions $[0, s]$ into $M_s = \lceil 16s \rceil + 1$ independent equal time layers under a product law $\Prb_{d,s}$ on $\Z^d$. For each integer $L \ge 0$, let $N = L + 3 \ge 3$ and let $V_{d,L} \subset \Z^d$ denote the centered integer box of side length $N$ and volume $V = N^d$, equipped with periodic wraparound across its boundary so that it forms a simple $2d$-regular torus graph with $d N^d$ undirected nearest-neighbor bonds. Applying the realized torus swaps in chronological order produces a bijection $\pi_{s,L}$ on $\Z^d$ fixing $\Z^d \setminus V_{d,L}$, while the eventual coordinatewise limit as $L \to \infty$ (setting $\pi_s(x) = x$ at any site $x$ that fails to stabilize) defines $\pi_s : \Z^d \to \Z^d$.

For any map $\pi : X \to X$, site $x \in X$, and cutoff $a \in \Nat$, write $\mathrm{Long}(\pi, x, a)$ for the condition that $\pi^{i+1}(x) \ne x$ for all $0 \le i < a$, and $\mathrm{Inf}(\pi, x)$ for the condition that $\pi^n(x) \ne x$ for all integers $n \ge 1$. On a finite set $V \subset X$, write $\Orb_V(\pi, x) = \{y \in V : \exists n \in \Nat,\ \pi^n(x) = y\}$ and define the two-point cycle-sharing fraction
\begin{equation}\label{eq:pairmass-def}
  \pmass(V, \pi) = \frac{1}{\abs{V}^2} \sum_{x \in V} \abs{\Orb_V(\pi, x)},
\end{equation}
with the convention $\pmass(\varnothing, \pi) = 0$. We set
\[
  p_{d,s,L}(a) = \Prb_{d,s}\bigl(\mathrm{Long}(\pi_{s,L}, 0, a)\bigr), \qquad
  p_{d,s}(a) = \Prb_{d,s}\bigl(\mathrm{Long}(\pi_s, 0, a)\bigr),
\]
\[
  \theta(d, s) = \Prb_{d,s}\bigl(\mathrm{Inf}(\pi_s, 0)\bigr), \qquad
  \pprob(d, s, L) = \E_{d,s}\bigl[\pmass(V_{d,L}, \pi_{s,L})\bigr].
\]
When $V$ is nonempty and $\pi$ is a bijection preserving $V$, each distinct cycle $C \subseteq V$ of $\pi$ (including fixed points) contributes $\abs{C}^2$ to the numerator of~\eqref{eq:pairmass-def}, so $\pmass(V, \pi) = \sum_C (\abs{C}/\abs{V})^2$ equals the probability that two independent uniformly chosen vertices of $V$ belong to the same cycle. Barp et al.~\cite[Eq.~(3.4)]{BBBU} used this second moment to estimate the macroscopic mass under a Poisson--Dirichlet hypothesis. The lower bound below uses only the two-site interpretation.

\begin{theorem}[Infinite and macroscopic cycles in dimensions three and four]\label{thm:main}
Let $d \in \{3, 4\}$. There exists a finite threshold $s_0(d) > 0$ such that for every real time $s \ge s_0(d)$ the following statements hold:
\begin{enumerate}
  \item \emph{Infinite-volume construction.} The measure $\Prb_{d,s}$ is a probability measure whose total bond ring counts over $[0, s]$ are independent Poisson random variables of mean $s$ and whose chronological edge word on every finite edge set $F$ obeys the exact law $\Prb_{d,s}(w) = \ee^{-\abs{F}s} s^{\abs{w}} / \abs{w}!$. Each coordinate $\omega \mapsto \pi_s(\omega)(x)$ is measurable, and on a full-measure event (which may depend on $s$) the map $\pi_s$ is bijective, acts layer by layer by local chronological transpositions on finite closed sets, and satisfies
  \[
    \forall x \in \Z^d,\ \forall n \in \Nat,\ \exists L_0\ \forall L \ge L_0, \qquad
    \pi_{s,L}^{\,n}(x) = \pi_s^{\,n}(x).
  \]
  \item \emph{Return-tail limits.} At each fixed cutoff $a \in \Nat$, the finite-torus return tail converges along all integer side lengths $N = L + 3$ to the lattice return tail, and the lattice return tail converges to $\theta(d, s)$ as $a \to \infty$:
  \[
    \lim_{L \to \infty} p_{d,s,L}(a) = p_{d,s}(a), \qquad
    \lim_{a \to \infty} p_{d,s}(a) = \theta(d, s).
  \]
  \item \emph{Positivity of macroscopic and infinite cycles.} Both the lower limit of the finite-torus pair probability over all integer side lengths $N = L + 3 \ge 3$ and the infinite-cycle probability at the origin are strictly positive:
  \begin{equation}\label{eq:main-chain}
    0 < \liminf_{L \to \infty} \E_{d,s}\!\left[\sum_C \left(\frac{\abs{C}}{(L+3)^d}\right)^2\right]
      = \liminf_{L \to \infty} \pprob(d, s, L) \le \theta(d, s).
  \end{equation}
\end{enumerate}
\end{theorem}

In fact, our proof produces a single volume- and dimension-independent parameter profile valid for both $d = 3$ and $d = 4$, yielding a common threshold $s_0 = 8u > 0$ and a single positive constant $c_0 = (2\nu_0)^{-1} > 0$ such that for every $s \ge s_0$ and all sufficiently large $L$, $\pprob(d, s, L) \ge c_0$ (Proposition~\ref{prop:mesh-limit} and Section~\ref{sec:assembly}). The transfer inequality $\liminf_{L \to \infty} \pprob(d, s, L) \le \theta(d, s)$ holds for all $1 \le d \le 4$ and all $s > 0$ (Proposition~\ref{prop:transfer}), while the construction and tail-limit assertions hold for all $d \le 4$ and $s > 0$ (Propositions~\ref{prop:clock-law} and~\ref{prop:stabilization}).

A direct consequence of~\eqref{eq:main-chain} addresses the first-rank cycle fraction on growing tori. For each realization $\pi_{s,L}$ on $V_{d,L}$, write
\[
  P_{d,s,L}^{(1)} = \max_{x \in V_{d,L}} \frac{\abs{\Orb_{V_{d,L}}(\pi_{s,L}, x)}}{(L+3)^d}
\]
for the fraction of torus sites contained in the largest cycle.

\begin{corollary}[Macroscopic largest cycle]\label{cor:largest}
Let $d \in \{3, 4\}$ and let $s_0(d) > 0$ be as in Theorem~\ref{thm:main}. For every real $s \ge s_0(d)$, setting $a = \liminf_{L \to \infty} \pprob(d, s, L) > 0$, we have for every $\varepsilon \in (0, a/4]$,
\[
  \liminf_{L \to \infty} \Prb_{d,s}\bigl(P_{d,s,L}^{(1)} \ge \varepsilon\bigr) \ge \frac{a}{4}.
\]
\end{corollary}

For $d \in \{3, 4\}$, Corollary~\ref{cor:largest} gives the $i = 1$ conclusion of Ioffe and T\'oth~\cite[Sec.~1.6, Conjecture~1(ii)]{IT} for all sufficiently large $s$, whereas the full conjecture asks for the same conclusion at every fixed rank throughout the supercritical phase.

\begin{remark}[Scope of the results]\label{rem:scope}
The threshold $s_0(d)$ constructed in Lemma~\ref{lem:profile} is explicit in principle but astronomical, and we make no attempt to optimize it. Our theorems do not assert the existence or uniqueness of a critical time $s_c(d)$, a zero-one law for the event that an infinite cycle exists somewhere on $\Z^d$, large-time asymptotics for $\theta(d, s)$, bounds on higher-ranked cycle fractions ($i \ge 2$), convergence to a Poisson--Dirichlet law, or cycle-winding estimates. Moreover, the argument addresses unweighted random interchange (cycle weight one) directly and does not assume any result for the cycle-weighted random loop model.
\end{remark}

\subsection{Structure of the proof}\label{subsec:overview}

By Proposition~\ref{prop:transfer}, the infinite-cycle density $\theta(d, s)$ bounds $\liminf_{L \to \infty} \pprob(d, s, L)$ from above. The heart of the proof is therefore a volume-independent lower bound on $\pprob(d, s, L)$ at fixed $s \ge s_0$ for all sufficiently large integer side lengths $N = L + 3$.

The proof draws on the pin-set induction, exposure of unpinned cycles, sparse obstacles, and two-end dissipation framework developed in OpenAI's work on the quantum Heisenberg ferromagnet~\cite[Secs.~3--7]{OpenAI2026}, where each cycle avoiding the pins carries weight two, as well as the related three-dimensional torus construction representing a weak field by random pins~\cite[Sec.~3]{OpenAISphere}. Here the clock law is unweighted and independent of all pins, and we reduce the mean pin count to a constant independent of the volume, proving every estimate directly for this law. Five linked mechanisms carry the argument from a finite discrete-time circuit to Theorem~\ref{thm:main}, as summarized in Figure~\ref{fig:overview}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\node[anchor=north west,font=\footnotesize\bfseries,text=linknavy,inner sep=0pt]
  at (0.05,10.02) {(a) Circuit and switch-port coupling};

\begin{scope}
  \clip (0.05,4.55) rectangle (7.25,9.65);
  \fill[white] (0.05,4.55) rectangle (7.25,9.65);

  \node[anchor=west,font=\fontsize{6.3pt}{7.4pt}\selectfont\bfseries,text=wireblue]
    at (0.22,9.32) {Discrete period ($J_h$ sweeps over $d N^d$ bonds)};

  \draw[pinred,densely dashed,line width=0.8pt] (0.98,7.08) -- (0.98,9.02);
  \draw[pinred,densely dashed,line width=0.8pt] (6.48,7.08) -- (6.48,9.02);
  \node[font=\fontsize{5.8pt}{6.8pt}\selectfont,text=pinred,anchor=north]
    at (0.98,7.06) {phase $0$};
  \node[font=\fontsize{5.8pt}{6.8pt}\selectfont,text=pinred,anchor=north]
    at (6.48,7.06) {wrap to $0$};

  \foreach \yy in {8.85, 8.33, 7.81, 7.29} {
    \draw[wireblue!75,line width=0.85pt] (0.72,\yy) -- (6.85,\yy);
  }

  \fill[white] (1.92,8.24) rectangle (2.38,8.94);
  \draw[wireblue,line width=1.1pt] (1.92,8.85) -- (2.38,8.33);
  \draw[wireblue,line width=1.1pt] (1.92,8.33) -- (2.38,8.85);
  \fill[white] (3.42,7.72) rectangle (3.88,8.42);
  \draw[wireblue,line width=1.1pt] (3.42,8.33) -- (3.88,7.81);
  \draw[wireblue,line width=1.1pt] (3.42,7.81) -- (3.88,8.33);
  \fill[white] (4.92,7.20) rectangle (5.38,7.90);
  \draw[wireblue,line width=1.1pt] (4.92,7.81) -- (5.38,7.29);
  \draw[wireblue,line width=1.1pt] (4.92,7.29) -- (5.38,7.81);

  \fill[pinred] (0.98,8.85) circle (2.2pt);
  \fill[pinred] (0.98,7.81) circle (2.2pt);
  \fill[tealink] (0.98,8.33) circle (2.2pt);
  \node[font=\fontsize{5.7pt}{6.6pt}\selectfont,text=pinred,anchor=east] at (0.64,8.85) {$T$};
  \node[font=\fontsize{5.7pt}{6.6pt}\selectfont,text=tealink,anchor=east] at (0.64,8.33) {$\mathcal R_\nu$};
  \node[font=\fontsize{5.7pt}{6.6pt}\selectfont,text=pinred,anchor=east] at (0.64,7.81) {$T$};

  \node[font=\fontsize{5.7pt}{6.6pt}\selectfont,text=subgray,fill=white,inner sep=1pt]
    at (3.65,8.98) {swap prob.\ $\lambda_h = 1 - \ee^{-s/J_h}$};

  \draw[subgray!35,line width=0.5pt] (0.20,6.68) -- (7.10,6.68);

  \node[anchor=west,font=\fontsize{6.3pt}{7.4pt}\selectfont\bfseries,text=tealink]
    at (0.22,6.40) {Switch-port gadget for random pins (Thm.~\ref{thm:random-power})};

  \draw[wireblue,line width=0.95pt,->] (0.30,5.68) -- (1.36,5.68);
  \node[font=\fontsize{5.8pt}{6.8pt}\selectfont,text=wireblue,above=1pt] at (0.83,5.68) {$\mathrm{core}(x)$};
  \draw[wireblue!80,fill=slatefill,rounded corners=1.5pt,line width=0.6pt]
    (1.39,5.42) rectangle (2.11,5.94);
  \node[font=\fontsize{6.2pt}{7.0pt}\selectfont\bfseries,text=wireblue] at (1.75,5.68) {$\pi$};

  \draw[wireblue,line width=0.95pt,->] (2.11,5.68) -- (3.16,5.68);
  \node[font=\fontsize{5.8pt}{6.8pt}\selectfont,text=wireblue,above=1pt] at (2.64,5.68) {$\mathrm{mid}(y)$};

  \draw[tealink,fill=tealfill,rounded corners=1.5pt,line width=0.7pt]
    (3.19,5.08) rectangle (4.26,6.04);
  \node[font=\fontsize{5.8pt}{6.8pt}\selectfont\bfseries,text=tealink,align=center]
    at (3.725,5.56) {switch\\[-1pt]$r(y)$};

  \draw[wireblue,line width=0.9pt,->] (4.26,5.82) -- (5.52,5.82);
  \node[font=\fontsize{5.6pt}{6.6pt}\selectfont,text=wireblue,anchor=west] at (4.34,5.98) {$r(y)=0$};
  \node[font=\fontsize{5.8pt}{6.8pt}\selectfont,text=wireblue,anchor=west] at (5.56,5.82) {$\mathrm{core}(y)$};

  \draw[pinred,line width=0.9pt,->] (4.26,5.28) -- (5.52,5.28);
  \node[font=\fontsize{5.6pt}{6.6pt}\selectfont,text=pinred,anchor=west] at (4.34,5.10) {$r(y)=1$};
  \fill[pinred] (5.52,5.28) circle (2.2pt);
  \node[font=\fontsize{5.8pt}{6.8pt}\selectfont,text=pinred,anchor=west] at (5.58,5.28) {$\mathrm{port}(y)$};

  \draw[pinred!70,densely dotted,line width=0.7pt,->] (2.58,5.22) -- (3.16,5.22);
  \node[font=\fontsize{5.5pt}{6.4pt}\selectfont,text=pinred!85,anchor=east] at (2.54,5.22) {$\mathrm{port}(y)$};

  \node[anchor=south west,font=\fontsize{5.6pt}{6.6pt}\selectfont,text=subgray]
    at (0.22,4.64) {Random pins enter the product law inside the $\abs{T}$-th power.};
\end{scope}
\draw[subgray!70,line width=0.65pt] (0.05,4.55) rectangle (7.25,9.65);

\node[anchor=north west,font=\footnotesize\bfseries,text=linknavy,inner sep=0pt]
  at (8.20,10.02) {(b) Two-end windows and interpolation};

\begin{scope}
  \clip (8.20,4.55) rectangle (15.45,9.65);
  \fill[white] (8.20,4.55) rectangle (15.45,9.65);

  \node[anchor=west,font=\fontsize{6.3pt}{7.4pt}\selectfont\bfseries,text=wireblue]
    at (8.40,9.32) {Tour decomposition from test phase $i$ ($2n \le J_h$)};

  \fill[tealfill] (8.60,8.18) rectangle (10.75,8.88);
  \fill[slatefill] (10.75,8.18) rectangle (12.90,8.88);
  \fill[amberfill] (12.90,8.18) rectangle (15.05,8.88);
  \draw[tealink,line width=0.9pt] (8.60,8.18) rectangle (10.75,8.88);
  \draw[subgray!70,line width=0.7pt] (10.75,8.18) rectangle (12.90,8.88);
  \draw[amberink,line width=0.9pt] (12.90,8.18) rectangle (15.05,8.88);

  \node[font=\fontsize{6.1pt}{7.0pt}\selectfont\bfseries,text=tealink,align=center]
    at (9.67,8.53) {Forward $L$\\[-1pt]$n$ sweeps};
  \node[font=\fontsize{6.0pt}{7.0pt}\selectfont,text=subgray,align=center]
    at (11.82,8.53) {Middle $m$\\[-1pt]contraction};
  \node[font=\fontsize{6.1pt}{7.0pt}\selectfont\bfseries,text=amberink,align=center]
    at (13.97,8.53) {Backward $R$\\[-1pt]$n$ sweeps};

  \draw[tealink,line width=0.85pt,->] (8.72,7.88) -- (10.62,7.88);
  \node[font=\fontsize{5.8pt}{6.8pt}\selectfont,text=tealink,below=1pt]
    at (9.67,7.86) {$\cH_{L^\flat}$, $u \le n\lambda_h \le 2u$};
  \draw[amberink,line width=0.85pt,<-] (13.02,7.88) -- (14.92,7.88);
  \node[font=\fontsize{5.8pt}{6.8pt}\selectfont,text=amberink,below=1pt]
    at (13.97,7.86) {$\cH_{R^\flat}$, $u \le n\lambda_h \le 2u$};

  \fill[pinred] (8.60,8.53) circle (2.2pt);
  \fill[pinred] (15.05,8.53) circle (2.2pt);
  \node[font=\fontsize{5.8pt}{6.8pt}\selectfont,text=pinred,above=2pt] at (8.60,8.88) {$i$};
  \node[font=\fontsize{5.8pt}{6.8pt}\selectfont,text=pinred,above=2pt] at (15.05,8.88) {$i$};

  \draw[subgray!35,line width=0.5pt] (8.38,7.28) -- (15.28,7.28);

  \node[anchor=west,font=\fontsize{6.1pt}{7.2pt}\selectfont\bfseries,text=plumink]
    at (8.40,7.00) {Zero-sum interpolation ($r$ sweeps to $j$, $t = r/n$)};

  \node[anchor=west,font=\fontsize{6.0pt}{7.6pt}\selectfont,text=black,align=left]
    at (8.44,6.18) {
      $S = \1_T - \frac{\abs{T}}{\abs{F}}\1_F$,\quad $\sum_x S(x) = 0$\\[2pt]
      $W_t = \cH_l\bigl(f + (t-1)S\bigr) \in [0, 1]$\\[2pt]
      $\langle \cH_l S, W_{t+1/n} \rangle = \langle \cH_l S, W_{t+1/n} - z \rangle$
    };

  \node[anchor=south west,fill=slatefill,draw=linknavy!45,rounded corners=1.5pt,
        inner sep=3.2pt,font=\fontsize{5.7pt}{6.9pt}\selectfont,align=left,text=linknavy]
    at (8.42,4.72) {Quiet sweep: $\frac{u}{10n}\cE_{O_j}(W_{t+1/n})$ absorbs source energy.\\
                     Firing sweep (prob.\ $\le d N^d\lambda_h$): coarse bound $\frac{2\abs{T}}{n}$.};
\end{scope}
\draw[subgray!70,line width=0.65pt] (8.20,4.55) rectangle (15.45,9.65);

\node[anchor=north west,font=\footnotesize\bfseries,text=linknavy,inner sep=0pt]
  at (0.05,4.22) {(c) Global deduction chain (parameters fixed before $L$ and $h$)};

\begin{scope}[
  stage/.style={draw=linknavy!65,fill=slatefill,rounded corners=2pt,
    align=center,font=\fontsize{6.0pt}{7.2pt}\selectfont,inner xsep=3.5pt,inner ysep=3.5pt},
  keystage/.style={draw=tealink,fill=tealfill,rounded corners=2pt,
    align=center,font=\fontsize{6.0pt}{7.2pt}\selectfont,inner xsep=3.5pt,inner ysep=3.5pt},
  finalstage/.style={draw=pinred,fill=amberfill,rounded corners=2pt,
    align=center,font=\fontsize{6.1pt}{7.3pt}\selectfont,inner xsep=4pt,inner ysep=3.5pt},
  arr/.style={->,linknavy,line width=0.75pt}
]
  \node[stage,minimum width=3.35cm,minimum height=1.22cm] (s1) at (1.78,2.95)
    {\textbf{Spatial averaging} (Sec.~\ref{sec:spatial})\\
     $d \in \{3, 4\}$, common $z$\\
     $\sum_{x \in A} a(x)^2 \le \beta\,\cE_O(f)$};

  \node[stage,minimum width=3.45cm,minimum height=1.22cm] (s2) at (5.75,2.95)
    {\textbf{One-point bound} (Secs.~\ref{sec:harmonic}--\ref{sec:dissipation})\\
     Conditioned harmonic eq.\\
     $\mathrm{testMean} \le \rho/2$ via two ends};

  \node[keystage,minimum width=3.55cm,minimum height=1.22cm] (s3) at (9.80,2.95)
    {\textbf{Bootstrap \& continuation}\\
     (Secs.~\ref{sec:exposure}--\ref{sec:bootstrap})\\
     $q(\nu_0) < \delta/8 \Rightarrow \E[\mathrm{paired}] \ge \frac{1}{2\nu_0}$};

  \node[stage,minimum width=3.15cm,minimum height=1.22cm] (s4) at (13.78,2.95)
    {\textbf{Mesh limit} (Sec.~\ref{sec:assembly})\\
     $h \to \infty$ at fixed $(s, L)$\\
     $\pprob(d, s, L) \ge \frac{1}{2\nu_0}$};

  \node[finalstage,minimum width=12.4cm,minimum height=0.95cm] (s5) at (7.75,0.88)
    {\textbf{Finite-to-infinite transfer} (Prop.~\ref{prop:transfer}):\\[1pt]
     $0 < \dfrac{1}{2\nu_0} \le \liminf_{L \to \infty}\pprob(d, s, L) \le \theta(d, s)$
     \quad for all real $s \ge 8u$ and $d \in \{3, 4\}$.};

  \draw[arr] (s1.east) -- (s2.west);
  \draw[arr] (s2.east) -- (s3.west);
  \draw[arr] (s3.east) -- (s4.west);
  \draw[arr] (s4.south) -- ++(0,-0.45) -| (s5.north);
\end{scope}
\end{tikzpicture}
\caption{Overview of the proof. \textbf{(a)}~Discrete space-time circuit approximating $[0, s]$ by $J_h$ complete sweeps over the $d N^d$ torus bonds, together with the switch-port gadget of Theorem~\ref{thm:random-power} that converts independent Bernoulli pins $r(y)$ into two-way switches in the joint product experiment. \textbf{(b)}~Decomposition of the period tour from any test phase $i$ into two disjoint $n$-sweep windows ($u \le n \lambda_h \le 2u$) and a contracting middle segment, paired on valid failure placements $F$ with the zero-sum signed interpolation $S = \1_T - (\abs{T}/\abs{F})\1_F$. \textbf{(c)}~Logical dependency order: the parameter profile is fixed before taking the volume limit $L \to \infty$, and the mesh limit $h \to \infty$ is taken at fixed $(s, L)$ before sending $L \to \infty$.}
\label{fig:overview}
\end{figure}

\paragraph{1. Product-measure adaptive exposure and switch-port coupling (Section~\ref{sec:exposure}).}
On a finite discrete-time circuit, we place independent Bernoulli ``pins'' $\cR_\nu$ on phase zero with real mean count $\nu \in [0, \abs{X}]$ without altering the swap law, and let $B_P$ be the union of all space-time cycles disjoint from a pin set $P$. Given a nonempty test set $T$ in a single phase slice, we bound $\Pr(T \subseteq B_{E \cup R})$ by the $\abs{T}$-th power of the averaged one-point return probability to $T$ (Theorem~\ref{thm:random-power}). Two ingredients avoid both loop weights and Jensen's inequality. First, for a fixed deterministic pin set $P \supseteq T$, modifying a switch visited by two trajectories from $T$ preserves the set of exit pins reached by $T$ even if internal cycles are created; an adaptive likelihood-ratio martingale that skips switches already read by earlier trajectories then yields $\E[\prod_{i \in T} b(\sigma_P(i))] \le \prod_{i \in T} \E[b(\sigma_P(i))]$ for every nonnegative payoff $b$. Second, attaching an external port and a two-way switch before every wire turns the random pin field $R$ into extra switches in the same product experiment, so the expectation over $R$ stays inside the $\abs{T}$-th power.

\paragraph{2. Finite induction and real-parameter continuation (Section~\ref{sec:bootstrap}).}
Set $q(\nu) = \Pr(\abs{(B_{\cR_\nu})_0} > \delta \abs{X})$. Under the bootstrap hypothesis $q(\nu) \le \delta/8$, downward induction on deterministic pin sets $E$ proves the sparse missed-mass bound $\Pr(G(E \cup \cR_\nu),\, \{i\} \times A \subseteq B_{E \cup \cR_\nu}) \le p^{\abs{A}}$ by temporarily adding an auxiliary failure-pin field $F$ whose avoidance cost on $G$ is at least $2^{-\abs{A}}$. For $\nu \in [\nu_0, \abs{X}]$, pin thinning and uniform sampling, together with the few-exceptions estimate, give $q(\nu) \le 2 \cdot 2^{-m_*} < \delta/8$. Since $q(\nu)$ is continuous in the real parameter $\nu \in [\nu_0, \abs{X}]$ and satisfies $q(\abs{X}) = 0$, the intermediate value theorem removes the bootstrap hypothesis down to the volume-independent constant $\nu_0$, and a union bound along each cycle recovers $\E[\mathrm{paired}] \ge (2\nu_0)^{-1}$.

\paragraph{3. The conditioned one-point harmonic equation (Section~\ref{sec:harmonic}).}
To prove the one-point hypothesis inside the bootstrap, we fix the pin set $P$ and condition only on the exposed union $O = B_P$ of unpinned space-time cycles. Although conditioning on $O$ can shift the conditional probability that a free gate swaps, flipping a gate whose two inputs lie outside $O$ preserves the product of the indicator $\1_{\{B_P = O\}}$ and the difference of arrival payoffs at its two fixed outputs. Refreshing that single gate in the underlying product measure therefore yields an exact local harmonic equation (Theorem~\ref{thm:harmonic}) using the \emph{original} prior swap probability $\lambda$ at every free gate and the realized bijection at every other gate (whose choice is immaterial when both inputs lie in $O$), without ever resampling clocks on revisit.

\paragraph{4. Signed zero-sum interpolation and two-end dissipation (Section~\ref{sec:dissipation}).}
Propagating the conditioned return probabilities forward over the first $n$ sweeps and backward over the last $n$ sweeps of one period yields a two-end $\ell^2$ inequality retaining the initial norm $\norm{f}_2^2 - \abs{T}$. On valid placements of an independent failure-pin set $F$ at the test phase, interpolating along $W_t = \cH_l(f + (t-1)S)$ with the zero-sum signed source $S = \1_T - (\abs{T}/\abs{F})\1_F$ cancels the initial norm while allowing us to subtract a single spatial constant $z \in [0, 1]$ at every sweep. Sweeps with no realized swap keep the obstacle slice stationary and dissipate at least $\frac{u}{10n}\cE_{O_j}(W_{t+1/n})$, absorbing the energy term in the source bound on $T \cup F$ simultaneously; sweeps with a realized swap occur with probability at most $\abs{\cE}\lambda$ and are controlled by a crude bound. Crucially, the expectation over a random failure pin $x \in F$ does not assume independence between $x \in F$ and $O$: forcing $x \in F$ simply inserts the deterministic extra pin $\{(i, x)\}$, which is covered by the bootstrap hypothesis over all deterministic pin additions.

\paragraph{5. Multiscale averaging in dimensions three and four (Section~\ref{sec:spatial}).}
The spatial argument uses $d \ge 3$ in two geometric estimates. Working on the covering lattice $\Z^d$ of the torus $(\Z / N\Z)^d$ with integer scale ratio $B$ and top scale $H$ satisfying $1000 B^H \le N < 1000 B^{H+1}$ (so $N$ need not be a power of $B$), a level-$0$ block is clear when its radius-$16$ box contains at most $5$ obstacles from $O$, and a higher-level block is clear when its failed children have diameter at most $256$. At level $0$, pigeonhole leaves one obstacle-free concentric shell in radii $4$ through $9$, and because $2d \ge 6$ disjoint axial rays leave any free point near the center, at least one ray reaches that clean shell (Lemma~\ref{lem:base-diff}). At every higher level $j \ge 1$, shifting a cube of side $2B + 1$ away from the bad child cluster and joining adjacent parent cubes by two-face coordinate paths of length at most $20 B$ averages over $(2B + 1)^d \ge B^3$ translates while keeping single-step edge overlap bounded by $81^4$ (for $d \le 4$). Because $B^3$ beats the squared path length $O(B^2)$ by a full factor of $B$, the multiscale gradient contracts by $1/16$ per scale (Proposition~\ref{prop:decay}). Stepping up to the single top-level average $z = v_H(0) \in [0, 1]$ gives a common comparison value for all regular centers simultaneously, and summing squared oscillations over any wide set (with at most $6 \cdot 8^j$ points in each ball of radius $B^j$) converges against $16^{-j}$ to a volume-independent multiple $\beta \cE_O(f)$ (Theorem~\ref{thm:osc-sum}).

Section~\ref{sec:assembly} fixes the global parameter profile, passes to the continuous-time limit, and completes the proofs of Theorem~\ref{thm:main} and Corollary~\ref{cor:largest}. Section~\ref{sec:discussion} discusses open questions, and Appendix~\ref{app:verification} documents the accompanying Lean~4.36.0 formalization (publicly available at \url{https://github.com/takkyu2/interchange-3d4d-lean} and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25551595}).

\section{Infinite-volume construction}\label{sec:clocks}

In this section we construct the random interchange process on $\Z^d$ simultaneously with its finite-torus approximations for all integer side lengths $N = L + 3 \ge 3$, verify its Poisson clock law and pathwise local action, and establish the finite-to-infinite transfer inequality reducing Theorem~\ref{thm:main} to a uniform finite-volume lower bound. Throughout this section we allow general dimension $d \in \Nat$ and record the exact dimension constraints ($d \le 4$ or $1 \le d \le 4$) at each step.

\subsection{Layered clock space and torus geometry}\label{subsec:clock-model}

Let $S_d = \Z^d$ denote the vertex set of the $d$-dimensional integer lattice, and index every undirected nearest-neighbor bond uniquely by its base vertex and positive coordinate direction:
\[
  E_d = S_d \times \{0, \dots, d-1\}.
\]
For each coordinate $i \in \{0, \dots, d-1\}$, let $e_i \in \Z^d$ be the $i$-th standard basis vector, and for $e = (x, i) \in E_d$ write $\mathrm{tip}(e) = x + e_i$ for its second lattice endpoint.

Fix a real parameter $s \in \R$ and set the number of time layers to
\[
  M_s = \lceil 16 s \rceil_+ + 1,
\]
where $\lceil r \rceil_+ = \max(\lceil r \rceil, 0)$ denotes the nonnegative integer ceiling. Set the single-layer Poisson mean to $\tau_s = \max(s / M_s, 0)$. For $s > 0$, this subdivides $[0, s]$ into $M_s$ equal layers with $\tau_s = s / M_s \le 1/16$ and $M_s \tau_s = s$.

A single-bond clock in one layer is a pair $c = (n, u) \in \Nat \times [0, 1]^\Nat$, where $n \in \Nat$ is the number of rings and $(u_k)_{k \in \Nat}$ is an infinite sequence of relative timestamps on $[0, 1]$ of which only indices $k < n$ are used. Equip $\Nat \times [0, 1]^\Nat$ with the product probability measure
\[
  \mu_s = \operatorname{Poi}(\tau_s) \otimes \operatorname{Unif}([0, 1])^{\otimes \Nat},
\]
where $\operatorname{Poi}(0)$ is the point mass at $0$. A single time layer is a configuration $\eta \in \Lambda_d := (\Nat \times [0, 1]^\Nat)^{E_d}$ distributed according to the infinite product measure $\nu_{d,s} = \mu_s^{\otimes E_d}$, and a full sample is a sequence $\omega = (\omega_0, \omega_1, \dots) \in \Omega_d := \Lambda_d^\Nat$ distributed according to $\Prb_{d,s} = \nu_{d,s}^{\otimes \Nat}$, of which only the first $M_s$ layers $\omega_0, \dots, \omega_{M_s-1}$ act during $[0, s]$.

For each integer $L \in \Nat$, set $N = L + 3 \ge 3$ and define the centered integer interval $[\mathrm{lo}(L), \mathrm{hi}(L)] \subset \Z$ by
\[
  \mathrm{lo}(L) = -\lfloor (L+3)/2 \rfloor, \qquad
  \mathrm{hi}(L) = \mathrm{lo}(L) + L + 2.
\]
The centered box of torus representatives and its bond set are
\[
  V_{d,L} = [\mathrm{lo}(L), \mathrm{hi}(L)]^d \subset \Z^d, \qquad
  E_{d,L} = V_{d,L} \times \{0, \dots, d-1\} \subset E_d.
\]
Let $\mathrm{next}_L : \Z \to \Z$ wrap $\mathrm{hi}(L)$ back to $\mathrm{lo}(L)$ and map every other integer $z$ to $z + 1$. The periodic second endpoint of $e = (x, i) \in E_d$ is defined coordinatewise by $\mathrm{end}_L(e)_i = \mathrm{next}_L(x_i)$ and $\mathrm{end}_L(e)_j = x_j$ for $j \ne i$.

Given a finite bond family $F \subset E_d$ and a layer $\eta \in \Lambda_d$, the finite set of realized clock ticks on $F$ is
\[
  \mathrm{ticks}(F, \eta) = \{(e, k) \in F \times \Nat : k < \eta(e)_1\}.
\]
We sort $\mathrm{ticks}(F, \eta)$ into a list $\mathrm{word}(F, \eta)$ in increasing order of the lexicographic key $(\eta(e)_2(k), e_1, e_2, k) \in [0, 1] \times \Z^d \times \{0, \dots, d-1\} \times \Nat$, breaking null-set timestamp ties deterministically by edge and index. For any endpoint map $f : E_d \to \Z^d$ and tick list $w = [(e^{(1)}, k_1), \dots, (e^{(r)}, k_r)]$, let $\mathrm{run}(f, w) : \Z^d \to \Z^d$ compose the transpositions $(e^{(1)}_1\ f(e^{(1)})), \dots, (e^{(r)}_1\ f(e^{(r)}))$ from left to right (that is, $\mathrm{run}(f, w)(x)$ applies the earliest transposition first and the latest last). The torus permutation $\pi_{s,L}(\omega) : \Z^d \to \Z^d$ applies the $M_s$ layer permutations in chronological order:
\[
  \pi_{s,L}(\omega) = \mathrm{slab}_{L}(\omega_{M_s-1}) \circ \dots \circ \mathrm{slab}_{L}(\omega_0),
  \qquad \mathrm{slab}_L(\eta) = \mathrm{run}\bigl(\mathrm{end}_L, \mathrm{word}(E_{d,L}, \eta)\bigr).
\]
Finally, the infinite-volume map $\pi_s(\omega) : \Z^d \to \Z^d$ sends $x \in \Z^d$ to the eventual value $y$ of $\pi_{s,L}(\omega)(x)$ as $L \to \infty$ whenever such an eventual value exists, and defaults to $x$ otherwise.

\subsection{Exact Poisson word law and torus symmetries}\label{subsec:word-law}

We first verify that the layered construction faithfully represents independent rate-one Poisson clocks over $[0, s]$ and defines a simple periodic torus graph on $V_{d,L}$.

\begin{proposition}[Poisson clock law and simple torus geometry]\label{prop:clock-law}
Let $d \in \Nat$. Assertions~(1) and~(2) hold for every real $s > 0$, while assertion~(3) holds for every real $s \in \R$ and every $L \in \Nat$:
\begin{enumerate}
  \item Under $\Prb_{d,s}$, the total bond ring counts $\bigl(\sum_{i=0}^{M_s-1} \omega_i(e)_1\bigr)_{e \in E_d}$ form an independent family of Poisson random variables of mean $s$.
  \item For every finite edge set $F \subset E_d$ and every finite word $w \in F^*$, the concatenated chronological edge word $W_F(\omega)$ obtained by projecting $\mathrm{word}(F, \omega_i)$ to edges for $0 \le i < M_s$ satisfies
  \begin{equation}\label{eq:word-law}
    \Prb_{d,s}\bigl(W_F(\omega) = w\bigr) = \ee^{-\abs{F} s}\,\frac{s^{\abs{w}}}{\abs{w}!}.
  \end{equation}
  \item We have $\abs{V_{d,L}} = (L+3)^d$ and $\abs{E_{d,L}} = d (L+3)^d$. Two vertices $x, y \in V_{d,L}$ are nearest neighbors on the periodic torus $(\Z / (L+3)\Z)^d$ if and only if there is a unique bond $e \in E_{d,L}$ with $\{e_1, \mathrm{end}_L(e)\} = \{x, y\}$. Moreover, for every $\omega \in \Omega_d$, $\pi_{s,L}(\omega)$ is a bijection on $\Z^d$ fixing every site outside $V_{d,L}$.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), exchanging the product indices between layers and edges is measure-preserving on infinite product spaces, turning $\Prb_{d,s}$ into $\bigotimes_{e \in E_d} \mu_s^{\otimes \Nat}$. On each bond $e$, the ring counts $(\omega_i(e)_1)_{0 \le i < M_s}$ are independent $\operatorname{Poi}(\tau_s)$ random variables, so their sum has law $\operatorname{Poi}(M_s \tau_s) = \operatorname{Poi}(s)$, independently across $e \in E_d$.

For~(2), consider first a single layer $\eta \sim \nu_{d,s}$. By factoring $\nu_{d,s}$ into the product of ring counts and independent uniform timestamps on $E_d \times \Nat$, almost surely all timestamps in a layer are pairwise distinct. For any ordering $a$ of the tick set $\{(e, k) : e \in F,\ 0 \le k < n(e)\}$, permuting the timestamp coordinates is measure-preserving and shows that all $\abs{a}!$ orderings of the same tick set have equal probability, namely
\[
  \nu_{d,s}\bigl(\mathrm{word}(F, \eta) = a\bigr)
  = \frac{1}{\abs{a}!}\prod_{e \in F} \ee^{-\tau_s}\,\frac{\tau_s^{n(e)}}{n(e)!}.
\]
For an edge word $\ell \in F^*$ of length $k$ with edge multiplicities $n(e) = \mathrm{count}(\ell, e)$, there are exactly $\prod_{e \in F} n(e)!$ orderings of this tick set whose edge projection equals $\ell$. Summing over these disjoint events cancels $\prod_{e \in F} n(e)!$ and gives the single-layer probability
\[
  \nu_{d,s}\bigl(\mathrm{edgeWord}(F, \eta) = \ell\bigr)
  = \ee^{-\abs{F}\tau_s}\,\frac{\tau_s^k}{k!}.
\]
Because the $M_s$ layers are independent, the probability of concatenating edge words across $r + 1$ layers satisfies the binomial convolution
\[
  \sum_{j=0}^{k} \left(\ee^{-\abs{F} r \tau_s}\frac{(r \tau_s)^j}{j!}\right)
  \left(\ee^{-\abs{F}\tau_s}\frac{\tau_s^{k-j}}{(k-j)!}\right)
  = \ee^{-\abs{F}(r+1)\tau_s}\,\frac{((r+1)\tau_s)^k}{k!}.
\]
Inducting from $r = 0$ to $r = M_s$ and using $M_s \tau_s = s$ gives~\eqref{eq:word-law}.

For~(3), the interval $[\mathrm{lo}(L), \mathrm{hi}(L)]$ has cardinality $L + 3$, giving $\abs{V_{d,L}} = (L+3)^d$ and $\abs{E_{d,L}} = d(L+3)^d$. Because $L + 3 \ge 3$, positive coordinate steps $\mathrm{end}_L(e)$ are strictly asymmetric: if $y$ is one positive step from $x$ along coordinate $i$ (meaning $y_i - x_i = 1$ or $x_i - y_i = L + 2$, with all other coordinates unchanged), then $x$ cannot be a positive step from $y$. Uniqueness of the bond joining any adjacent unordered pair in $V_{d,L}$ follows immediately. Finally, each transposition in $\mathrm{word}(E_{d,L}, \omega_i)$ swaps two vertices inside $V_{d,L}$ and fixes $\Z^d \setminus V_{d,L}$, so their finite composition $\pi_{s,L}(\omega)$ is a bijection fixing $\Z^d \setminus V_{d,L}$.
\end{proof}

\begin{lemma}[Torus translation invariance]\label{lem:torus-trans}
For every $d, L, a \in \Nat$, every $s \in \R$, and every $x \in V_{d,L}$,
\[
  \Prb_{d,s}\bigl(\mathrm{Long}(\pi_{s,L}, x, a)\bigr) = p_{d,s,L}(a).
\]
Consequently, the fraction of sites in $V_{d,L}$ satisfying $\mathrm{Long}(\pi_{s,L}, x, a)$ is integrable with expectation $p_{d,s,L}(a)$.
\end{lemma}

\begin{proof}
For each coordinate $i$, cyclic translation modulo $L + 3$ on $[\mathrm{lo}(L), \mathrm{hi}(L)]$ (extended by the identity outside) yields a bijection $\gamma : \Z^d \to \Z^d$ with $\gamma(0) = x$ that preserves $V_{d,L}$ and commutes with $\mathrm{end}_L$ on $E_{d,L}$, inducing a bijection $\tilde\gamma(y, i) = (\gamma(y), i)$ of $E_{d,L}$. Applying $\gamma$ to the endpoints conjugates the transposition product of any word $w \in E_{d,L}^*$ into the transposition product of $\tilde\gamma(w)$, so $\mathrm{Long}(\mathrm{transact}(w), 0, a) \iff \mathrm{Long}(\mathrm{transact}(\tilde\gamma(w)), x, a)$. By the single-period word law with effective parameter $M_s \tau_s = \max(s, 0)$ (for $s \le 0$ we have $\tau_s = 0$ and the word is almost surely empty), every word $w \in E_{d,L}^*$ has the same probability as $\tilde\gamma(w)$, because both have the same length. Summing over the countable set of words $w$ yields equality of the event probabilities, and averaging indicators over $x \in V_{d,L}$ proves the expectation identity.
\end{proof}

\subsection{Local stabilization and infinite-volume limits}\label{subsec:stabilization}

We use Harris's short-time construction for exclusion, described by Liggett~\cite[Sec.~4]{Liggett}. During each short interval the active components are almost surely finite. As in the square-lattice coupling~\cite[Sec.~2]{Misaki2D}, the same finite components determine the motion on all sufficiently large tori.

To pass from growing tori to $\Z^d$, we say that a finite set $S \subset \Z^d$ is \emph{closed} in a layer $\eta \in \Lambda_d$ if every active bond $e \in E_d$ (meaning $\eta(e)_1 > 0$) satisfies $e_1 \in S \iff \mathrm{tip}(e) \in S$. Writing $E_{\mathrm{loc}}(S) = S \times \{0, \dots, d-1\}$, let $\mathrm{localRun}(S, \eta) = \mathrm{run}(\mathrm{tip}, \mathrm{word}(E_{\mathrm{loc}}(S), \eta))$.

\begin{proposition}[Almost-sure stabilization and return-tail limits]\label{prop:stabilization}
Let $d \le 4$ and $s > 0$.
\begin{enumerate}
  \item Every coordinate map $\omega \mapsto \pi_s(\omega)(x)$ is measurable.
  \item On a full-measure event under $\Prb_{d,s}$, there exist bijections $P_i : \Z^d \to \Z^d$ ($i \in \Nat$) such that for every $i \in \Nat$, all timestamps in layer $\omega_i$ are pairwise distinct, every site $x \in \Z^d$ belongs to some finite closed set $S$ for $\omega_i$, we have $P_i(x) = \mathrm{localRun}(S, \omega_i)(x)$ for every finite closed set $S \ni x$, and $\pi_s(\omega) = P_{M_s - 1} \circ \dots \circ P_0$.
  \item In particular, $\Prb_{d,s}$-almost surely $\pi_s(\omega)$ is bijective and every site $x \in \Z^d$ and iterate $n \in \Nat$ satisfy $\pi_{s,L}^{\,n}(\omega)(x) = \pi_s^{\,n}(\omega)(x)$ for all sufficiently large $L$.
  \item For every fixed cutoff $a \in \Nat$, $\lim_{L \to \infty} p_{d,s,L}(a) = p_{d,s}(a)$, and $\lim_{a \to \infty} p_{d,s}(a) = \theta(d, s)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Each word fiber on $E_{d,L}$ is measurable, being determined by count conditions and finitely many timestamp comparisons, so each torus map $\omega \mapsto \pi_{s,L}(\omega)(x)$ is measurable into the countable space $\Z^d$. Since $\pi_s(\omega)(x) = y$ holds if and only if either $\pi_{s,L}(\omega)(x) = y$ eventually or no eventual limit exists and $x = y$, countable Boolean operations show that $\omega \mapsto \pi_s(\omega)(x)$ is measurable, giving~(1).

For~(2) and~(3), fix a single layer $\eta \sim \nu_{d,s}$, a site $x \in \Z^d$, and a radius $n \in \Nat$. Write $\mathrm{span}(x, y) = \norm{x - y}_\infty$. We say $x$ is \emph{trapped} within radius $n$ (relative to an already-explored vertex set $U$) if there exists $S \ni x$ inside the $\ell^\infty$-ball of radius $n$ around $x$ such that every active bond leaving a vertex $y \in S \setminus U$ lands in $S \cup U$. If $x$ is not trapped within radius $n + 1$ relative to $U$, then there must exist a neighbor $y = x \pm e_i \notin U$ connected to $x$ by an active bond such that $y$ is not trapped within radius $n$ relative to $U \cup \{x\}$ (otherwise adjoining $x$ to the neighboring traps produces a trap of radius $n + 1$). Inducting on $n$ from $U = \varnothing$, enlarging $U$ at each step so that no bond is used twice, produces a set $F$ of $n$ distinct active bonds belonging to the recursive family of $n$-step nearest-neighbor walk supports starting at $x$. Since $d \le 4$, each site has $2d \le 8$ directed steps, so there are at most $8^n$ candidate sets $F$ of size $n$. Because $\tau_s \le 1/16$, each bond is active with probability $1 - \ee^{-\tau_s} \le \tau_s \le 1/16$, independently across bonds. By a union bound,
\[
  \nu_{d,s}\bigl(x \text{ is not trapped within radius } n\bigr) \le 8^n (1/16)^n = 2^{-n}.
\]
Letting $n \to \infty$ shows that for every $x \in \Z^d$, almost surely $x$ lies in a finite closed set $S$ for $\eta$. Taking the countable intersection over all sites $x \in \Z^d$ and all layers $i \in \Nat$, together with the full-measure event of distinct timestamps in every layer, yields a full-measure event on $\Omega_d$.

On this event, fix a layer $\eta = \omega_i$ and a finite closed set $S \ni x$. For all $L$ large enough that every $y \in S$ lies strictly in the interior of $V_{d,L}$ (meaning $\mathrm{lo}(L) < y_j < \mathrm{hi}(L)$ for all $j$), every bond of $E_{\mathrm{loc}}(S)$ lies in $E_{d,L}$ with $\mathrm{end}_L(e) = \mathrm{tip}(e)$, while any active bond outside $E_{\mathrm{loc}}(S)$ has neither endpoint in $S$ and therefore leaves sites of $S$ untouched. Filtering the chronological word $\mathrm{word}(E_{d,L}, \eta)$ to $E_{\mathrm{loc}}(S)$ yields $\mathrm{slab}_L(\eta)(x) = \mathrm{localRun}(S, \eta)(x) \in S$ for all large $L$. Defining $P_i(x)$ as this common eventual value, injectivity of $P_i$ follows directly from injectivity of $\mathrm{slab}_L(\eta)$ for large $L$, and surjectivity follows because $P_i$ maps each finite closed set $S$ injectively into itself (hence onto itself). Composing the $M_s$ bijective layers $P_i$ proves that $\pi_{s,L}(\omega)(x)$ stabilizes to $(P_{M_s-1} \circ \dots \circ P_0)(x) = \pi_s(\omega)(x)$, that $\pi_s(\omega)$ is bijective, and by induction on $n$ that $\pi_{s,L}^{\,n}(\omega)(x) = \pi_s^{\,n}(\omega)(x)$ for all sufficiently large $L$.

For~(4), fix $a \in \Nat$. On the full-measure stabilization event, for every $1 \le k \le a$ we have $\pi_{s,L}^{\,k}(\omega)(0) = \pi_s^{\,k}(\omega)(0)$ for all large $L$, so $\1_{\{\mathrm{Long}(\pi_{s,L}, 0, a)\}} \to \1_{\{\mathrm{Long}(\pi_s, 0, a)\}}$ almost surely as $L \to \infty$. Dominated convergence yields $\lim_{L \to \infty} p_{d,s,L}(a) = p_{d,s}(a)$. Finally, the events $A_a = \{\mathrm{Long}(\pi_s, 0, a)\}$ decrease monotonically to $\bigcap_{a \in \Nat} A_a = \{\mathrm{Inf}(\pi_s, 0)\}$, so continuity from above of the probability measure $\Prb_{d,s}$ gives $\lim_{a \to \infty} p_{d,s}(a) = \theta(d, s)$.
\end{proof}

\subsection{Cycle-fraction identity and finite-to-infinite transfer}\label{subsec:transfer}

We now connect the finite-torus cycle-sharing observable to the infinite-volume return probability $\theta(d, s)$.

\begin{lemma}[Deterministic cutoff bound]\label{lem:cutoff}
For any finite set $V$, any map $\pi : X \to X$, and any cutoff $a \in \Nat$,
\begin{equation}\label{eq:det-cutoff}
  \pmass(V, \pi) \le \frac{a}{\abs{V}} + \frac{\abs{\{x \in V : \mathrm{Long}(\pi, x, a)\}}}{\abs{V}},
\end{equation}
with the convention that both sides are $0$ when $V = \varnothing$.
\end{lemma}

\begin{proof}
If $V = \varnothing$, both sides vanish. Suppose $\abs{V} > 0$. If $x \in V$ fails $\mathrm{Long}(\pi, x, a)$, then $\pi^{i+1}(x) = x$ for some $0 \le i < a$, so $\pi^n(x) = \pi^{n \bmod (i+1)}(x)$ for all $n \in \Nat$; hence $\Orb_V(\pi, x) \subseteq \{\pi^r(x) : 0 \le r \le i\}$ has cardinality at most $i + 1 \le a$. For any $x \in V$ satisfying $\mathrm{Long}(\pi, x, a)$, trivially $\abs{\Orb_V(\pi, x)} \le \abs{V}$. Summing $\abs{\Orb_V(\pi, x)} \le a + \abs{V}\1_{\{\mathrm{Long}(\pi, x, a)\}}$ over $x \in V$ and dividing by $\abs{V}^2$ gives~\eqref{eq:det-cutoff}.
\end{proof}

\begin{proposition}[Cycle-fraction identity and transfer to $\Z^d$]\label{prop:transfer}
\leavevmode
\begin{enumerate}
  \item For all $d, L \in \Nat$ and all $s \in \R$,
  \begin{equation}\label{eq:cycle-fraction}
    \pprob(d, s, L) = \E_{d,s}\!\left[\sum_{C \in \mathcal C_{d,L}(\pi_{s,L})} \left(\frac{\abs{C}}{(L+3)^d}\right)^2\right],
  \end{equation}
  where $\mathcal C_{d,L}(\pi_{s,L}) = \{\Orb_{V_{d,L}}(\pi_{s,L}, x) : x \in V_{d,L}\}$ is the set of distinct cycles of $\pi_{s,L}$ on $V_{d,L}$, counting each cycle (including fixed points) once.
  \item For all $1 \le d \le 4$ and all $s > 0$, we have for every $a, L \in \Nat$,
  \begin{equation}\label{eq:pair-cutoff}
    \pprob(d, s, L) \le \frac{a}{(L+3)^d} + p_{d,s,L}(a),
  \end{equation}
  and consequently
  \begin{equation}\label{eq:bridge}
    \liminf_{L \to \infty} \pprob(d, s, L) \le \theta(d, s).
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), fix any bijection $\pi$ preserving a nonempty finite set $V$. Since $\pi$ is injective on $V$ and maps $V$ into $V$, we have $\Orb_V(\pi, \pi(x)) = \Orb_V(\pi, x)$ for every $x \in V$ (the image of $\Orb_V(\pi, x)$ under $\pi$ is contained in $\Orb_V(\pi, \pi(x))$ with equal cardinality). It follows that the fiber $\{z \in V : \Orb_V(\pi, z) = \Orb_V(\pi, x)\}$ equals $\Orb_V(\pi, x)$ itself. Grouping the sum $\sum_{x \in V} \abs{\Orb_V(\pi, x)}$ by its image sets $C \in \{\Orb_V(\pi, x) : x \in V\}$ therefore gives
\[
  \pmass(V, \pi) = \frac{1}{\abs{V}^2} \sum_C \abs{C}^2 = \sum_C \left(\frac{\abs{C}}{\abs{V}}\right)^2.
\]
Applying this pointwise to $\pi_{s,L}(\omega)$ on $V_{d,L}$ (which has cardinality $(L+3)^d$ and is preserved by $\pi_{s,L}(\omega)$ by Proposition~\ref{prop:clock-law}(3)) and integrating over $\Prb_{d,s}$ yields~\eqref{eq:cycle-fraction}.

For~(2), since $\pmass(V_{d,L}, \pi_{s,L}) \in [0, 1]$ is determined by the finite chronological word on $E_{d,L}$, it is measurable and integrable. Integrating~\eqref{eq:det-cutoff} over $\Prb_{d,s}$ and invoking Lemma~\ref{lem:torus-trans} yields~\eqref{eq:pair-cutoff}. Fix any $a \in \Nat$. Because $d \ge 1$, we have $a / (L+3)^d \to 0$ as $L \to \infty$, while Proposition~\ref{prop:stabilization}(4) gives $p_{d,s,L}(a) \to p_{d,s}(a)$. Taking $\liminf_{L \to \infty}$ in~\eqref{eq:pair-cutoff} therefore gives $\liminf_{L \to \infty} \pprob(d, s, L) \le p_{d,s}(a)$. Sending $a \to \infty$ and applying the second limit of Proposition~\ref{prop:stabilization}(4) proves~\eqref{eq:bridge}.
\end{proof}

\section{Simultaneous pin avoidance}\label{sec:exposure}

To bound the simultaneous avoidance of a random pin field by a set of test vertices without introducing cycle weights, we work in the finite setting of discrete product measures and directed two-port wirings. This section proves an abstract product inequality for adaptive reading programs (Proposition~\ref{prop:read-product}), applies it via cut conservation to capacity-two wirings (Theorem~\ref{thm:power-test}), lifts it to random Bernoulli pins via switch-port coupling (Theorem~\ref{thm:random-power}), and connects the resulting framework to discrete-time space-time circuits.

\subsection{Product measures and adaptive exposure}\label{subsec:adaptive-exposure}

Let $G$ and $V$ be finite sets, and let $(p_k)_{k \in G}$ be probability distributions on $V$ with product law $\mu = \bigotimes_{k \in G} p_k$ on $V^G$. For $x \in V^G$, $k \in G$, and $a \in V$, write $x[k \leftarrow a]$ for the configuration obtained by replacing $x_k$ with $a$. The single-coordinate refresh operator on real functions $f : V^G \to \R$ is
\[
  (\mathrm{refresh}_k f)(x) = \sum_{a \in V} p_k(a)\, f\bigl(x[k \leftarrow a]\bigr).
\]
We say that a map $g$ \emph{ignores} coordinate $k$ if $g(x[k \leftarrow a]) = g(x)$ for all $x \in V^G$ and $a \in V$. By symmetry of swapping $x_k$ with an independent draw $a \sim p_k$, we have $\E_\mu[\mathrm{refresh}_k f] = \E_\mu[f]$ for every $f$, and whenever $g$ ignores coordinate $k$,
\begin{equation}\label{eq:ignore-mul}
  \E_\mu[f g] = \E_\mu\bigl[(\mathrm{refresh}_k f)\, g\bigr].
\end{equation}

A \emph{record} is a map $A : V^G \to \mathcal P(G)$ assigning to each configuration a subset of coordinates already inspected. We say $A$ is \emph{stable} if changing any unread coordinate leaves $A$ unchanged, that is, $k \notin A(x) \implies A(x[k \leftarrow a]) = A(x)$ for all $x, k, a$. Similarly, a function $f : V^G \to \R$ is \emph{recorded} by $A$ if $k \notin A(x) \implies f(x[k \leftarrow a]) = f(x)$. Note that if $A$ is stable, then $k \in A(x[k \leftarrow a]) \iff k \in A(x)$, and the pointwise union $A \cup B$ of two stable records is stable.

A pair $(A, B)$ of records forms a \emph{single-coordinate step} if both $A$ and $B$ are stable, $A(x) \subseteq B(x)$ for all $x$, and whenever $k \in B(x) \setminus A(x)$ we have $B(x) = A(x) \cup \{k\}$. Write $\mathrm{fresh}_{A,B}(k, x)$ for the event $k \in B(x) \setminus A(x)$; because $A$ and $B$ are stable, $\mathrm{fresh}_{A,B}(k, x)$ ignores coordinate $k$, and for each $x$ either $B(x) = A(x)$ or there is a unique coordinate $k$ satisfying $\mathrm{fresh}_{A,B}(k, x)$. An \emph{adaptive program} is a sequence of records $r = (A_n)_{n \in \Nat}$ with $A_0 \equiv \varnothing$ such that every pair $(A_n, A_{n+1})$ is a single-coordinate step.

For any $f : V^G \to \R$ and record $A$, define the average over the unread coordinates by
\[
  \mathrm{price}(f, A)(x) = \E_{y \sim \mu}\bigl[f(\mathrm{blend}(A(x), x, y))\bigr],
\]
where $\mathrm{blend}(S, x, y)_j = x_j$ for $j \in S$ and $y_j$ otherwise. If $A$ is stable, then $\mathrm{price}(f, A)$ is recorded by $A$, equals $\E_\mu[f]$ when $A \equiv \varnothing$, and equals $f$ whenever $f$ is recorded by $A$. Moreover, if $(A, B)$ is a single-coordinate step and $\mathrm{fresh}_{A,B}(k, x)$ holds, then
\begin{equation}\label{eq:price-step}
  \mathrm{refresh}_k\bigl(\mathrm{price}(f, B)\bigr)(x) = \mathrm{price}(f, A)(x),
\end{equation}
because replacing $x_k$ by $a \sim p_k$ in $\mathrm{blend}(B(x[k \leftarrow a]), x[k \leftarrow a], y)$ produces $\mathrm{blend}(A(x), x, y[k \leftarrow a])$, and averaging over $y$ and $a$ leaves the product law unchanged.

\begin{proposition}[Product bound for adaptive programs]\label{prop:read-product}
Let $T$ be a finite index set, let $(r_i)_{i \in T}$ be adaptive programs on $V^G$, fix $n \in \Nat$, and let $(X_i)_{i \in T}$ be strictly positive functions on $V^G$ such that each $X_i$ is recorded by $r_i(n)$. Suppose that the product $W = \prod_{i \in T} X_i$ is invariant on shared coordinates, in the sense that whenever $i, j \in T$ are distinct and $k \in r_i(n)(x) \cap r_j(n)(x)$, we have $W(x[k \leftarrow a]) = W(x)$ for all $a \in V$. Then
\begin{equation}\label{eq:read-product}
  \E_\mu\!\left[\prod_{i \in T} X_i\right] \le \prod_{i \in T} \E_\mu[X_i].
\end{equation}
\end{proposition}

\begin{proof}
For a single-coordinate step $(A, B)$ and a strictly positive function $f : V^G \to (0, \infty)$, define the conditional likelihood ratio $D(x) = \mathrm{price}(f, B)(x) / \mathrm{price}(f, A)(x) > 0$. Whenever $B(x) = A(x)$, we have $D(x) = 1$, and whenever $\mathrm{fresh}_{A,B}(k, x)$ holds, \eqref{eq:price-step} and the fact that $\mathrm{price}(f, A)$ is recorded by $A$ imply $(\mathrm{refresh}_k D)(x) = 1$. Consequently, for any multiplier $m : V^G \to \R$ that ignores $k$ on every configuration satisfying $\mathrm{fresh}_{A,B}(k, x)$, decomposing by the unique fresh coordinate and applying~\eqref{eq:ignore-mul} gives
\begin{equation}\label{eq:step-fair}
  \E_\mu\bigl[m (D - 1)\bigr]
  = \sum_{k \in G} \E_\mu\bigl[\1_{\{\mathrm{fresh}_{A,B}(k, \cdot)\}}\, m\, (\mathrm{refresh}_k D - 1)\bigr] = 0.
\end{equation}

Now fix a stable record $P$ representing coordinates already inspected by earlier programs. Define the skip event $\mathrm{skip}(x) \iff B(x) \subseteq P(x) \cup A(x)$ (which on $\mathrm{fresh}_{A,B}(k, x)$ is equivalent to $k \in P(x)$, and thus ignores $k$), and set
\[
  \mathrm{gain}(x) = \begin{cases}
    1 & \text{if } \mathrm{skip}(x), \\
    D(x) & \text{otherwise.}
  \end{cases}
\]
Then $\mathrm{gain} > 0$ is recorded by $P \cup B$. For any $\Phi : V^G \to \R$ recorded by $P \cup A$, the multiplier $m = \1_{\{\neg \mathrm{skip}\}} \Phi$ ignores $k$ whenever $\mathrm{fresh}_{A,B}(k, x)$ holds (if $k \in P(x)$ then $m = 0$, while if $k \notin P(x) \cup A(x)$ then $\Phi$ ignores $k$), so~\eqref{eq:step-fair} yields
\begin{equation}\label{eq:gain-mean}
  \E_\mu[\Phi \cdot \mathrm{gain}] = \E_\mu[\Phi] + \E_\mu\bigl[\1_{\{\neg \mathrm{skip}\}}\Phi(D - 1)\bigr] = \E_\mu[\Phi].
\end{equation}
On the other hand, suppose $W \ge 0$ satisfies $W(x[k \leftarrow a]) = W(x)$ whenever $k \in P(x) \cap B(x)$. Then $m' = \1_{\{\mathrm{skip}\}} W$ ignores $k$ whenever $\mathrm{fresh}_{A,B}(k, x)$ holds, so~\eqref{eq:step-fair} together with the elementary inequality $\log D \le D - 1$ gives
\begin{equation}\label{eq:gain-log}
  \E_\mu[W \log D] - \E_\mu[W \log \mathrm{gain}]
  = \E_\mu\bigl[\1_{\{\mathrm{skip}\}} W \log D\bigr]
  \le \E_\mu\bigl[\1_{\{\mathrm{skip}\}} W (D - 1)\bigr] = 0.
\end{equation}

For any subset $S \subseteq T$, write $P_S(x) = \bigcup_{i \in S} r_i(n)(x)$ (a stable record) and say that a positive function $Y$ and constant $c \in \R$ satisfy $\mathrm{Bound}(P_S, Y, c)$ if there exists a strictly positive $\Phi$ recorded by $P_S$ with $\E_\mu[\Phi] = c$ and $\E_\mu[W \log Y] \le \E_\mu[W \log \Phi]$. We prove by induction on $S \subseteq T$ that $\mathrm{Bound}\bigl(P_S, \prod_{i \in S} X_i, \prod_{i \in S} \E_\mu[X_i]\bigr)$ holds. For $S = \varnothing$, take $\Phi \equiv 1$. Suppose the claim holds for $S$ and let $i \in T \setminus S$. By hypothesis, any coordinate $k \in P_S(x) \cap r_i(n)(x)$ belongs to $r_j(n)(x) \cap r_i(n)(x)$ for some $j \in S$ ($j \ne i$), so $W(x[k \leftarrow a]) = W(x)$ for every $a \in V$. Initializing at step $t = 0$ with $\Phi_0 = \Phi \cdot \E_\mu[X_i]$ (which satisfies $\mathrm{Bound}(P_S \cup r_i(0), Y \cdot \mathrm{price}(X_i, r_i(0)), c\,\E_\mu[X_i])$ because $r_i(0) \equiv \varnothing$), we induct on $t = 0, \dots, n - 1$: multiplying $\Phi_t$ by $\mathrm{gain}_t$ preserves $\E_\mu[\Phi_t] = c\,\E_\mu[X_i]$ by~\eqref{eq:gain-mean}, ensures that $\Phi_{t+1}$ is recorded by $P_S \cup r_i(t+1)$, and preserves $\E_\mu[W \log(Y \cdot \mathrm{price}(X_i, r_i(t+1)))] \le \E_\mu[W \log \Phi_{t+1}]$ by~\eqref{eq:gain-log} since $\mathrm{price}(X_i, r_i(t+1)) = \mathrm{price}(X_i, r_i(t)) \cdot D_t$. At $t = n$, $\mathrm{price}(X_i, r_i(n)) = X_i$ because $X_i$ is recorded by $r_i(n)$, advancing the induction from $S$ to $S \cup \{i\}$.

Applying the conclusion at $S = T$ provides $\Phi > 0$ with $\E_\mu[\Phi] = \prod_{i \in T} \E_\mu[X_i]$ and $\E_\mu[W \log W] \le \E_\mu[W \log \Phi]$. Since $W > 0$, the inequality $\log(\Phi/W) \le \Phi/W - 1$ gives
\[
  0 \le \E_\mu\bigl[W \log(\Phi / W)\bigr] \le \E_\mu[\Phi - W] = \prod_{i \in T} \E_\mu[X_i] - \E_\mu[W],
\]
which proves~\eqref{eq:read-product}.
\end{proof}

\subsection{Capacity-two wirings and cut conservation}\label{subsec:wirings}

Let $S$ be a finite set of wires, $\pi$ a permutation of $S$, and $P \subseteq S$ a set of \emph{pins}. A wire $x \in S$ is \emph{live} (relative to $\pi, P$) if there exists $k \in \Nat$ such that $\pi^{k+1}(x) \in P$; note that at least one step is taken even when $x \in P$, and every pin $x \in P$ is live because $\pi$ is a bijection on a finite set. When $x$ is live, let $\mathrm{lag}(\pi, P, x) = \min\{k \in \Nat : \pi^{k+1}(x) \in P\} < \abs{S}$ and define the first exit pin $\sigma_{\pi, P}(x) = \pi^{\mathrm{lag}(\pi, P, x) + 1}(x) \in P$; when $x$ is not live, set $\sigma_{\pi, P}(x) = \bot$ (a sentinel value). Write
\[
  B_{\pi, P} = \{x \in S : \sigma_{\pi, P}(x) = \bot\}
\]
for the union of all cycles of $\pi$ disjoint from $P$ (the \emph{dead} wires). Clearly $B_{\pi, P}$ is $\pi$-invariant and disjoint from $P$.

For $i \in S$, say that $u \in S$ is \emph{visited} from $i$ before hitting $P$ if there exists $k \ge 0$ such that $u = \pi^k(i)$ and $\pi^r(i) \notin P$ for all $1 \le r \le k$. For $T \subseteq P$, let $R(\pi, P, T)$ be the set of all wires visited from some $i \in T$ before hitting $P$.

\begin{lemma}[Cut conservation]\label{lem:cut-conservation}
Let $\pi$ and $\tau$ be permutations of a finite set $S$, let $T \subseteq P \subseteq S$, and write $R = R(\pi, P, T)$. If $\tau(x) = \pi(x)$ for every $x \notin R$, then for every strictly positive payoff $b : P \cup \{\bot\} \to (0, \infty)$,
\begin{equation}\label{eq:cut-conservation}
  \prod_{i \in T} b\bigl(\sigma_{\tau, P}(i)\bigr) = \prod_{i \in T} b\bigl(\sigma_{\pi, P}(i)\bigr).
\end{equation}
\end{lemma}

\begin{proof}
First observe that $R$ satisfies the balance identities $R \cap P = T$ and $R \setminus P = \pi(R) \setminus P$. Indeed, if $i, j \in P$ both visit a common wire $u$, stepping backward via injectivity of $\pi$ forces $i = j$; hence no path from $T$ can meet another pin in $P$ before stopping, giving $R \cap P = T$, while every $u \in R \setminus P$ has a unique predecessor $\pi^{-1}(u) \in R$, and conversely every $u \in R$ with $\pi(u) \notin P$ satisfies $\pi(u) \in R \setminus P$.

For any permutation $\rho$ of $S$ satisfying $R \cap P = T$ and $R \setminus P = \rho(R) \setminus P$, define $u_\rho(y) = b(y)$ for $y \in P$ and $u_\rho(y) = b(\sigma_{\rho, P}(y))$ for $y \notin P$. Then $b(\sigma_{\rho, P}(a)) = u_\rho(\rho(a))$ for every $a \in S$. Taking the product over $a \in R$ and substituting $y = \rho(a)$ gives
\[
  \left(\prod_{i \in T} b\bigl(\sigma_{\rho, P}(i)\bigr)\right)
  \left(\prod_{a \in R \setminus P} b\bigl(\sigma_{\rho, P}(a)\bigr)\right)
  = \left(\prod_{y \in \rho(R) \cap P} b(y)\right)
    \left(\prod_{y \in \rho(R) \setminus P} b\bigl(\sigma_{\rho, P}(y)\bigr)\right).
\]
Because $R \setminus P = \rho(R) \setminus P$ and $b > 0$, the second factors on both sides are identical and strictly positive, so they cancel to give
\[
  \prod_{i \in T} b\bigl(\sigma_{\rho, P}(i)\bigr) = \prod_{y \in \rho(R) \cap P} b(y).
\]
Finally, because $\pi$ and $\tau$ are bijections agreeing on $S \setminus R$, we have $\tau(S \setminus R) = \pi(S \setminus R)$ and hence $\tau(R) = \pi(R)$. Thus $\tau$ satisfies the same balance identities on $R$ with $\tau(R) \cap P = \pi(R) \cap P$, and~\eqref{eq:cut-conservation} follows.
\end{proof}

Notice that~\eqref{eq:cut-conservation} holds even if modifying $\pi$ inside $R$ creates internal cycles wholly contained in $R \setminus P$: those internal cycles cancel algebraically on both sides of the balance product.

A \emph{capacity-two wiring} on finite sets $(S, G)$ consists of a family of permutations $\pi_w \in \operatorname{Sym}(S)$ indexed by $w \in \{0, 1\}^G$ together with a query map $\mathrm{query} : S \to G \sqcup \{\bot_q\}$ such that:
\begin{enumerate}
  \item (\emph{locality}) whenever $\mathrm{query}(u) \ne k$, $\pi_{w[k \leftarrow v]}(u) = \pi_w(u)$ for all $w, v$;
  \item (\emph{capacity two}) for each $k \in G$, at most two wires $u \in S$ satisfy $\mathrm{query}(u) = k$.
\end{enumerate}
In the power bounds below, an average over the empty set is taken to be $0$ and a zeroth power is $1$.

For products of independent random transpositions and fixed permutations, the SauersML preprint~\cite[Theorem~2]{SauersML} gives a product bound for a common nonnegative function of the next pin. Its proof uses the chain rule for relative entropy and yields a simultaneous avoidance estimate for deterministic pins~\cite[Proposition~4]{SauersML}. We derive the product bound from Proposition~\ref{prop:read-product} and cut conservation, then apply it to an enlarged wiring that includes the random pins.

\begin{theorem}[Simultaneous exit bound for capacity-two wirings]\label{thm:power-test}
Let $(\pi_w, \mathrm{query})$ be a capacity-two wiring on $(S, G)$ equipped with a product law $\mu = \bigotimes_{k \in G} p_k$ on $\{0, 1\}^G$, and let $T \subseteq P \subseteq S$. For every target set $B \subseteq S$,
\begin{equation}\label{eq:power-test}
  \Pr_\mu\bigl(\forall i \in T,\ \sigma_{\pi_w, P}(i) \in B\bigr)
  \le \left(\frac{1}{\abs{T}} \sum_{i \in T} \Pr_\mu\bigl(\sigma_{\pi_w, P}(i) \in B\bigr)\right)^{\abs{T}}.
\end{equation}
\end{theorem}

\begin{proof}
For each $i \in P$, define an adaptive program $r_i$ by following the map $m_w(x) = x$ if $\pi_w(x) \in P$ and $m_w(x) = \pi_w(x)$ otherwise, setting $r_i(n)(w) = \{\mathrm{query}(m_w^t(i)) : 0 \le t < n\} \setminus \{\bot_q\}$. Each step adds at most one switch coordinate, and by induction on $n$ the trajectory $m_w^t(i)$ ($0 \le t \le n$) and record $r_i(n)(w)$ are unchanged by modifying any switch outside $r_i(n)(w)$. Since $i \in P$ implies $\mathrm{lag}(\pi_w, P, i) < \abs{S}$, the exit $\sigma_{\pi_w, P}(i) = \pi_w(m_w^{\abs{S}}(i))$ is recorded by $r_i(\abs{S} + 1)$.

Let $b : P \cup \{\bot\} \to (0, \infty)$ be strictly positive, and set $X_i(w) = b(\sigma_{\pi_w, P}(i))$ and $W(w) = \prod_{i \in T} X_i(w)$. If $i, j \in T$ are distinct and $k \in r_i(\abs{S}+1)(w) \cap r_j(\abs{S}+1)(w)$, then there exist wires $u, v$ visited from $i, j$ respectively before hitting $P$ with $\mathrm{query}(u) = \mathrm{query}(v) = k$. Because $i, j \in P$ are distinct, $u \ne v$. By the capacity-two property, $\{u, v\}$ contains every wire querying $k$, and both $u$ and $v$ lie in $R(\pi_w, P, T)$. Therefore, modifying $w$ at coordinate $k$ leaves $\pi_w(z)$ unchanged for every $z \notin R(\pi_w, P, T)$, and Lemma~\ref{lem:cut-conservation} gives $W(w[k \leftarrow a]) = W(w)$.

Proposition~\ref{prop:read-product} therefore yields $\E_\mu[\prod_{i \in T} b(\sigma_{\pi_w, P}(i))] \le \prod_{i \in T} \E_\mu[b(\sigma_{\pi_w, P}(i))]$. For any nonnegative $b \ge 0$, applying this to $b + r$ ($r > 0$) and letting $r \downarrow 0$ preserves the inequality. Taking $b(z) = \1_{\{z \in B\}}$ gives $\Pr_\mu(\forall i \in T,\, \sigma_{\pi_w, P}(i) \in B) \le \prod_{i \in T} \Pr_\mu(\sigma_{\pi_w, P}(i) \in B)$, and the arithmetic--geometric mean inequality yields~\eqref{eq:power-test} (for $T = \varnothing$ both sides equal $1$).
\end{proof}

\subsection{Switch-port coupling of random pins}\label{subsec:switch-ports}

We now incorporate an independent Bernoulli field of random pins $R \subseteq S$, with marginal probabilities $(q_x)_{x \in S}$, into the same product experiment before taking the $\abs{T}$-th power. Conditioning on $R$ first would put the expectation over $R$ outside the power, where Jensen's inequality runs in the wrong direction. Instead, we attach an external port and a two-way switch before every wire, as illustrated in Figure~\ref{fig:overview}(a). This construction has a weighted counterpart in the ghost slots of~\cite[Sec.~3.1]{OpenAISphere}, where each slot can exchange with a pinned auxiliary slot and cycles missing all pins receive weight two; the sparse-pin bound of~\cite[Proposition~3.1]{OpenAISphere} assumes an even torus side length $N$ in three dimensions and pin probability at least $N^{-5/2}$, whereas in our application the final pin probability is $\nu_0 / N^d$ with $\nu_0$ fixed.

\begin{theorem}[Unweighted simultaneous pin avoidance]\label{thm:random-power}
Let $(\pi_w, \mathrm{query})$ be a capacity-two wiring on $(S, G)$ with product switch law $\mu$, let $R \subseteq S$ be an independent random subset formed by including each wire $x \in S$ independently with probability $q_x \in [0, 1]$, and let $E, T \subseteq S$. Then
\begin{equation}\label{eq:random-power}
  \E_R\bigl[\Pr_\mu(T \subseteq B_{\pi_w, E \cup R})\bigr]
  \le \left(\frac{1}{\abs{T}} \sum_{x \in T}
      \E_R\bigl[\Pr_\mu\bigl(\sigma_{\pi_w, E \cup T \cup R}(x) \in T\bigr)\bigr]\right)^{\abs{T}}.
\end{equation}
\end{theorem}

\begin{proof}
Construct the tripled wire space $\widetilde S = S \sqcup S \sqcup S$, writing $\mathrm{core}(x)$, $\mathrm{mid}(x)$, and $\mathrm{port}(x)$ for the three copies of $x \in S$, and enlarge the switch index set to $\widetilde G = G \sqcup S$ with switch configuration $(w, r) \in \{0, 1\}^G \times \{0, 1\}^S$, where $r_x = 1$ represents $x \in R$. Define the permutation $\widetilde\pi_{w, r} \in \operatorname{Sym}(\widetilde S)$ by
\begin{align*}
  \widetilde\pi_{w, r}\bigl(\mathrm{core}(x)\bigr) &= \mathrm{mid}\bigl(\pi_w(x)\bigr), \\
  \widetilde\pi_{w, r}\bigl(\mathrm{mid}(x)\bigr) &= \begin{cases}
    \mathrm{port}(x) & r_x = 1, \\
    \mathrm{core}(x) & r_x = 0,
  \end{cases}
  \qquad
  \widetilde\pi_{w, r}\bigl(\mathrm{port}(x)\bigr) = \begin{cases}
    \mathrm{core}(x) & r_x = 1, \\
    \mathrm{port}(x) & r_x = 0.
  \end{cases}
\end{align*}
Setting $\widetilde{\mathrm{query}}(\mathrm{core}(x)) = \mathrm{query}(x)$ (with $\bot_q$ unchanged) and $\widetilde{\mathrm{query}}(\mathrm{mid}(x)) = \widetilde{\mathrm{query}}(\mathrm{port}(x)) = x$ (in $S$) makes $(\widetilde\pi, \widetilde{\mathrm{query}})$ a capacity-two wiring on $(\widetilde S, \widetilde G)$ under the product law $\widetilde\mu = \mu \otimes \bigotimes_{x \in S} \operatorname{Ber}(q_x)$.

Set $P = E \cup T$ and place deterministic cuts on $\widetilde P = \mathrm{core}(P) \cup \mathrm{port}(S)$. By induction on $\mathrm{lag}(\pi_w, P \cup R, x)$, for every wire $x \in S$ that is live under $P \cup R$ (in particular, every $x \in P$), the trajectory of $\widetilde\pi_{w, r}$ from $\mathrm{core}(x)$ steps $\mathrm{core}(z) \to \mathrm{mid}(\pi_w(z)) \to \mathrm{core}(\pi_w(z))$ as long as $\pi_w(z) \notin P \cup R$, and upon reaching the first exit $y = \sigma_{\pi_w, P \cup R}(x) \in P \cup R$ it stops at $\mathrm{port}(y) \in \widetilde P$ if $r_y = 1$ and at $\mathrm{core}(y) \in \widetilde P$ if $r_y = 0$. Consequently, for every wire $x$ live under $P \cup R$ and every $B \subseteq S$,
\[
  \sigma_{\widetilde\pi_{w, r}, \widetilde P}\bigl(\mathrm{core}(x)\bigr) \in \mathrm{core}(B)
  \iff \sigma_{\pi_w, P \cup R}(x) \in B \setminus R.
\]

Now suppose $T \subseteq B_{\pi_w, E \cup R}$. For each $x \in T$, its entire $\pi_w$-cycle is disjoint from $E \cup R$, so its first return to $E \cup T \cup R = P \cup R$ must lie in $T \setminus R$; thus $\sigma_{\widetilde\pi_{w, r}, \widetilde P}(\mathrm{core}(x)) \in \mathrm{core}(T)$ for every $x \in T$. Applying Theorem~\ref{thm:power-test} to the enlarged wiring with cut set $\widetilde P$, test set $\mathrm{core}(T) \subseteq \widetilde P$, and target $\mathrm{core}(T)$, and then relaxing $T \setminus R \subseteq T$ on the right-hand side, yields~\eqref{eq:random-power}.
\end{proof}

\subsection{Circuit schedules}\label{subsec:circuits}

Let $X$ be a finite vertex set with volume $\abs{X}$. A \emph{bond} on $X$ is an ordered pair $e = (e_-, e_+)$ of distinct vertices $e_- \ne e_+$; write $e.\mathrm{Touch}(x)$ for $x \in \{e_-, e_+\}$. A \emph{circuit} $C$ on $(I, X)$ consists of a finite phase set $I$ with a distinguished phase $i_0 \in I$, a cyclic permutation $\mathrm{next} \in \operatorname{Sym}(I)$ consisting of a single cycle of length $\abs{I}$, and a bond map $e : I \to \mathrm{Bond}(X)$. For each switch configuration $w \in \{0, 1\}^I$, let $\alpha_w(i) \in \operatorname{Sym}(X)$ be the transposition $(e(i)_-\ e(i)_+)$ if $w_i = 1$ and the identity if $w_i = 0$, and define the space-time permutation $\pi_w \in \operatorname{Sym}(I \times X)$ by
\[
  \pi_w(i, x) = \bigl(\mathrm{next}(i),\ \alpha_w(i)(x)\bigr).
\]
Setting $\mathrm{query}(i, x) = i$ if $e(i).\mathrm{Touch}(x)$ and $\bot_q$ otherwise makes $C$ a capacity-two wiring on $(I \times X, I)$. For any pin set $P \subseteq I \times X$ and phase $i \in I$, write $(B_P)_i = \{x \in X : (i, x) \in B_{\pi_w, P}\}$ for the $i$-th phase slice of unpinned cycles. Because $\pi_w$ maps $\{i\} \times (B_P)_i$ bijectively onto $\{\mathrm{next}(i)\} \times (B_P)_{\mathrm{next}(i)}$ and $\mathrm{next}$ acts transitively on $I$, all phase slices have the exact same cardinality:
\begin{equation}\label{eq:slice-balance}
  \abs{(B_P)_i} = \abs{(B_P)_{i_0}} \qquad \text{for all } i \in I.
\end{equation}

Every duplicate-free list $\mathrm{order} = [i_0, i_1, \dots, i_{m-1}]$ enumerating $I$ defines a \emph{linear schedule} whose cyclic permutation sends $i_r \mapsto i_{r+1 \bmod m}$ and whose one-period spatial permutation is $\psi_w = \alpha_w(i_{m-1}) \circ \dots \circ \alpha_w(i_0) \in \operatorname{Sym}(X)$. Because $\mathrm{next}^k(i_0) = i_0$ if and only if $\abs{I} \mid k$, a vertex $y \in X$ lies in the phase-$i_0$ companion set $\{y \in X : \exists k \in \Nat,\, \pi_w^k(i_0, x) = (i_0, y)\}$ if and only if $y \in \Orb_X(\psi_w, x)$. Hence the space-time pair observable
\[
  \mathrm{paired}(w) = \frac{1}{\abs{X}^2} \sum_{x \in X} \abs{\{y \in X : \exists k \in \Nat,\, \pi_w^k(i_0, x) = (i_0, y)\}}
\]
coincides identically with $\pmass(X, \psi_w)$. Moreover, suppose the bond list along $\mathrm{order}$ consists of $J$ copies of a single ordering $b$ of a bond set $\cE$. Any cyclic shift starting at a phase $i \in I$ then consists of $J$ copies of a cyclic shift of $b$, hence $J$ consecutive complete sweeps of $\cE$; whenever $2n \le J$, this splits $\mathrm{tour}(i) = L^{\flat} \mathbin{+\!+} m \mathbin{+\!+} (R^{\flat})^{\mathrm{rev}}$, where $L$ and $R$ each consist of $n$ complete sweeps of $\cE$.

We remark that in the single-period case $P = \{i_0\} \times X$, the exit map on phase $i_0$ is simply $\psi_w$. For $A, D \subseteq X$, the event $\psi_w(A) \subseteq D$ is equivalent to $A \subseteq \psi_w^{-1}(D)$; under a product law, applying the swaps in reverse order to $D$ produces a strongly Rayleigh random set by closure under partial symmetrization~\cite{BBL}, so negative association yields the product bound (whose continuous-time analogue follows from comparing symmetric exclusion with independent walkers~\cite{GRV}). For general pin sets $P$, however, trajectories may revisit the same switches over multiple periods, which is why the adaptive exposure bound of Theorems~\ref{thm:power-test} and~\ref{thm:random-power} is needed.

\section{Bootstrap induction and continuation}\label{sec:bootstrap}

In this section we turn an abstract one-point return-probability estimate on a finite space-time circuit into an unconditional lower bound on the expected two-point cycle-sharing mass. The argument proceeds through four elementary steps: downward induction over deterministic pin sets, pin thinning, uniform sampling with real-parameter continuation, and a first-moment union bound along cycles.

\subsection{Pin fields and the abstract one-point hypothesis}\label{subsec:bootstrap-setup}

Fix a finite circuit $C$ on $(I, X)$ with distinguished phase $i_0 \in I$, volume $\abs{X} > 0$, and independent switch law $\mu = \bigotimes_{i \in I} p_i$ on $\{0, 1\}^I$. Fix \emph{bootstrap levels} $(p, \delta, m_*)$ satisfying
\begin{equation}\label{eq:levels}
  0 < \delta, \qquad 4096\,\delta \le p < 1, \qquad m_* \in \Nat_{\ge 1}, \qquad 2 \cdot 2^{-m_*} < \frac{\delta}{8}.
\end{equation}
Define the auxiliary pin-count function $K(r, \rho) = 1024\,r / \rho$ for $r \in \Nat$ and $\rho > 0$, and set the terminal mean pin count
\[
  \nu_0 = K(m_*, \delta) = \frac{1024\,m_*}{\delta} > 0.
\]

For any phase $i \in I$ and real number $\nu \in \R$, write $\mathrm{pinLaw}(i, \nu)$ for the distribution of the random pin set $\{i\} \times \cF \subseteq I \times X$, where $\cF \subseteq X$ includes each vertex independently with probability $\operatorname{clamp}_{[0, 1]}(\nu / \abs{X})$. Note that $\mathrm{pinLaw}(i, \nu)$ is an independent Bernoulli field on $I \times X$ (with probability $0$ off slice $i$), and the independent union $M_1 \cup M_2$ of two Bernoulli pin laws is again a Bernoulli pin law (characterized uniquely by its void probabilities $\Pr(A \cap R = \varnothing)$). For $\nu \in \R$, we abbreviate $\cR_\nu \sim \mathrm{pinLaw}(i_0, \nu)$; its mean cardinality is $\nu$ when $\nu \in [0, \abs{X}]$.

Given a pin set $P \subseteq I \times X$ and clock configuration $w \in \{0, 1\}^I$, define the \emph{good event}
\[
  G(P, w) \iff \abs{(B_{\pi_w, P})_{i_0}} \le \delta \abs{X},
\]
and set
\[
  q(\nu) = \E_{\cR_\nu}\bigl[\Pr_\mu(\neg G(\cR_\nu, w))\bigr].
\]
Notice that enlarging $P$ shrinks $B_{\pi_w, P}$ and therefore preserves $G(P, w)$. Fix a class $\mathcal S \subseteq \mathcal P(X)$ of \emph{sparse} spatial subsets. For a probability law $M$ on subsets of $I \times X$ and a deterministic pin set $E \subseteq I \times X$, we say that $\mathrm{SparseBound}(M, E)$ holds if for every phase $i \in I$ and every $T \in \mathcal S$,
\begin{equation}\label{eq:sparse-bound}
  \E_{R \sim M}\bigl[\Pr_\mu\bigl(G(E \cup R, w) \text{ and } \{i\} \times T \subseteq B_{\pi_w, E \cup R}\bigr)\bigr] \le p^{\abs{T}}.
\end{equation}
Write
\[
  \mathrm{testMean}(E, i, T, M) = \frac{1}{\abs{T}} \sum_{x \in T} \E_{R \sim M}\Bigl[\Pr_\mu\bigl(\sigma_{\pi_w, E \cup (\{i\} \times T) \cup R}(i, x) \in \{i\} \times T\bigr)\Bigr].
\]

\begin{definition}[Abstract one-point hypothesis]\label{def:one-point}
We say that $(C, \mu)$ satisfies $\mathrm{OnePoint}(p, \delta, m_*, \mathcal S)$ if for every deterministic pin set $E \subseteq I \times X$, phase $i \in I$, nonempty sparse set $T \in \mathcal S$, level $\rho \in [\delta, p]$, and arbitrary probability law $A$ on subsets of $I \times X$, setting $K = K(\abs{T}, \rho) = 1024 \abs{T}/\rho$ and $M = A \cup \mathrm{pinLaw}(i, K)$ (independent union), the two hypotheses
\begin{align}
  \E_{R \sim M}\bigl[\Pr_\mu\bigl(\neg G(E \cup (\{i\} \times T) \cup R, w)\bigr)\bigr] &\le \frac{\delta}{8}, \label{eq:op-bad}\\
  \forall U \subseteq I \times X, \qquad \mathrm{SparseBound}\bigl(M, E \cup (\{i\} \times T) \cup U\bigr) & \label{eq:op-sparse}
\end{align}
imply $\mathrm{testMean}(E, i, T, M) \le \rho / 2$.
\end{definition}

\subsection{Pin addition and thinning}\label{subsec:add-thin}

\begin{lemma}[Downward induction for sparse missed-mass bounds]\label{lem:add-pins}
Assume $\mathrm{OnePoint}(p, \delta, m_*, \mathcal S)$ and suppose that every $T \in \mathcal S$ satisfies $2 K(\abs{T}, \delta) \le \abs{X}$. If $\nu \in \R$ satisfies $q(\nu) \le \delta / 8$, then $\mathrm{SparseBound}(\mathrm{pinLaw}(i_0, \nu), E)$ holds for every deterministic pin set $E \subseteq I \times X$.
\end{lemma}

\begin{proof}
We proceed by strong downward induction on $E \subseteq I \times X$ (equivalently, by induction on $\abs{(I \times X) \setminus E}$). Fix $E \subseteq I \times X$, a phase $i \in I$, and a sparse set $T \in \mathcal S$. If $T = \varnothing$, then $p^{\abs{T}} = 1$ and~\eqref{eq:sparse-bound} is trivial. If $\{i\} \times T \subseteq E$ with $T \ne \varnothing$, then no point of $\{i\} \times T$ can lie in $B_{\pi_w, E \cup R}$ because pins are live, so the left-hand side of~\eqref{eq:sparse-bound} is $0 \le p^{\abs{T}}$.

Assume now that $T \ne \varnothing$ and $\{i\} \times T \not\subseteq E$. Set $K = K(\abs{T}, p) = 1024 \abs{T} / p$ and form the independent union $M = \mathrm{pinLaw}(i_0, \nu) \cup \mathrm{pinLaw}(i, K)$. We first verify the two hypotheses of Definition~\ref{def:one-point} at $\rho = p$ and $A = \mathrm{pinLaw}(i_0, \nu)$. Since adding pins preserves $G$, we have
\[
  \E_{R \sim M}\bigl[\Pr_\mu(\neg G(E \cup (\{i\} \times T) \cup R, w))\bigr]
  \le q(\nu) \le \frac{\delta}{8}.
\]
For any deterministic $U \subseteq I \times X$ and any realization $V$ of $\mathrm{pinLaw}(i, K)$, the set $E' = E \cup (\{i\} \times T) \cup U \cup V$ strictly contains $E$ (because $\{i\} \times T \not\subseteq E$). By the downward induction hypothesis, $\mathrm{SparseBound}(\mathrm{pinLaw}(i_0, \nu), E')$ holds for every $V$; averaging over $V \sim \mathrm{pinLaw}(i, K)$ establishes $\mathrm{SparseBound}(M, E \cup (\{i\} \times T) \cup U)$. Hence $\mathrm{OnePoint}$ yields $\mathrm{testMean}(E, i, T, M) \le p/2$. Since $M$ is a Bernoulli pin law, Theorem~\ref{thm:random-power} gives
\begin{equation}\label{eq:add-miss}
  \E_{R \sim M}\bigl[\Pr_\mu(\{i\} \times T \subseteq B_{\pi_w, E \cup R})\bigr]
  \le \left(\frac{p}{2}\right)^{\abs{T}}.
\end{equation}

On the other hand, fix realizations $R_0$ of $\mathrm{pinLaw}(i_0, \nu)$ and $w$ such that $G(E \cup R_0, w)$ and $\{i\} \times T \subseteq B_{\pi_w, E \cup R_0}$ both hold. Write $Z = B_{\pi_w, E \cup R_0}$ and $j = \abs{Z_i}$; by slice balance~\eqref{eq:slice-balance}, $j = \abs{Z_{i_0}} \le \delta \abs{X}$. An independent draw $F \sim \mathrm{pinLaw}(i, K)$ avoids $Z$ if and only if its phase-$i$ sites avoid $Z_i$, which occurs with probability $(1 - x)^j$, where $x = K / \abs{X}$. Because $K \le K(\abs{T}, \delta)$ and $2 K(\abs{T}, \delta) \le \abs{X}$, we have $0 \le x \le 1/2$, whence $1 - x \ge \ee^{-2x}$ (since $(1 - x)\ee^{2x} \ge (1 - x)(1 + 2x) = 1 + x(1 - 2x) \ge 1$). Using $j \le \delta \abs{X}$ and $4096 \delta \le p$ gives
\[
  (1 - x)^j \ge \ee^{-2 j x} \ge \exp\!\left(-\abs{T}\,\frac{2048\,\delta}{p}\right)
  \ge \left(1 - \frac{2048\,\delta}{p}\right)^{\abs{T}} \ge 2^{-\abs{T}}.
\]
Whenever $F$ avoids $Z$, every cycle in $Z$ remains unpinned under $E \cup R_0 \cup F$, so $\{i\} \times T \subseteq B_{\pi_w, E \cup R_0 \cup F}$. Integrating over $(R_0, w)$ shows that the left-hand side of~\eqref{eq:sparse-bound} multiplied by $2^{-\abs{T}}$ is at most the left-hand side of~\eqref{eq:add-miss}. Canceling $2^{-\abs{T}}$ yields~\eqref{eq:sparse-bound}.
\end{proof}

\begin{lemma}[Pin thinning]\label{lem:thinning}
Assume $\mathrm{OnePoint}(p, \delta, m_*, \mathcal S)$ and suppose that every $T \in \mathcal S$ satisfies $2 K(\abs{T}, \delta) \le \abs{X}$. Let $\nu \in [\nu_0, \abs{X}]$ satisfy $q(\nu) \le \delta / 8$. Then for every sparse set $T \in \mathcal S$ of cardinality $\abs{T} = m_*$,
\begin{equation}\label{eq:thin-bound}
  \E_{\cR_\nu}\bigl[\Pr_\mu\bigl(T \subseteq (B_{\pi_w, \cR_\nu})_{i_0}\bigr)\bigr] \le \left(\frac{\delta}{2}\right)^{m_*}.
\end{equation}
\end{lemma}

\begin{proof}
Because $T \in \mathcal S$ has size $m_*$, we have $2 \nu_0 = 2 K(m_*, \delta) \le \abs{X}$, and in particular $\nu_0 < \abs{X}$. Set $t = (\nu - \nu_0) / (\abs{X} - \nu_0) \in [0, 1]$, and let $A$ be the independent Bernoulli pin law placing each site of slice $i_0$ with probability $t$. Then $(1 - t)(1 - \nu_0 / \abs{X}) = 1 - \nu / \abs{X}$, so matching void probabilities gives the exact independent decomposition
\[
  A \cup \mathrm{pinLaw}(i_0, \nu_0) = \mathrm{pinLaw}(i_0, \nu).
\]
We apply Definition~\ref{def:one-point} with $E = \varnothing$, $i = i_0$, $\rho = \delta$, and this law $A$, so $K = K(m_*, \delta) = \nu_0$ and $M = \mathrm{pinLaw}(i_0, \nu)$. Hypothesis~\eqref{eq:op-bad} holds because adding $\{i_0\} \times T$ preserves $G$ and $q(\nu) \le \delta / 8$, while hypothesis~\eqref{eq:op-sparse} holds by Lemma~\ref{lem:add-pins}. Thus $\mathrm{testMean}(\varnothing, i_0, T, \mathrm{pinLaw}(i_0, \nu)) \le \delta / 2$, and applying Theorem~\ref{thm:random-power} (keeping all of $\cR_\nu$) directly yields~\eqref{eq:thin-bound}.
\end{proof}

\subsection{Continuation and first-moment recovery}\label{subsec:continuation}

Let $f : \{1, \dots, m_*\} \to X$ denote $m_*$ independent uniformly chosen vertices of $X$ (sampled with replacement), and write $\mathrm{im}(f) \subseteq X$ for the set of distinct vertices visited by $f$. Call a subset $T \subseteq X$ \emph{eligible} if $T \in \mathcal S$ and $\abs{T} = m_*$. We say that \emph{few exceptions} hold if
\begin{equation}\label{eq:few-exceptions}
  \Pr_f\bigl(\mathrm{im}(f) \text{ is not eligible}\bigr) \le \frac{\delta^{m_*}}{2}.
\end{equation}

\begin{proposition}[Real-parameter continuation]\label{prop:continuation}
Assume $\mathrm{OnePoint}(p, \delta, m_*, \mathcal S)$,~\eqref{eq:few-exceptions}, $\nu_0 \le \abs{X}$, and $2 K(\abs{T}, \delta) \le \abs{X}$ for every $T \in \mathcal S$. Then
\begin{equation}\label{eq:q-terminal}
  q(\nu_0) < \frac{\delta}{8}.
\end{equation}
\end{proposition}

\begin{proof}
We first prove the bootstrap improvement: for any $\nu \in [\nu_0, \abs{X}]$, if $q(\nu) \le \delta/8$ then $q(\nu) < \delta/8$. Fix any subset $Z \subseteq X$ with $\abs{Z} > \delta \abs{X}$. Then $\Pr_f(\mathrm{im}(f) \subseteq Z) = (\abs{Z}/\abs{X})^{m_*} > \delta^{m_*}$, so~\eqref{eq:few-exceptions} gives
\[
  \Pr_f\bigl(\mathrm{im}(f) \text{ is eligible and } \mathrm{im}(f) \subseteq Z\bigr)
  \ge \Pr_f\bigl(\mathrm{im}(f) \subseteq Z\bigr) - \Pr_f\bigl(\mathrm{im}(f) \text{ is not eligible}\bigr)
  \ge \frac{\delta^{m_*}}{2}.
\]
Applying this to $Z = (B_{\pi_w, \cR_\nu})_{i_0}$ on the event $\{\neg G(\cR_\nu, w)\}$, taking expectation over $(\cR_\nu, w)$, exchanging expectations with $f$, and invoking Lemma~\ref{lem:thinning} for each eligible $\mathrm{im}(f)$ gives
\[
  q(\nu)\,\frac{\delta^{m_*}}{2}
  \le \E_f\Bigl[\1_{\{\mathrm{im}(f) \text{ eligible}\}}\,
      \E_{\cR_\nu}\bigl[\Pr_\mu\bigl(\mathrm{im}(f) \subseteq (B_{\pi_w, \cR_\nu})_{i_0}\bigr)\bigr]\Bigr]
  \le \left(\frac{\delta}{2}\right)^{m_*}.
\]
Dividing by $\delta^{m_*} / 2$ yields $q(\nu) \le 2 \cdot 2^{-m_*} < \delta / 8$ by~\eqref{eq:levels}.

Now observe that $q(\nu)$ is a finite sum of products of clamped affine functions $\operatorname{clamp}_{[0,1]}(\nu/\abs{X})$ and $1 - \operatorname{clamp}_{[0,1]}(\nu/\abs{X})$, hence continuous on $\R$. At $\nu = \abs{X}$, every site of slice $i_0$ receives a pin with probability $1$, so $(B_{\pi_w, \cR_{\abs{X}}})_{i_0} = \varnothing$ almost surely and $q(\abs{X}) = 0 < \delta/8$. If $q(\nu_0) \ge \delta/8$, the intermediate value theorem on $[\nu_0, \abs{X}]$ would produce $\nu \in [\nu_0, \abs{X}]$ with $q(\nu) = \delta/8$, contradicting the strict implication $q(\nu) \le \delta/8 \implies q(\nu) < \delta/8$.
\end{proof}

\begin{theorem}[First-moment recovery of pair mass]\label{thm:pair-bound}
Under the hypotheses of Proposition~\ref{prop:continuation},
\begin{equation}\label{eq:pair-bound}
  \E_\mu[\mathrm{paired}] \ge \frac{1}{2\nu_0}.
\end{equation}
\end{theorem}

\begin{proof}
Write $z(R, w) = \abs{(B_{\pi_w, R})_{i_0}} / \abs{X} \in [0, 1]$. On $G(R, w)$ we have $z(R, w) \le \delta$, and off $G(R, w)$ we have $z(R, w) \le 1$; hence Proposition~\ref{prop:continuation} and~\eqref{eq:levels} give
\[
  \E_{\cR_{\nu_0}}\bigl[\E_\mu[z(\cR_{\nu_0}, w)]\bigr]
  \le \delta + q(\nu_0) < \frac{9}{8}\delta < \frac{1}{2}.
\]
On the other hand, fix $w \in \{0, 1\}^I$ and $x \in X$. Let $C_0(w, x) = \{y \in X : \exists n \in \Nat,\, \pi_w^n(i_0, x) = (i_0, y)\}$. If $x \notin (B_{\pi_w, \cR_{\nu_0}})_{i_0}$, then $(i_0, x)$ reaches $\cR_{\nu_0}$ in a positive number of steps, so some $y \in C_0(w, x)$ belongs to the phase-$i_0$ pin set. By a union bound over $y \in C_0(w, x)$,
\[
  \Pr_{\cR_{\nu_0}}\bigl(x \notin (B_{\pi_w, \cR_{\nu_0}})_{i_0}\bigr)
  \le \abs{C_0(w, x)}\,\frac{\nu_0}{\abs{X}}.
\]
Averaging over a uniform $x \in X$ gives $\E_{\cR_{\nu_0}}[1 - z(\cR_{\nu_0}, w)] \le \nu_0\,\mathrm{paired}(w)$. Taking expectation over $w \sim \mu$ yields
\[
  \frac{1}{2} \le 1 - \E_{\cR_{\nu_0}}\bigl[\E_\mu[z(\cR_{\nu_0}, w)]\bigr]
  \le \nu_0\,\E_\mu[\mathrm{paired}],
\]
and dividing by $\nu_0 > 0$ proves~\eqref{eq:pair-bound}.
\end{proof}

\section{The conditioned harmonic equation}\label{sec:harmonic}

To prove the one-point bound of Definition~\ref{def:one-point}, we fix a pin set $P$ and condition on the union $O = B_{\pi_w, P}$ of all space-time cycles that avoid $P$. Although exposing $O$ can alter the conditional swap probability of an individual gate whose inputs lie outside $O$, this section shows that the conditioned one-point exit probabilities still obey an exact linear harmonic equation driven by the \emph{original} prior swap probabilities on free gates and by the realized deterministic bijection on every other gate (whose choice is immaterial when both inputs lie in $O$). From this equation we deduce a two-end $\ell^2$ energy bound across one period.

\subsection{Flip invariance of the output gap}\label{subsec:flip-gap}

Let $S$ be a finite set of wires, $P \subseteq S$ a pin set, and $\pi \in \operatorname{Sym}(S)$. Recall the first-exit map $\sigma_{\pi, P}$ from Section~\ref{subsec:wirings} and define the \emph{arrival} exit map
\[
  \mathrm{arr}_{\pi, P}(z) = \begin{cases}
    z & \text{if } z \in P, \\
    \sigma_{\pi, P}(z) & \text{if } z \notin P,
  \end{cases}
\]
so that $\mathrm{arr}_{\pi, P}(\pi(z)) = \sigma_{\pi, P}(z)$ for every $z \in S$.

Two permutations $\pi, \tau \in \operatorname{Sym}(S)$ differ by a \emph{flip} at inputs $(x, y)$ if $\tau(x) = \pi(y)$, $\tau(y) = \pi(x)$, and $\tau(z) = \pi(z)$ for all $z \notin \{x, y\}$. Given a subset $O \subseteq S$ and a payoff $b : P \cup \{\bot\} \to \R$, define the output gap at fixed destinations $(u, v)$ by
\[
  \mathrm{gap}_{P, O, b}(\pi; u, v) = \1_{\{B_{\pi, P} = O\}} \bigl(b(\mathrm{arr}_{\pi, P}(v)) - b(\mathrm{arr}_{\pi, P}(u))\bigr).
\]

\begin{lemma}[Flip invariance of the gap]\label{lem:flip-gap}
Suppose $\pi, \tau \in \operatorname{Sym}(S)$ differ by a flip at $(x, y)$, and let $O \subseteq S$ satisfy $x \notin O$ and $y \notin O$. Then
\begin{equation}\label{eq:flip-gap}
  \mathrm{gap}_{P, O, b}\bigl(\tau; \pi(x), \pi(y)\bigr)
  = \mathrm{gap}_{P, O, b}\bigl(\pi; \pi(x), \pi(y)\bigr).
\end{equation}
\end{lemma}

\begin{proof}
By symmetry between $(\pi, x, y)$ and $(\tau, y, x)$ (since $\tau(y) = \pi(x)$ and $\tau(x) = \pi(y)$), it suffices to show that whenever the right-hand side of~\eqref{eq:flip-gap} is nonzero, the two sides are equal.

Suppose $\mathrm{gap}_{P, O, b}(\pi; \pi(x), \pi(y)) \ne 0$. Then necessarily $B_{\pi, P} = O$, so $x$ and $y$ are both live under $(\pi, P)$, and
\[
  \sigma_{\pi, P}(x) = \mathrm{arr}_{\pi, P}(\pi(x)) \ne \mathrm{arr}_{\pi, P}(\pi(y)) = \sigma_{\pi, P}(y).
\]
We claim that for every live wire $z$ with $\sigma_{\pi, P}(z) = \sigma_{\pi, P}(x)$ and $\mathrm{lag}(\pi, P, z) < \mathrm{lag}(\pi, P, x)$, we have $\sigma_{\tau, P}(z) = \sigma_{\pi, P}(z)$. Indeed, by induction on $\mathrm{lag}(\pi, P, z)$: such a wire satisfies $z \ne x$ (strictly smaller lag) and $z \ne y$ (different exit), so $\tau(z) = \pi(z)$; if $\pi(z) \in P$ then $\sigma_{\tau, P}(z) = \pi(z) = \sigma_{\pi, P}(z)$, while if $\pi(z) \notin P$ then $\pi(z)$ has strictly smaller lag and the same exit as $z$, so the induction hypothesis applies.

Tracing from $\tau(y) = \pi(x)$ therefore stays identical to $\pi$ until reaching $P$, giving $\sigma_{\tau, P}(y) = \sigma_{\pi, P}(x)$. In particular $y$ is live under $\tau$, and symmetrically $\sigma_{\tau, P}(x) = \sigma_{\pi, P}(y)$, so $x$ is live under $\tau$. Moreover, every $w \in B_{\pi, P}$ is distinct from $x$ and $y$ (which are live), so $\tau(w) = \pi(w) \in B_{\pi, P}$; iterating shows $B_{\pi, P} \subseteq B_{\tau, P}$. Applying the same argument with $\pi$ and $\tau$ interchanged (since $x, y$ are live under $\tau$ with distinct exits) yields $B_{\tau, P} = B_{\pi, P} = O$. Finally,
\[
  \mathrm{arr}_{\tau, P}(\pi(x)) = \mathrm{arr}_{\tau, P}(\tau(y)) = \sigma_{\tau, P}(y) = \sigma_{\pi, P}(x) = \mathrm{arr}_{\pi, P}(\pi(x)),
\]
and symmetrically $\mathrm{arr}_{\tau, P}(\pi(y)) = \mathrm{arr}_{\pi, P}(\pi(y))$, proving~\eqref{eq:flip-gap}.
\end{proof}

\subsection{Exact local harmonic equation}\label{subsec:local-harmonic}

Consider now a finite circuit $C$ on $(I, X)$ with product switch law $\mu = \bigotimes_{i \in I} p_i$ on $\{0, 1\}^I$, pin set $P \subseteq I \times X$, target set $B \subseteq I \times X$, and realized configuration $\omega \in \{0, 1\}^I$. Write $O = B_{\pi_\omega, P}$ for the exposed unpinned cycle set, with phase slices $O_i = \{x \in X : (i, x) \in O\}$.

For each phase $i \in I$, call gate $i$ \emph{free} (for $P, \omega$) if both endpoints $e(i)_-, e(i)_+$ lie outside $O_i$. Define the conditioned bond-averaging operator $\cH = \cH(C, p, P, \omega)$ at phase $i$ by
\begin{equation}\label{eq:heat-weight}
  t_i = \begin{cases}
    p_i(1) & \text{if gate } i \text{ is free}, \\
    \1_{\{\omega_i = 1\}} & \text{otherwise},
  \end{cases}
  \qquad
  (\cH_i g)(x) = (1 - t_i)\,g(x) + t_i\,g\bigl(\mathrm{swap}_{e(i)}(x)\bigr),
\end{equation}
where $\mathrm{swap}_{e(i)}$ transposes $e(i)_-$ and $e(i)_+$ and fixes all other sites. Note that $t_i \in [0, 1]$ for all $i$, so $\cH_i$ is symmetric and doubly stochastic on $\ell^2(X)$.

Define the conditioned arrival and departure probabilities of hitting $B$ by
\begin{align*}
  f_i(x) &= \E_\mu\bigl[\1_{\{\mathrm{arr}_{\pi_w, P}(i, x) \in B\}} \bigm| B_{\pi_w, P} = O\bigr], \\
  v_i(x) &= \E_\mu\bigl[\1_{\{\sigma_{\pi_w, P}(i, x) \in B\}} \bigm| B_{\pi_w, P} = O\bigr],
\end{align*}
where for any finite event $E$ we follow the standard ratio convention $\E_\mu[\1_E h]/\Pr_\mu(E)$ (evaluating to $0$ on zero-probability cells).

\begin{theorem}[Conditioned one-point harmonic equation]\label{thm:harmonic}
For every phase $i \in I$ and every configuration $\omega \in \{0, 1\}^I$,
\begin{equation}\label{eq:harmonic}
  v_i = \cH_i\, f_{\mathrm{next}(i)}.
\end{equation}
\end{theorem}

\begin{proof}
Fix $i \in I$ and $x \in X$, and set $b(z) = \1_{\{z \in B\}}$.

\emph{Case 1: Gate $i$ is not free.} If $x \in O_i$, then $(i, x) \in O$ and its image $(\mathrm{next}(i), \alpha_\omega(i)(x))$ also lies in $O$ (hence outside $P$), so on $\{B_{\pi_w, P} = O\}$ both $\sigma_{\pi_w, P}(i, x)$ and $\mathrm{arr}_{\pi_w, P}(\mathrm{next}(i), \alpha_\omega(i)(x))$ equal $\bot$, giving $v_i(x) = 0 = f_{\mathrm{next}(i)}(\alpha_\omega(i)(x))$. If $x \notin O_i$ and $e(i)$ does not touch $x$, then $\pi_w(i, x) = (\mathrm{next}(i), x)$ deterministically for all $w$. If $x \notin O_i$ and $x \in \{e(i)_-, e(i)_+\}$, then the other endpoint $y$ of $e(i)$ must belong to $O_i$ (since gate $i$ is not free). For any $w$ with $B_{\pi_w, P} = O$, invariance of $O$ forces $\pi_w(i, x) \notin O$ and $\pi_\omega(i, y) \in O$, which uniquely determines $w_i = \omega_i$ and hence $\pi_w(i, x) = \pi_\omega(i, x) = (\mathrm{next}(i), \alpha_\omega(i)(x))$. Thus in all subcases $v_i(x) = f_{\mathrm{next}(i)}(\alpha_\omega(i)(x)) = (\cH_i f_{\mathrm{next}(i)})(x)$ since $t_i = \1_{\{\omega_i = 1\}}$.

\emph{Case 2: Gate $i$ is free.} If $e(i)$ does not touch $x$, then $\pi_w(i, x) = (\mathrm{next}(i), x)$ for all $w$, giving $v_i(x) = f_{\mathrm{next}(i)}(x) = (\cH_i f_{\mathrm{next}(i)})(x)$. Suppose $x = e(i)_-$ (the case $x = e(i)_+$ is identical by symmetry) and set $y = e(i)_+$, $u = (\mathrm{next}(i), x)$, $v = (\mathrm{next}(i), y)$. Since $(i, x), (i, y) \notin O$, Lemma~\ref{lem:flip-gap} implies that the function $w \mapsto \mathrm{gap}_{P, O, b}(\pi_w; u, v)$ ignores coordinate $i$. Moreover, for every $w \in \{0, 1\}^I$, since $\pi_w(i, x)$ equals $u$ when $w_i = 0$ and $v$ when $w_i = 1$,
\[
  \1_{\{B_{\pi_w, P} = O\}}\, b\bigl(\sigma_{\pi_w, P}(i, x)\bigr)
  = \1_{\{B_{\pi_w, P} = O\}}\, b\bigl(\mathrm{arr}_{\pi_w, P}(u)\bigr)
    + \1_{\{w_i = 1\}}\, \mathrm{gap}_{P, O, b}(\pi_w; u, v).
\]
Taking expectation under $\mu$ and applying~\eqref{eq:ignore-mul} at coordinate $i$ replaces $\1_{\{w_i = 1\}}$ by its prior expectation $p_i(1)$:
\begin{align*}
  \E_\mu\bigl[\1_{\{B_{\pi_w, P} = O\}}\, b(\sigma_{\pi_w, P}(i, x))\bigr]
  &= (1 - p_i(1))\,\E_\mu\bigl[\1_{\{B_{\pi_w, P} = O\}}\, b(\mathrm{arr}_{\pi_w, P}(u))\bigr] \\
  &\quad + p_i(1)\,\E_\mu\bigl[\1_{\{B_{\pi_w, P} = O\}}\, b(\mathrm{arr}_{\pi_w, P}(v))\bigr].
\end{align*}
On a null cell both sides vanish; otherwise, dividing by $\Pr_\mu(B_{\pi_w, P} = O) > 0$ yields $v_i(x) = (1 - p_i(1)) f_{\mathrm{next}(i)}(x) + p_i(1) f_{\mathrm{next}(i)}(y) = (\cH_i f_{\mathrm{next}(i)})(x)$.
\end{proof}

\begin{remark}[Schur-complement interpretation]\label{rem:schur}
Assume $\mu(\omega) > 0$. In matrix form, Theorem~\ref{thm:harmonic} states that $v = K f$ on $I \times X$, where $K$ is the stochastic transition matrix of $\cH$, $f = \1_B$ on $P$, $f = 0$ on $O$, and $f = v$ on the interior wires $Q = (I \times X) \setminus (P \cup O)$. Every wire in $Q$ has a positive-probability path under $\pi_\omega$ to $P$, so $I - K_{QQ}$ is invertible and the boundary-to-boundary return kernel on $P$ is given by the Schur complement $K_{PP} + K_{PQ}(I - K_{QQ})^{-1} K_{QP}$ (verified for arbitrary finite circuits via Cramer's rule in \code{scripts/Schur.lean}, and tested in exact arithmetic across all $720$ output permutations of three binary switches on six wires with two pin layouts in \code{scripts/check_examples.py}). Compare the determinant formula for the conditional next-pin kernel in~\cite[Proposition~4.3]{OpenAI2026}. Here the gate-flip identity gives the local equation~\eqref{eq:harmonic} directly, which suffices for the proof below.
\end{remark}

\subsection{Two-end energy inequality}\label{subsec:two-ends}

The following estimate is a discrete version of the two-end dissipation argument in~\cite[Lemma~7.1]{OpenAI2026}. For a finite list of phases $l = [i_1, \dots, i_r]$, write $\cH_l g = \cH_{i_r} \cdots \cH_{i_1} g$ for the left-to-right composition of the single-step averaging operators~\eqref{eq:heat-weight}, and write $l^{\mathrm{rev}} = [i_r, \dots, i_1]$. Equip $\R^X$ with the counting-measure inner product $\ip{f}{g} = \sum_{x \in X} f(x) g(x)$ and norm $\norm{f}_2^2 = \ip{f}{f}$. For a single bond $e$ and weight $t \in [0, 1]$, direct expansion on $\{e_-, e_+\}$ verifies that $\cH_i$ is monotone, preserves $[0, 1]$-valued functions and constants, is self-adjoint ($\ip{\cH_i f}{g} = \ip{f}{\cH_i g}$), and satisfies the exact quadratic dissipation identity
\begin{equation}\label{eq:bond-loss}
  \norm{g}_2^2 - \norm{\cH_i g}_2^2 = 2 t_i (1 - t_i)\bigl(g(e(i)_-) - g(e(i)_+)\bigr)^2 \ge 0.
\end{equation}
Consequently, $\cH_l^* = \cH_{l^{\mathrm{rev}}}$ and $\norm{\cH_l g}_2^2 \le \norm{g}_2^2$ for every list $l$. For any three lists $l, m, r$, self-adjointness, contraction of $\cH_m$, and $2\ip{a}{b} \le \norm{a}_2^2 + \norm{b}_2^2$ give
\begin{equation}\label{eq:heat-ends}
  2\ip{f}{\cH_{(l \mathbin{+\!+} m \mathbin{+\!+} r)^{\mathrm{rev}}} f}
  = 2\ip{\cH_m \cH_l f}{\cH_{r^{\mathrm{rev}}} f}
  \le \norm{\cH_m \cH_l f}_2^2 + \norm{\cH_{r^{\mathrm{rev}}} f}_2^2
  \le \norm{\cH_l f}_2^2 + \norm{\cH_{r^{\mathrm{rev}}} f}_2^2.
\end{equation}

Fix now a test phase $i \in I$ and a spatial test set $T \subseteq X$ with $\{i\} \times T \subseteq P$, set $B = \{i\} \times T$, and write $f = f_i$ and $v = v_i$.

\begin{proposition}[Two-end energy bound]\label{prop:both-ends}
Suppose $\mu(\omega) > 0$ and $\{i\} \times T \subseteq P$, and let $\mathrm{tour}(i) = l \mathbin{+\!+} m \mathbin{+\!+} r$ be any decomposition of the single-period phase tour starting at $i$. Then
\begin{equation}\label{eq:both-ends}
  2\left(\sum_{x \in T} v(x) + \norm{f}_2^2 - \abs{T}\right)
  \le \norm{\cH_l f}_2^2 + \norm{\cH_{r^{\mathrm{rev}}} f}_2^2.
\end{equation}
\end{proposition}

\begin{proof}
Whenever $(j, x) \notin B = \{i\} \times T$, we have $f_j(x) \le v_j(x)$: if $(j, x) \in P$ then $f_j(x) = 0 \le v_j(x)$ (since $\mu(\omega) > 0$), while if $(j, x) \notin P$ then arrival and departure coincide so $f_j(x) = v_j(x)$. Combining $f_j \le v_j = \cH_j f_{\mathrm{next}(j)}$ along all phases $j \ne i$ of $\mathrm{tour}(i)$ by induction and monotonicity of $\cH$ gives, at the starting phase $i$,
\[
  v = \cH_i f_{\mathrm{next}(i)} \le \cH_{\mathrm{tour}(i)^{\mathrm{rev}}} f.
\]
Next, because $\{i\} \times T \subseteq P$ and $\mu(\omega) > 0$, we have $f(x) = 1$ for all $x \in T$, whereas for $x \notin T$ we have $f(x) \ge 0$ and $v(x) \ge f(x)$, hence $f(x) v(x) - f(x)^2 \ge 0$. Therefore
\[
  \ip{f}{v} - \norm{f}_2^2
  = \sum_{x \in X} f(x)\bigl(v(x) - f(x)\bigr)
  \ge \sum_{x \in T} \bigl(v(x) - 1\bigr)
  = \sum_{x \in T} v(x) - \abs{T}.
\]
Since $f \ge 0$ and $v \le \cH_{(l \mathbin{+\!+} m \mathbin{+\!+} r)^{\mathrm{rev}}} f$, combining this with~\eqref{eq:heat-ends} proves~\eqref{eq:both-ends}.
\end{proof}

\section{Signed interpolation and dissipation}\label{sec:dissipation}

We now show how a volume-independent spatial oscillation bound turns Proposition~\ref{prop:both-ends} into the one-point bound $\mathrm{OnePoint}$ of Definition~\ref{def:one-point}. The key ingredients are a discrete Dirichlet dissipation estimate on quiet sweeps, an annealed spatial escape bound via a dominating kernel, a signed zero-sum interpolation absorbing deviations on both test and failure pins into a common comparison value, and a forced-pin identity that avoids assuming independence between failure pins and exposed obstacles.

\subsection{Quiet-sweep dissipation and spatial escape}\label{subsec:dissipation-escape}

Let $G = (X, \cE, \dist)$ be a finite spatial graph equipped with a finite bond set $\cE \subseteq \mathrm{Bond}(X)$ and a distance $\dist : X \times X \to \Nat$ satisfying $\dist(x, x) = 0$, $\abs{\dist(x, e_-) - \dist(x, e_+)} \le 1$ for every $e \in \cE$, and maximum vertex degree at most $8$ (that is, $\abs{\{e \in \cE : e.\mathrm{Touch}(x)\}} \le 8$ for all $x \in X$). A list $l$ of circuit phases is a \emph{sweep} of $G$ if the bond list $[e(i) : i \in l]$ is a permutation of $\cE$.

For any obstacle set $O \subseteq X$ and $g : X \to \R$, define the free-edge Dirichlet energy
\[
  \cE_O(g) = \sum_{e \in \cE} \1_{\{e_- \notin O,\; e_+ \notin O\}}\,\bigl(g(e_-) - g(e_+)\bigr)^2.
\]
Throughout this section, $w \in \{0, 1\}^I$ denotes the realized switch configuration defining both $O = B_{\pi_w, P}$ and the operator $\cH = \cH(C, p, P, w)$; when the priors are uniform, we write $p_i(1) = \lambda$. A step labelled $k \in I$ runs from phase $k$ to $\mathrm{next}(k)$ in the forward orientation and from $\mathrm{next}(k)$ to $k$ in the reversed orientation. Along a phase segment $l$ starting at phase $j$, if no gate in $l$ fires ($w_i = 0$ for all $i \in l$), then $\alpha_w(i) = \mathrm{id}$ for every $i \in l$, so the obstacle slice $O_i = (B_{\pi_w, P})_i$ remains equal to $O_j$ throughout $l$ (in either orientation). Every free gate in $l$ then has weight $p_i(1)$ (equal to $\lambda$ under uniform priors) and every non-free gate has weight $0$.

\begin{lemma}[Quiet-sweep Dirichlet dissipation]\label{lem:sweep-loss}
Let $l$ be a sweep of $G$ on which every gate has weight $t_i = \lambda$ if $e(i)_-, e(i)_+ \notin O$ and $t_i = 0$ otherwise, with $0 \le \lambda \le 1/2$ and $\abs{\cE}\lambda \le 1$. Then for every $g : X \to \R$,
\begin{equation}\label{eq:sweep-loss}
  \lambda\,\cE_O(g) \le 10\bigl(\norm{g}_2^2 - \norm{\cH_l g}_2^2\bigr).
\end{equation}
\end{lemma}

\begin{proof}
For a single bond step $\cH_i$ with $0 \le t_i \le \lambda \le 1/2$, we have $t_i^2 \le \lambda \cdot 2 t_i (1 - t_i)$, so~\eqref{eq:bond-loss} yields $(\cH_i h(x) - h(x))^2 \le \lambda(\norm{h}_2^2 - \norm{\cH_i h}_2^2)$ for every $h : X \to \R$ and $x \in X$. By induction on the prefix length $k$ using Cauchy--Schwarz $(a + b)^2 \le (k+1)(a^2/k + b^2)$ (for $k \ge 1$), any prefix $l'$ of $l$ satisfies
\[
  \bigl(\cH_{l'} g(x) - g(x)\bigr)^2 \le \abs{l'}\,\lambda\bigl(\norm{g}_2^2 - \norm{\cH_{l'} g}_2^2\bigr)
  \le \norm{g}_2^2 - \norm{\cH_{l'} g}_2^2,
\]
since $\abs{l'}\lambda \le \abs{\cE}\lambda \le 1$. Let $h = \cH_{l'} g$ immediately before step $i \in l$. If $e(i)$ is free, then writing $g(e_-) - g(e_+) = (h(e_-) - h(e_+)) + (g(e_-) - h(e_-)) - (g(e_+) - h(e_+))$ and using $(A + B)^2 \le 2 A^2 + 2 B^2$ twice gives
\begin{align*}
  \bigl(g(e_-) - g(e_+)\bigr)^2
  &\le 2\bigl(h(e_-) - h(e_+)\bigr)^2 + 4\bigl(h(e_-) - g(e_-)\bigr)^2 + 4\bigl(h(e_+) - g(e_+)\bigr)^2 \\
  &\le 2\bigl(h(e_-) - h(e_+)\bigr)^2 + 8\bigl(\norm{g}_2^2 - \norm{h}_2^2\bigr).
\end{align*}
Since $\lambda \le 1/2$ implies $\lambda \le 2\lambda(1 - \lambda)$, multiplying by $\lambda$ and applying~\eqref{eq:bond-loss} gives
\begin{align*}
  \lambda\,\1_{\{e_- \notin O,\; e_+ \notin O\}}\bigl(g(e_-) - g(e_+)\bigr)^2
  &\le 2\bigl(\norm{h}_2^2 - \norm{\cH_i h}_2^2\bigr) + 8\lambda\bigl(\norm{g}_2^2 - \norm{h}_2^2\bigr) \\
  &\le 2\bigl(\norm{h}_2^2 - \norm{\cH_i h}_2^2\bigr) + 8\lambda\bigl(\norm{g}_2^2 - \norm{\cH_l g}_2^2\bigr)
\end{align*}
(which also holds trivially when $e(i)$ touches $O$). Summing over all $\abs{\cE}$ steps of $l$ telescopes the first term to $2(\norm{g}_2^2 - \norm{\cH_l g}_2^2)$ and bounds the second by $8\abs{\cE}\lambda(\norm{g}_2^2 - \norm{\cH_l g}_2^2) \le 8(\norm{g}_2^2 - \norm{\cH_l g}_2^2)$, yielding~\eqref{eq:sweep-loss}.
\end{proof}

Next, we control spatial escape of the random operator $\cH$ using a positive dominating kernel whose expectation can be computed explicitly on segments without repeated phases. For any bond $e$, scalar $r \ge 0$, and $g : X \to \R$, set
\[
  (\mathrm{boost}_{e, r} g)(x) = \begin{cases}
    g(x) + r\,g(\mathrm{swap}_e(x)) & \text{if } e.\mathrm{Touch}(x), \\
    g(x) & \text{otherwise.}
  \end{cases}
\]
For a phase list $l$ and weight vector $r : I \to [0, \infty)$, let $\mathrm{grow}_r(l, g)$ apply $\mathrm{boost}_{e(i), r_i}$ right-to-left along $l$. If every gate $i$ has prior swap probability $p_i(1) = \lambda$, then~\eqref{eq:heat-weight} implies $t_i \le \lambda + \1_{\{w_i = 1\}} =: \tilde r_\lambda(w)_i$, so for every $g \ge 0$,
\[
  \cH_{l^{\mathrm{rev}}} g \le \mathrm{grow}_{\tilde r_\lambda(w)}(l, g) \qquad \text{pointwise on } X.
\]
Define the escape functional beyond radius $R \in \Nat$ from $x \in X$ by
\[
  \mathrm{esc}(l, R, w, x) = \mathrm{grow}_{\tilde r_\lambda(w)}\bigl(l, \1_{\{\dist(x, \cdot) > R\}}\bigr)(x).
\]

\begin{lemma}[Annealed escape bound]\label{lem:escape}
Assume $p_i(1) = \lambda$ for all $i \in I$, with $0 \le \lambda \le 1/128$. Let $L = [l_1, \dots, l_r]$ be a list of sweeps of $G$ whose concatenation $l = L^\flat$ has no repeated phases, and let $u > 0$ and $R \in \Nat$ satisfy $R \ge 512 u$ and $r \lambda \le 2u$. Then for every $x \in X$,
\begin{equation}\label{eq:escape-mean}
  \E_\mu\bigl[\mathrm{esc}(l, R, w, x)\bigr] \le \frac{1}{u}.
\end{equation}
\end{lemma}

\begin{proof}
Because $l$ has no repeated phases, for the head gate $i$ of any suffix $i :: l'$, the functional $\mathrm{grow}_{\tilde r_\lambda(w)}(l', g)$ ignores coordinate $w_i$. By induction on $l$ using~\eqref{eq:ignore-mul} and $\E_\mu[\tilde r_\lambda(w)_i] = 2\lambda$,
\[
  \E_\mu\bigl[\mathrm{grow}_{\tilde r_\lambda(w)}(l, g)(x)\bigr] = \mathrm{grow}_{2\lambda}(l, g)(x).
\]
Introduce the exponential weight $W_{x, R}(y) = \exp((\dist(x, y) - R)/2)$, which dominates $\1_{\{\dist(x, \cdot) > R\}}$ pointwise. Whenever $e \in \cE$ touches $y$, we have $\dist(x, \mathrm{swap}_e(y)) \le \dist(x, y) + 1$ and $\ee^{1/2} \le 2$, so $W_{x, R}(\mathrm{swap}_e(y)) \le 2 W_{x, R}(y)$.

For any suffix $m$ of a single sweep of $G$, write $\mathrm{hits}_m(y) = \sum_{i \in m} \1_{\{e(i).\mathrm{Touch}(y)\}} \le 8$. We verify by induction on $m$ that for any scalar $A \ge 0$,
\[
  \mathrm{grow}_{2\lambda}(m, A W_{x, R})(y) \le \bigl(1 + 8\lambda\,\mathrm{hits}_m(y)\bigr) A W_{x, R}(y).
\]
At a step $i :: m$ touching $y$ with neighbor $y' = \mathrm{swap}_{e(i)}(y)$, since $\lambda \le 1/128$ and $\mathrm{hits}_m(y') \le 8$, we have $1 + 8\lambda\,\mathrm{hits}_m(y') \le 2$ and hence $\mathrm{grow}_{2\lambda}(m, A W_{x, R})(y') \le 2 A W_{x, R}(y') \le 4 A W_{x, R}(y)$, so adding $2\lambda$ times this term increases the coefficient at $y$ by at most $8\lambda$, advancing the induction. Since $\mathrm{hits}_{l_t}(y) \le 8$, one complete sweep multiplies $A W_{x, R}$ by at most $1 + 64\lambda \le \ee^{64\lambda}$. Iterating over all $r$ sweeps and evaluating at $y = x$ (where $\dist(x, x) = 0$) gives
\[
  \E_\mu\bigl[\mathrm{esc}(l, R, w, x)\bigr]
  \le \ee^{64\lambda r}\,W_{x, R}(x)
  = \exp\!\left(64\lambda r - \frac{R}{2}\right)
  \le \exp(128 u - 256 u) \le \ee^{-u} \le \frac{1}{u},
\]
using $\ee^u \ge 1 + u > u$.
\end{proof}

\subsection{Signed interpolation}\label{subsec:signed-interp}

We isolate the geometric estimate needed below. A \emph{horizon} is a tuple $H = (u, R, \beta, \varepsilon)$ with $u > 0$, $\beta > 0$, $\varepsilon \ge 0$, and $R \in \Nat$ satisfying $R \ge 512 u$; its aggregate spatial error is
\[
  \mathrm{err}(H) = \frac{40\beta}{u} + 6\left(\varepsilon + \frac{1}{u}\right).
\]
A \emph{spatial structure} $D = (\mathcal S, \mathcal W, \mathrm{bad})$ for $(G, H)$ consists of two families $\mathcal S \subseteq \mathcal W \subseteq \mathcal P(X)$ (called \emph{sparse} and \emph{wide} sets) and a bad-center predicate $\mathrm{bad}(O, x)$ such that for every $O \subseteq X$ and every $[0, 1]$-valued function $g : X \to [0, 1]$, there exist a single constant $z \in [0, 1]$ and nonnegative weights $a : X \to [0, \infty)$ satisfying
\begin{align}
  \forall x, y \in X,\quad y \notin O,\ \dist(x, y) \le R,\ \neg \mathrm{bad}(O, x)
    &\implies \abs{g(y) - z} \le a(x), \label{eq:spatial-osc}\\
  \forall A \in \mathcal W, \qquad \sum_{x \in A} a(x)^2 &\le \beta\,\cE_O(g). \label{eq:spatial-energy}
\end{align}
Notice the essential feature of~\eqref{eq:spatial-osc}--\eqref{eq:spatial-energy}: the \emph{same} comparison value $z \in [0, 1]$ controls deviations around every regular center $x$ simultaneously, across both $T \in \mathcal S$ and $F \in \mathcal W$.

Given bootstrap levels $(p, \delta, m_*)$, we say that $D$ \emph{fits} $(p, \delta, m_*)$ if:
\begin{enumerate}
  \item $\mathrm{err}(H) \le \delta / 8$, $\nu_0 \le \abs{X}$, $2 K(\abs{T}, \delta) \le \abs{X}$ for all $T \in \mathcal S$, and~\eqref{eq:few-exceptions} holds;
  \item (\emph{rare bad centers}) for any finite probability space $(\Omega, \Pr)$, event $\mathrm{good}$, and random obstacle set $O(\omega) \subseteq X$, if $\Pr(\mathrm{good} \text{ and } T \subseteq O) \le p^{\abs{T}}$ for every $T \in \mathcal S$, then $\Pr(\mathrm{good} \text{ and } \mathrm{bad}(O, x)) \le \varepsilon$ for every $x \in X$;
  \item (\emph{typical failure fields}) for every nonempty $T \in \mathcal S$ and $\rho \in [\delta, p]$, writing $K = K(\abs{T}, \rho)$, an independent Bernoulli subset $F \subseteq X$ of density $K / \abs{X}$ fails the condition
  \[
    \mathrm{failureOK}(T, K, F) \iff \abs{F} \ge \frac{K}{2},\quad F \cap T = \varnothing,\quad F \in \mathcal W
  \]
  with probability at most $4/K + \delta/16$.
\end{enumerate}

Given a nonempty $T \in \mathcal S$ and a failure set $F \subseteq X$ satisfying $2\abs{T} \le K$ and $\mathrm{failureOK}(T, K, F)$, call $(T, F, K)$ a \emph{valid placement}. Then $0 < \abs{T}/\abs{F} \le 2\abs{T}/K \le 1$. Define the zero-sum signed source
\[
  S_{T, F} = \1_T - \frac{\abs{T}}{\abs{F}}\,\1_F,
\]
and for $t \in [0, 1]$ and $f : X \to [0, 1]$ set
\[
  \mathrm{data}_t(f) = f + (t - 1) S_{T, F}.
\]
Because $S_{T, F}$ equals $1$ on $T$, $-\abs{T}/\abs{F} \in [-1, 0)$ on $F$, and $0$ elsewhere, whenever $f$ is $[0, 1]$-valued with $f \equiv 1$ on $T$ and $f \equiv 0$ on $F$, the interpolated function $\mathrm{data}_t(f)$ remains $[0, 1]$-valued for all $t \in [0, 1]$, equals $f$ at $t = 1$, and at $t = 0$ satisfies
\begin{equation}\label{eq:initial-norm}
  \norm{\mathrm{data}_0(f)}_2^2
  = \norm{f}_2^2 - \abs{T} + \frac{\abs{T}^2}{\abs{F}}
  \le \norm{f}_2^2 - \abs{T} + \frac{2\abs{T}}{K}\abs{T}.
\end{equation}

For any phase segment $l$ from phase $i$ to phase $j$ (in either orientation) and any $A \subseteq X$, write the local charge and total placement expense at $(l, j)$ as
\begin{align*}
  \mathrm{ch}(l, j, A) &= \sum_{x \in A} \Bigl(\1_{\{\mathrm{bad}(O_j, x)\}} + \mathrm{esc}(l, R, w, x)\Bigr), \\
  \mathrm{expn}(l, j, T, F, K) &= \frac{40\beta}{u}\abs{T} + 2\,\mathrm{ch}(l, j, T) + \frac{4\abs{T}}{K}\,\mathrm{ch}(l, j, F).
\end{align*}

\begin{lemma}[Signed source bound]\label{lem:signed-force}
Assume $p_i(1) = \lambda$ for all $i \in I$, let $(T, F, K)$ be a valid placement, let $l$ be a phase segment (forward or reversed) from $i$ to $j$, and suppose $\{i\} \times (T \cup F) \subseteq P$. Then for every $[0, 1]$-valued function $g : X \to [0, 1]$,
\begin{equation}\label{eq:signed-force}
  2\ip{\cH_l S_{T, F}}{g}
  \le \frac{u}{10}\,\cE_{O_j}(g) + \mathrm{expn}(l, j, T, F, K).
\end{equation}
\end{lemma}

\begin{proof}
Apply~\eqref{eq:spatial-osc}--\eqref{eq:spatial-energy} to $(O_j, g)$ to obtain a common constant $z \in [0, 1]$ and weights $a : X \to [0, \infty)$. Consider first any set $A \in \mathcal W$ with $\{i\} \times A \subseteq P$. For each $x \in A$, $(i, x) \in P$ is live, so $x \notin O_i$. Because $\cH$ preserves the property of vanishing on the obstacle slice $O$ along any directed segment (at free gates the endpoints avoid $O$, while at non-free gates $\cH$ acts by the realized permutation $\alpha_w$ which carries $O$ onto $O$), the probability distribution $h_x = \cH_l(\1_{\{x\}})$ vanishes on $O_j$ and satisfies $\sum_{y \in X} h_x(y) = 1$. Therefore, for every $x \in A$,
\begin{align*}
  \abs{\ip{h_x}{g} - z}
  &= \left\lvert \sum_{y \notin O_j} h_x(y)\bigl(g(y) - z\bigr) \right\rvert
   \le \sum_{y \notin O_j} h_x(y)\,\abs{g(y) - z} \\
  &\le a(x) + \1_{\{\mathrm{bad}(O_j, x)\}} + \ip{h_x}{\1_{\{\dist(x, \cdot) > R\}}},
\end{align*}
using $\abs{g(y) - z} \le 1$ whenever $\mathrm{bad}(O_j, x)$ holds or $\dist(x, y) > R$, and~\eqref{eq:spatial-osc} otherwise. By the adjoint identity and domination, $\ip{h_x}{\1_{\{\dist(x, \cdot) > R\}}} = (\cH_{l^{\mathrm{rev}}} \1_{\{\dist(x, \cdot) > R\}})(x) \le \mathrm{esc}(l, R, w, x)$. Applying Young's inequality $2 a(x) \le \frac{u}{20\beta} a(x)^2 + \frac{20\beta}{u}$, summing over $x \in A$, and invoking~\eqref{eq:spatial-energy} yields
\begin{equation}\label{eq:one-sign}
  2\,\bigl\lvert \ip{\cH_l \1_A}{g} - \abs{A} z \bigr\rvert
  \le \frac{u}{20}\,\cE_{O_j}(g) + \frac{20\beta}{u}\abs{A} + 2\,\mathrm{ch}(l, j, A).
\end{equation}

Now write $b = \abs{T}/\abs{F} \in (0, 1]$, so $b\abs{F} = \abs{T}$ and $b \le 2\abs{T}/K$. Because $T \in \mathcal S \subseteq \mathcal W$ and $F \in \mathcal W$, applying~\eqref{eq:one-sign} to $A = T$ (with the positive sign) and $b$ times~\eqref{eq:one-sign} to $A = F$ (with the negative sign) cancels the common constant $\abs{T} z - b\abs{F} z = 0$:
\begin{align*}
  2\ip{\cH_l S_{T, F}}{g}
  &= 2\bigl(\ip{\cH_l \1_T}{g} - \abs{T} z\bigr) - 2b\bigl(\ip{\cH_l \1_F}{g} - \abs{F} z\bigr) \\
  &\le (1 + b)\frac{u}{20}\,\cE_{O_j}(g) + \frac{20\beta}{u}(\abs{T} + b\abs{F})
       + 2\,\mathrm{ch}(l, j, T) + 2b\,\mathrm{ch}(l, j, F),
\end{align*}
which is bounded by~\eqref{eq:signed-force} since $1 + b \le 2$, $b\abs{F} = \abs{T}$, and $2b \le 4\abs{T}/K$.
\end{proof}

\begin{lemma}[Single-sweep interpolation increment]\label{lem:sweep-increment}
Assume $p_i(1) = \lambda$ for all $i \in I$, with $0 < \lambda \le 1/128$, $\abs{\cE}\lambda \le 1$, and an integer $n \ge 1$ satisfying $u \le n \lambda \le 2u$. Let $(T, F, K)$ be a valid placement, let $l$ be a segment from $i$ to $j$ and $m$ a sweep of $G$ from $j$ to $k$ (same orientation), suppose $\{i\} \times (T \cup F) \subseteq P$, and let $f : X \to [0, 1]$ satisfy $f \equiv 1$ on $T$ and $f \equiv 0$ on $F$. Then for every $t \ge 0$ with $t + 1/n \le 1$, writing $\mathrm{fire}(m, w) = \1_{\{\exists r \in m,\; w_r = 1\}}$,
\begin{equation}\label{eq:sweep-increment}
  \norm{\cH_{l \mathbin{+\!+} m}\mathrm{data}_{t + 1/n}(f)}_2^2
  \le \norm{\cH_l\mathrm{data}_t(f)}_2^2
      + \frac{1}{n}\Bigl(\mathrm{expn}(l, j, T, F, K) + 2\abs{T}\,\mathrm{fire}(m, w)\Bigr).
\end{equation}
\end{lemma}

\begin{proof}
Set $g = \cH_l \mathrm{data}_{t + 1/n}(f)$. Since $\mathrm{data}_{t + 1/n}(f)$ is $[0, 1]$-valued, so is $g$. Moreover, $\cH_l \mathrm{data}_t(f) = g - \frac{1}{n}\cH_l S_{T, F}$, so expanding the squared norm gives
\[
  \norm{g}_2^2
  \le \norm{\cH_l \mathrm{data}_t(f)}_2^2 + \frac{2}{n}\ip{\cH_l S_{T, F}}{g}.
\]
Note that $\norm{\cH_{l \mathbin{+\!+} m} \mathrm{data}_{t + 1/n}(f)}_2^2 = \norm{\cH_m g}_2^2$.

If $\mathrm{fire}(m, w) = 1$, we use contraction $\norm{\cH_m g}_2^2 \le \norm{g}_2^2$, nonnegativity of $\mathrm{expn}$, and the crude bound
\[
  \ip{\cH_l S_{T, F}}{g}
  = \ip{\cH_l \1_T}{g} - \frac{\abs{T}}{\abs{F}}\ip{\cH_l \1_F}{g}
  \le \ip{\1_T}{\cH_{l^{\mathrm{rev}}} g} \le \abs{T},
\]
since $\cH_{l^{\mathrm{rev}}} g$ is $[0, 1]$-valued; this immediately yields~\eqref{eq:sweep-increment}.

If $\mathrm{fire}(m, w) = 0$, then no gate in $m$ fires, so the obstacle slice remains equal to $O_j$ throughout $m$ and Lemma~\ref{lem:sweep-loss} applies to $m$ with $\lambda \ge u/n$, giving
\[
  \frac{u}{10 n}\,\cE_{O_j}(g) \le \frac{\lambda}{10}\,\cE_{O_j}(g) \le \norm{g}_2^2 - \norm{\cH_m g}_2^2.
\]
Combining this with Lemma~\ref{lem:signed-force} cancels $\frac{u}{10n}\cE_{O_j}(g)$ identically and proves~\eqref{eq:sweep-increment}.
\end{proof}

\subsection{The one-point bound}\label{subsec:closing-one-point}

We now average Lemma~\ref{lem:sweep-increment} over the joint probability space of the clocks, background pins, and failure pins to prove $\mathrm{OnePoint}$ and obtain the finite-volume lower bound.

\begin{theorem}[From spatial fitting and two-end windows to pair mass]\label{thm:one-point}
Let $C$ be a circuit on $(I, X)$ with uniform switch law $p_i(1) = \lambda$, let $G = (X, \cE, \dist)$ be a spatial graph of maximum degree at most $8$, let $H = (u, R, \beta, \varepsilon)$ be a horizon, and let $D$ be a spatial structure on $(G, H)$ that fits bootstrap levels $(p, \delta, m_*)$. Suppose there exists an integer $n \ge 1$ such that:
\begin{enumerate}
  \item $0 < \lambda \le 1/128$, $2\abs{\cE}\lambda \le \delta/16$, and $u \le n\lambda \le 2u$;
  \item for every phase $i \in I$, the full tour decomposes as $\mathrm{tour}(i) = L^\flat \mathbin{+\!+} m \mathbin{+\!+} (R_{\mathrm{sw}}^\flat)^{\mathrm{rev}}$, where $L$ and $R_{\mathrm{sw}}$ are lists of $n$ sweeps of $G$.
\end{enumerate}
Then $(C, \mu)$ satisfies $\mathrm{OnePoint}(p, \delta, m_*, \mathcal S)$, and consequently
\begin{equation}\label{eq:pace-pair}
  \E_\mu[\mathrm{paired}] \ge \frac{1}{2\nu_0}.
\end{equation}
\end{theorem}

\begin{proof}
Note first that $2\abs{\cE}\lambda \le \delta/16$ and $4096\delta \le p < 1$ automatically give $\abs{\cE}\lambda \le 1$. Fix $E \subseteq I \times X$, $i \in I$, nonempty $T \in \mathcal S$, $\rho \in [\delta, p]$, and a probability law $A$ on subsets of $I \times X$ satisfying~\eqref{eq:op-bad} and~\eqref{eq:op-sparse}, with $K = K(\abs{T}, \rho) = 1024\abs{T}/\rho$ and $M = A \cup \mathrm{pinLaw}(i, K)$. Observe that $2\abs{T} \le K \le K(\abs{T}, \delta) \le \abs{X}/2 < \abs{X}$.

Form the joint product space $\widetilde\Omega$ carrying independent realizations $(U, F, w)$, where $U \sim A$, $F \subseteq X$ is a Bernoulli subset of density $K / \abs{X}$, and $w \sim \mu$. Set the total pin set $P(U, F) = E \cup (\{i\} \times T) \cup U \cup (\{i\} \times F)$, and define the good joint event
\[
  \mathrm{ok}(U, F, w) \iff G\bigl(P(U, F), w\bigr) \text{ and } \mathrm{failureOK}(T, K, F).
\]
By~\eqref{eq:op-bad} and the typical-failure property of $D$,
\begin{equation}\label{eq:not-ok}
  \Pr(\neg \mathrm{ok}) \le \frac{\delta}{8} + \frac{4}{K} + \frac{\delta}{16}.
\end{equation}

We now bound the expected charges on $\mathrm{ok}$ at any phase $j$ reached by a duplicate-free prefix $l$ of $r \le n$ sweeps (for which $r \lambda \le n \lambda \le 2u$). For any fixed deterministic addition $V \subseteq I \times X$, hypothesis~\eqref{eq:op-sparse} gives $\Pr(G(P(U, F) \cup V, w) \text{ and } \{j\} \times A' \subseteq B_{\pi_w, P(U, F) \cup V}) \le p^{\abs{A'}}$ for every $A' \in \mathcal S$. By the rare-bad-center property of $D$,
\begin{equation}\label{eq:extra-bad}
  \Pr\bigl(G(P(U, F) \cup V, w) \text{ and } \mathrm{bad}(O_j(P(U, F) \cup V, w), x)\bigr) \le \varepsilon
  \qquad \text{for all } x \in X.
\end{equation}
Taking $V = \varnothing$ in~\eqref{eq:extra-bad} and applying Lemma~\ref{lem:escape} yields
\[
  \E\bigl[\1_{\{\mathrm{ok}\}}\,\mathrm{ch}(l, j, T)\bigr] \le \abs{T}\left(\varepsilon + \frac{1}{u}\right).
\]
For the random failure set $F$, we must handle the fact that $F$ itself affects $O_j(P(U, F), w)$. For each fixed $x \in X$, forcing $x \in F$ in the independent Bernoulli law of $F$ gives
\[
  \E\bigl[\1_{\{x \in F\}}\,\Phi(P(U, F), w)\bigr]
  = \frac{K}{\abs{X}}\,\E\bigl[\Phi(P(U, F) \cup \{(i, x)\}, w)\bigr]
\]
for any function $\Phi$. Applying this to $\Phi = \1_{\{G(P, w)\}}\1_{\{\mathrm{bad}(O_j(P, w), x)\}}$ with $V = \{(i, x)\}$ in~\eqref{eq:extra-bad} gives $\E[\1_{\{x \in F\}}\1_{\{\mathrm{ok}\}}\1_{\{\mathrm{bad}(O_j, x)\}}] \le (K/\abs{X})\,\varepsilon$, while independence of $F$ and $w$ gives $\E[\1_{\{x \in F\}}\mathrm{esc}(l, R, w, x)] \le (K/\abs{X})/u$ by Lemma~\ref{lem:escape}. Summing over all $x \in X$ cancels $\abs{X}$ and yields
\[
  \E\bigl[\1_{\{\mathrm{ok}\}}\,\mathrm{ch}(l, j, F)\bigr] \le K\left(\varepsilon + \frac{1}{u}\right).
\]
Combining the two charge bounds gives
\[
  \E\bigl[\1_{\{\mathrm{ok}\}}\,\mathrm{expn}(l, j, T, F, K)\bigr]
  \le \left(\frac{40\beta}{u} + 6\left(\varepsilon + \frac{1}{u}\right)\right)\abs{T}
  = \mathrm{err}(H)\,\abs{T}.
\]
Furthermore, for any sweep $m$ of $G$, a union bound over the $\abs{\cE}$ gates of $m$ gives $\E[\mathrm{fire}(m, w)] \le \abs{\cE}\lambda$.

For each outcome $(U, F, w)$, let $f = f_i$ be the conditioned arrival probability for the pin set $P(U, F)$ and target $\{i\} \times T$. Because $0 < \lambda \le 1/128$, every configuration $w$ satisfies $\mu(w) > 0$; thus on $\mathrm{ok}$, $(T, F, K)$ is a valid placement and $f|_T = 1$, $f|_F = 0$. Define
\[
  \mathrm{score}(l, t) = \int_{\mathrm{ok}} \norm{\cH_l \mathrm{data}_t(f)}_2^2\,d\widetilde{\Pr},
\]
and set $\eta = \mathrm{err}(H) + 2\abs{\cE}\lambda$. Averaging Lemma~\ref{lem:sweep-increment} over $(U, F, w) \in \mathrm{ok}$ and inducting along the $n$ sweeps of $L$ (and likewise along the $n$ sweeps of $R_{\mathrm{sw}}$, using that $\mathrm{tour}(i)$ has no repeated phases so $L^\flat$ and $R_{\mathrm{sw}}^\flat$ are duplicate-free) yields
\[
  \mathrm{score}(L^\flat, 1) \le \mathrm{score}(\varnothing, 0) + \eta\,\abs{T}, \qquad
  \mathrm{score}(R_{\mathrm{sw}}^\flat, 1) \le \mathrm{score}(\varnothing, 0) + \eta\,\abs{T}.
\]
By~\eqref{eq:initial-norm}, $\mathrm{score}(\varnothing, 0) \le \E[\1_{\{\mathrm{ok}\}}(\norm{f}_2^2 - \abs{T})] + \frac{2\abs{T}}{K}\abs{T}$. On the other hand, averaging Proposition~\ref{prop:both-ends} (since $\mathrm{data}_1(f) = f$) gives
\[
  2\,\E\bigl[\1_{\{\mathrm{ok}\}}\,\mathrm{ret}\bigr] + 2\,\E\bigl[\1_{\{\mathrm{ok}\}}(\norm{f}_2^2 - \abs{T})\bigr]
  \le \mathrm{score}(L^\flat, 1) + \mathrm{score}(R_{\mathrm{sw}}^\flat, 1),
\]
where $\mathrm{ret} = \sum_{x \in T} v_i(x)$. Canceling $2\,\E[\1_{\{\mathrm{ok}\}}(\norm{f}_2^2 - \abs{T})]$ yields
\[
  \E\bigl[\1_{\{\mathrm{ok}\}}\,\mathrm{ret}\bigr] \le \left(\frac{2\abs{T}}{K} + \eta\right)\abs{T}.
\]
Off $\mathrm{ok}$, we use the trivial bound $\mathrm{ret} \le \abs{T}$ together with~\eqref{eq:not-ok}. By the tower property of conditional expectation, $\E[\mathrm{ret}] / \abs{T} = \mathrm{testMean}(E, i, T, M)$, so
\[
  \mathrm{testMean}(E, i, T, M)
  \le \frac{2\abs{T}}{K} + \mathrm{err}(H) + 2\abs{\cE}\lambda + \frac{\delta}{8} + \frac{4}{K} + \frac{\delta}{16}.
\]
Using $K = 1024\abs{T}/\rho$, $\abs{T} \ge 1$, $\mathrm{err}(H) \le \delta/8$, $2\abs{\cE}\lambda \le \delta/16$, and $\delta \le \rho$, every term is bounded in units of $\rho$:
\[
  \mathrm{testMean}(E, i, T, M)
  \le \frac{\rho}{512} + \frac{\rho}{8} + \frac{\rho}{16} + \frac{\rho}{8} + \frac{\rho}{256} + \frac{\rho}{16}
  = \frac{195}{512}\,\rho \le \frac{\rho}{2}.
\]
Thus $\mathrm{OnePoint}(p, \delta, m_*, \mathcal S)$ holds, and Theorem~\ref{thm:pair-bound} yields~\eqref{eq:pace-pair}.
\end{proof}

\section{Multiscale averaging in three and four dimensions}\label{sec:spatial}

We now construct the spatial structure $D = (\mathcal S, \mathcal W, \mathrm{bad})$ on the periodic torus $(\Z / N\Z)^d$ for $d \in \{3, 4\}$ and arbitrary sufficiently large integer side lengths $N = L + 3$, proving that $D$ satisfies~\eqref{eq:spatial-osc}--\eqref{eq:spatial-energy} with a volume-independent constant $\beta$ and fits any valid global parameter profile.

\subsection{Covering charts and sparse witness trees}\label{subsec:witness-trees}

Fix $d \in \{3, 4\}$ and $L \in \Nat$, and set $N = L + 3$ and $X = V_{d,L}$ (identifying $V_{d,L}$ with the periodic torus of volume $\abs{X} = N^d$). Let $\mathrm{proj} : \Z^d \to X$ reduce each coordinate modulo $N$ into $[\mathrm{lo}(L), \mathrm{hi}(L)]$, and let $\mathrm{root} : X \to \Z^d$ be the canonical inclusion, so $\mathrm{proj}(\mathrm{root}(x)) = x$ and $\norm{\mathrm{root}(x)}_\infty \le N$. Equip $X$ with the torus bond set $\cE = E_{d,L}$ (identifying each $e = (x, i) \in E_{d,L}$ with the ordered bond $(x, \mathrm{end}_L(e))$, of cardinality $d N^d$ and maximum vertex degree $2d \le 8$) and the periodic $\ell^\infty$ distance
\[
  \dist(x, y) = \min\bigl\{r \in \Nat : \exists v \in \Z^d,\ \mathrm{proj}(v) = y \text{ and } \norm{\mathrm{root}(x) - v}_\infty \le r\bigr\}.
\]
This covering chart has the following elementary properties: $\dist$ is a symmetric metric on $X$ of diameter at most $2N$ satisfying $\abs{\dist(x, e_-) - \dist(x, e_+)} \le 1$ for every $e \in \cE$; every ball $B(x, r) = \{y \in X : \dist(x, y) \le r\}$ has cardinality at most $(2r + 1)^d$; every lift $\mathrm{proj}(u)$ to $\mathrm{proj}(u + e_i)$ is an edge of $\cE$; and $\mathrm{proj}$ is locally isometric in the sense that whenever $\norm{u - v}_\infty \le r$ with $2r < N$, we have $\dist(\mathrm{proj}(u), \mathrm{proj}(v)) \le s \iff \norm{u - v}_\infty \le s$ (in particular, $\mathrm{proj}(u) = \mathrm{proj}(v)$ with $\norm{u - v}_\infty < N$ forces $u = v$).

Fix an integer scale ratio $B \ge 100000$. To accommodate \emph{all} sufficiently large integers $N$ without restricting $N$ to powers of $B$, for $N \ge 1000$ choose the top scale $H \in \Nat$ satisfying
\begin{equation}\label{eq:range-ok}
  1000\,B^H \le N < 1000\,B^{H+1}.
\end{equation}
For any integer base $b \ge 1$, call a subset $T \subseteq X$ \emph{$(B, b)$-sparse} if
\[
  \forall x \in X,\ \forall j \in \Nat, \qquad \abs{T \cap B(x, B^j)} \le 6\,b^j.
\]
We set $\mathcal S$ to be the family of $(B, 2)$-sparse subsets and $\mathcal W$ to be the family of $(B, 8)$-sparse subsets (so $\mathcal S \subseteq \mathcal W$).

For $j \in \Nat$ and $u \in \Z^d$, define the level-$j$ grid location $\mathrm{loc}_j(u) = B^j u \in \Z^d$, the $\ell^\infty$-cube $\mathrm{cube}(u, r) = \{v \in \Z^d : \norm{u - v}_\infty \le r\}$, the child region $\mathrm{reg}(u) = \mathrm{cube}(B u, 8 B)$, and the set of separated child pairs
\[
  \mathrm{forks}(u) = \bigl\{(v, w) \in \mathrm{reg}(u) \times \mathrm{reg}(u) : \norm{v - w}_\infty > 256\bigr\}.
\]
Set the combinatorial branching constant
\[
  \Gamma(B) = (33^4)^6 + \bigl((16 B + 1)^4\bigr)^2,
\]
so that $\abs{\mathrm{forks}(u)} \le \abs{\mathrm{reg}(u)}^2 \le (16 B + 1)^{2d} \le \Gamma(B)$ since $d \le 4$. Define the finite family $\mathcal T_j(u) \subseteq \mathcal P(X)$ of depth-$j$ \emph{witnesses} at $u \in \Z^d$ recursively by:
\begin{itemize}
  \item $\mathcal T_0(u)$ consists of all $6$-element subsets of $\mathrm{proj}(\mathrm{cube}(u, 16))$;
  \item $\mathcal T_{j+1}(u) = \bigl\{U \cup V : (v, w) \in \mathrm{forks}(u),\ U \in \mathcal T_j(v),\ V \in \mathcal T_j(w)\bigr\}$.
\end{itemize}
Given an obstacle set $O \subseteq X$, call a level-$j$ block $u \in \Z^d$ \emph{clear} (written $\mathrm{Clear}_j(O, u)$) if no witness $A \in \mathcal T_j(u)$ satisfies $A \subseteq O$. Thus $\mathrm{Clear}_0(O, u)$ means $\abs{\mathrm{proj}(\mathrm{cube}(u, 16)) \cap O} \le 5$, while $\mathrm{Clear}_{j+1}(O, u)$ implies that any two failed level-$j$ blocks $v, w \in \mathrm{reg}(u)$ satisfy $\norm{v - w}_\infty \le 256$.

For an integer $R \ge 1$ and $x \in X$, define the check window at scale $j$ by
\[
  \mathrm{check}_j(x) = \mathrm{cube}\bigl(\lfloor \mathrm{root}(x) / B^j \rfloor,\ R + 10000 B + 1\bigr),
\]
where $\lfloor z / B^j \rfloor$ denotes coordinatewise Euclidean floor division by $B^j$, and declare $x$ to be \emph{irregular} (written $\mathrm{bad}(O, x)$) if there exist $0 \le j \le H$ and $u \in \mathrm{check}_j(x)$ such that $\neg \mathrm{Clear}_j(O, u)$. Note that if $x$ is regular and $0 \le j \le H$, then every $u \in \Z^d$ with $\norm{\mathrm{root}(x) - B^j u}_\infty \le R + 10000 B \cdot B^j$ belongs to $\mathrm{check}_j(x)$ and is therefore clear. Set
\[
  \mathrm{win}(B) = (20000 B + 7)^4, \qquad
  \mathrm{int}(B, p) = \Gamma(B)^2 p^6, \qquad
  \mathrm{risk}(B, R, p) = \mathrm{win}(B)\,R^4 \cdot 2\,\mathrm{int}(B, p).
\]

\begin{proposition}[Witness sparsity and rare irregular centers]\label{prop:witness-risk}
Assume $d \le 4$ and~\eqref{eq:range-ok}.
\begin{enumerate}
  \item For every $j \in \Nat$ and $u \in \Z^d$, $\abs{\mathcal T_j(u)} \le \Gamma(B)^{2 \cdot 2^j}$.
  \item For every $0 \le j \le H$, $u \in \Z^d$, and $A \in \mathcal T_j(u)$, we have $\dist(\mathrm{proj}(B^j u), x) \le 16 B^j$ for all $x \in A$, $\abs{A} = 6 \cdot 2^j$, and $A \in \mathcal S$.
  \item Let $R \ge 1$ and $p > 0$ satisfy $\mathrm{int}(B, p) \le 1/2$. On any finite probability space with an event $\mathrm{good}$ and random set $O \subseteq X$ satisfying $\Pr(\mathrm{good} \text{ and } T \subseteq O) \le p^{\abs{T}}$ for all $T \in \mathcal S$, every $x \in X$ obeys
  \begin{equation}\label{eq:risk-bound}
    \Pr\bigl(\mathrm{good} \text{ and } \mathrm{bad}(O, x)\bigr) \le \mathrm{risk}(B, R, p).
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), we prove by induction on $j$ the stronger bound $\Gamma(B)\abs{\mathcal T_j(u)} \le \Gamma(B)^{2 \cdot 2^j}$. At $j = 0$, $\abs{\mathrm{proj}(\mathrm{cube}(u, 16))} \le 33^d \le 33^4$, so $\abs{\mathcal T_0(u)} \le \binom{33^4}{6} \le (33^4)^6 \le \Gamma(B)$, giving $\Gamma(B)\abs{\mathcal T_0(u)} \le \Gamma(B)^2$. For $j \to j + 1$, writing $K_j = \Gamma(B)^{2 \cdot 2^j}$, each fork $(v, w) \in \mathrm{forks}(u)$ contributes at most $\abs{\mathcal T_j(v)}\abs{\mathcal T_j(w)} \le (K_j/\Gamma(B))^2$ sets; multiplying by $\abs{\mathrm{forks}(u)} \le \Gamma(B)$ and by $\Gamma(B)$ again yields $\Gamma(B)\abs{\mathcal T_{j+1}(u)} \le K_j^2 = \Gamma(B)^{2 \cdot 2^{j+1}}$.

For~(2), we induct on $j \le H$. At $j = 0$, every $A \in \mathcal T_0(u)$ has $\abs{A} = 6$, lies within distance $16$ of $\mathrm{proj}(u)$, and is trivially $(B, 2)$-sparse. For $j + 1 \le H$ and $A = U \cup V$ coming from $(v, w) \in \mathrm{forks}(u)$, every $x \in U$ satisfies $\dist(\mathrm{proj}(B^{j+1} u), x) \le 8 B^{j+1} + 16 B^j \le 16 B^{j+1}$ (since $B \ge 100000$), and similarly for $V$. Moreover, $\norm{B^j v - B^j w}_\infty \le 16 B^{j+1}$ while $2(16 B^{j+1}) < 1000 B^{j+1} \le N$, so $\mathrm{proj}$ is locally isometric on $B^j v, B^j w$. Because $\norm{v - w}_\infty > 256$, we get $\dist(\mathrm{proj}(B^j v), \mathrm{proj}(B^j w)) > 256 B^j$, and the triangle inequality yields $\dist(x, y) > (256 - 32) B^j > 2 B^j$ for all $x \in U$ and $y \in V$. Hence $U$ and $V$ are disjoint, $\abs{U \cup V} = 6 \cdot 2^{j+1}$, and for any ball $B(z, B^k)$: if $k \ge j + 1$ then $\abs{(U \cup V) \cap B(z, B^k)} \le 6 \cdot 2^{j+1} \le 6 \cdot 2^k$, whereas if $k \le j$ then $B(z, B^k)$ cannot intersect both $U$ and $V$ (since its diameter is at most $2 B^k \le 2 B^j$), so $\abs{(U \cup V) \cap B(z, B^k)} \le 6 \cdot 2^k$ by the induction hypothesis on $U$ or $V$.

For~(3), fix $0 \le j \le H$ and $u \in \mathrm{check}_j(x)$. A union bound over $A \in \mathcal T_j(u)$ using~(1) and~(2) gives
\[
  \Pr\bigl(\mathrm{good} \text{ and } \neg \mathrm{Clear}_j(O, u)\bigr)
  \le \abs{\mathcal T_j(u)}\,p^{6 \cdot 2^j}
  \le \bigl(\Gamma(B)^2 p^6\bigr)^{2^j}
  = \mathrm{int}(B, p)^{2^j}.
\]
For $R \ge 1$ and $d \le 4$, $\abs{\mathrm{check}_j(x)} = (2(R + 10000 B + 1) + 1)^d \le ((20000 B + 7) R)^4 = \mathrm{win}(B) R^4$. Summing over $u \in \mathrm{check}_j(x)$ and $j = 0, \dots, H$ using $\sum_{j=0}^H \eta^{2^j} \le \eta \sum_{j=0}^H \eta^j \le 2\eta$ for $0 \le \eta \le 1/2$ yields~\eqref{eq:risk-bound}.
\end{proof}

\subsection{Multiscale averaging}\label{subsec:multiscale}

For any $O \subseteq X$, $f : X \to \R$, $x \in X$, and $r \in \Nat$, define the local Dirichlet charge (counted at the base endpoint $e_-$ of each edge)
\[
  \mathrm{charge}_O(f; x, r) = \sum_{e \in \cE} \1_{\{\dist(x, e_-) \le r\}}\,\1_{\{e_- \notin O,\; e_+ \notin O\}}\bigl(f(e_-) - f(e_+)\bigr)^2,
\]
and set the level-$j$ block energy $\mathrm{atBlock}_j(u) = \mathrm{charge}_O(f; \mathrm{proj}(B^j u), 20 B^j)$.

A key elementary tool for avoiding obstacles along coordinate paths is the \emph{two-face rectangle gradient}: let $M \in \Nat$ and $D \ge 0$, suppose $P \subseteq \Z^d$ and $g : \Z^d \to \R$ satisfy $\abs{g(w) - g(w + e_r)} \le D$ whenever $w, w + e_r \in P$, and let $u, v \in \Z^d$ satisfy $\norm{u - v}_\infty \le M$ with two distinct coordinate axes $k \ne i$ such that every lattice point $w$ in the axis-aligned box $\mathrm{Box}(u, v) = \prod_r [\min(u_r, v_r), \max(u_r, v_r)]$ lying on either face $\{w_i = u_i\}$ or $\{w_k = v_k\}$ belongs to $P$. Walking from $u$ to the corner $y = v[i \leftarrow u_i]$ along the $d - 1$ coordinates other than $i$ (inside $\{w_i = u_i\}$) and then from $y$ to $v$ along coordinate $i$ (inside $\{w_k = v_k\}$) yields
\begin{equation}\label{eq:two-face}
  \abs{g(u) - g(v)} \le d\,M\,D.
\end{equation}

For any $u \in \Z^d$, define a level-$0$ representative $\mathrm{pick}(O, u) \in \Z^d$ to equal $u$ if $\mathrm{proj}(u) \notin O$, and otherwise an arbitrary $z \in \mathrm{cube}(u, 1)$ with $\mathrm{proj}(z) \notin O$ (defaulting to $u$ if none exists).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\node[anchor=north west,font=\footnotesize\bfseries,text=linknavy,inner sep=0pt]
  at (0.05,5.52) {(a) Level-$0$ clean shell and rays ($d \ge 3$)};

\begin{scope}
  \clip (0.05,0.05) rectangle (7.25,5.15);
  \fill[white] (0.05,0.05) rectangle (7.25,5.15);

  \begin{scope}[shift={(3.25,2.60)}]
    \fill[slatefill] (-2.25,-2.10) rectangle (2.25,2.10);
    \draw[subgray!65,line width=0.65pt] (-2.25,-2.10) rectangle (2.25,2.10);

    \draw[subgray!35,densely dotted,line width=0.5pt] (-0.90,-0.84) rectangle (0.90,0.84);
    \draw[subgray!35,densely dotted,line width=0.5pt] (-1.15,-1.08) rectangle (1.15,1.08);
    \draw[tealink,line width=1.45pt] (-1.45,-1.35) rectangle (1.45,1.35);
    \draw[subgray!35,densely dotted,line width=0.5pt] (-1.75,-1.63) rectangle (1.75,1.63);

    \fill[amberfill] (-0.46,-0.44) rectangle (0.46,0.44);
    \draw[amberink,line width=0.65pt] (-0.46,-0.44) rectangle (0.46,0.44);

    \fill[linknavy] (-0.12,-0.12) circle (1.6pt);
    \node[font=\fontsize{5.8pt}{6.8pt}\selectfont,text=linknavy,left=1pt,inner sep=0.5pt] at (-0.12,-0.12) {$u$};
    \fill[wireblue] (0.16,0.08) circle (1.9pt);
    \node[font=\fontsize{5.8pt}{6.8pt}\selectfont,text=wireblue,above=1pt,inner sep=0.5pt] at (0.16,0.08) {$y$};

    \foreach \ox/\oy in {-0.80/0.14, 0.20/-0.98, -1.75/0.85, 1.05/-1.63, -0.58/1.63} {
      \draw[pinred,line width=1.1pt] (\ox-0.08,\oy-0.08) -- (\ox+0.08,\oy+0.08);
      \draw[pinred,line width=1.1pt] (\ox-0.08,\oy+0.08) -- (\ox+0.08,\oy-0.08);
    }

    \draw[wireblue,line width=1.15pt,->] (0.16,0.08) -- (1.45,0.08);
    \fill[wireblue] (1.45,0.08) circle (1.9pt);
    \node[font=\fontsize{5.8pt}{6.8pt}\selectfont,text=wireblue,right=1pt] at (1.45,0.08) {$z$};

    \draw[tealink,line width=1.25pt,->] (1.45,0.08) -- (1.45,1.35);
    \fill[tealink] (1.45,1.35) circle (2.2pt);
    \node[font=\fontsize{5.8pt}{6.8pt}\selectfont\bfseries,text=tealink,
          fill=white,fill opacity=0.92,text opacity=1,inner sep=1pt,above left=2pt]
      at (1.45,1.35) {$\mathrm{peak}(u, r)$};

    \node[font=\fontsize{5.7pt}{6.7pt}\selectfont,text=subgray,anchor=north west,
          fill=white,fill opacity=0.90,text opacity=1,inner sep=1.2pt]
      at (-2.18,2.04) {$\mathrm{cube}(u, 16)$ ($\le 5$ obstacles)};

    \node[font=\fontsize{5.7pt}{6.7pt}\selectfont,text=tealink,anchor=south west,
          fill=white,fill opacity=0.90,text opacity=1,inner sep=1.2pt]
      at (-2.18,-2.02) {clean shell $r \in [4, 9]$};

    \node[font=\fontsize{5.7pt}{6.7pt}\selectfont,text=pinred,anchor=south east,
          fill=white,fill opacity=0.90,text opacity=1,inner sep=1.2pt]
      at (2.18,-2.02) {$\times$ obstacle in $O$};
  \end{scope}

  \node[anchor=north east,fill=white,fill opacity=0.94,text opacity=1,
        draw=subgray!35,rounded corners=1.5pt,inner sep=2.4pt,
        font=\fontsize{5.7pt}{6.8pt}\selectfont,align=right,text=wireblue]
    at (7.14,5.04) {$2d \ge 6$ axial rays\\[-0.5pt]$\ge 1$ obstacle-free};
\end{scope}
\draw[subgray!70,line width=0.65pt] (0.05,0.05) rectangle (7.25,5.15);

\node[anchor=north west,font=\footnotesize\bfseries,text=linknavy,inner sep=0pt]
  at (8.20,5.52) {(b) Shifted averaging cubes ($j \to j+1$)};

\begin{scope}
  \clip (8.20,0.05) rectangle (15.45,5.15);
  \fill[white] (8.20,0.05) rectangle (15.45,5.15);

  \begin{scope}[shift={(11.82,2.55)}]
    \fill[slatefill] (-3.38,-1.58) rectangle (2.15,2.22);
    \fill[amberfill!35,fill opacity=0.55] (-2.10,-1.58) rectangle (3.38,2.22);
    \draw[subgray!75,line width=0.7pt] (-3.38,-1.58) rectangle (2.15,2.22);
    \draw[amberink!80,densely dashed,line width=0.75pt] (-2.10,-1.58) rectangle (3.38,2.22);

    \fill[pinred!20] (-3.00,-0.46) rectangle (-2.50,0.04);
    \draw[pinred,line width=0.8pt] (-3.00,-0.46) rectangle (-2.50,0.04);
    \fill[pinred] (-2.75,-0.21) circle (1.6pt);
    \node[font=\fontsize{4.9pt}{5.8pt}\selectfont,text=pinred,align=center,below=2pt]
      at (-2.75,-0.46) {bad cluster\\of $u$};

    \fill[pinred!16] (2.52,0.22) rectangle (3.02,0.72);
    \draw[pinred,densely dashed,line width=0.7pt] (2.52,0.22) rectangle (3.02,0.72);
    \fill[pinred] (2.77,0.47) circle (1.6pt);
    \node[font=\fontsize{4.9pt}{5.8pt}\selectfont,text=pinred,align=center,above=2pt]
      at (2.77,0.72) {bad cluster\\of $v$};

    \fill[tealfill,fill opacity=0.90] (0.55,0.45) rectangle (1.45,1.35);
    \draw[tealink,line width=0.95pt] (0.55,0.45) rectangle (1.45,1.35);
    \fill[tealink] (1.00,0.90) circle (1.8pt);
    \node[font=\fontsize{5.4pt}{6.4pt}\selectfont\bfseries,text=tealink,above=2pt]
      at (0.95,1.35) {$\mathrm{shift}(u) + [-B, B]^d$};

    \fill[amberfill,fill opacity=0.90] (-1.40,-0.92) rectangle (-0.50,-0.02);
    \draw[amberink,line width=0.95pt] (-1.40,-0.92) rectangle (-0.50,-0.02);
    \fill[amberink] (-0.95,-0.47) circle (1.8pt);
    \node[font=\fontsize{5.4pt}{6.4pt}\selectfont\bfseries,text=amberink,below=2pt]
      at (-0.95,-0.92) {$\mathrm{shift}(v) + [-B, B]^d$};

    \draw[wireblue,line width=1.25pt,->] (1.00,0.90) -- (1.00,-0.47);
    \draw[wireblue,line width=1.25pt,->] (1.00,-0.47) -- (-0.95,-0.47);
    \fill[wireblue] (1.00,-0.47) circle (1.8pt);

    \node[font=\fontsize{5.2pt}{6.1pt}\selectfont,text=wireblue,left=2pt,
          fill=white,fill opacity=0.92,text opacity=1,inner sep=0.8pt]
      at (0.97,0.16) {$w_0 = \mathrm{shift}(u)_0$};
    \node[font=\fontsize{5.2pt}{6.1pt}\selectfont,text=wireblue,below=3pt,
          fill=white,fill opacity=0.92,text opacity=1,inner sep=0.8pt]
      at (0.35,-0.50) {$w_k = \mathrm{shift}(v)_k$};

    \node[font=\fontsize{5.5pt}{6.5pt}\selectfont,text=subgray,anchor=north west,
          fill=white,fill opacity=0.90,text opacity=1,inner sep=1.1pt]
      at (-3.30,2.14) {$\mathrm{reg}(u)$};

    \node[font=\fontsize{5.5pt}{6.5pt}\selectfont,text=amberink,anchor=north east,
          fill=white,fill opacity=0.90,text opacity=1,inner sep=1.1pt]
      at (3.30,2.14) {$\mathrm{reg}(v)$};

    \node[font=\fontsize{5.5pt}{6.5pt}\selectfont,text=linknavy,
          fill=slatefill!70,draw=linknavy!35,rounded corners=1.5pt,inner sep=2.2pt]
      at (0.0,-2.02) {$(2B+1)^d \ge 81^4 (320 B)^2 \;\Longrightarrow\; \text{gain} \le \frac{1}{16}$};
  \end{scope}
\end{scope}
\draw[subgray!70,line width=0.65pt] (8.20,0.05) rectangle (15.45,5.15);
\end{tikzpicture}
\caption{Geometric mechanisms in dimensions $d \in \{3, 4\}$. \textbf{(a)}~Inside a clear level-$0$ block ($\le 5$ obstacles in $\mathrm{cube}(u, 16)$), pigeonhole yields an obstacle-free concentric shell $r \in [4, 9]$ and, because $2d \ge 6$, an obstacle-free axial ray from any nearby free site $y$ to that shell, followed by a two-face path along the shell to $\mathrm{peak}(u, r)$. \textbf{(b)}~For clear adjacent level-$(j+1)$ blocks $u$ and $v$, all failed level-$j$ children inside each parent region have diameter at most $256 \ll B$. Shifting each averaging cube by $\pm 2B$ in every coordinate keeps the entire cube inside $\mathrm{reg}(u) \cap \mathrm{reg}(v)$ and disjoint from the corresponding bad cluster along at least one coordinate on each face of the two-face path connecting $\mathrm{shift}(u)$ to $\mathrm{shift}(v)$.}
\label{fig:multiscale}
\end{figure}

\begin{lemma}[Level-$0$ difference bound]\label{lem:base-diff}
Assume $3 \le d \le 4$ and $N > 32$. If $u, v \in \Z^d$ satisfy $\norm{u - v}_\infty \le 1$ and both $\mathrm{Clear}_0(O, u)$ and $\mathrm{Clear}_0(O, v)$ hold, then
\begin{equation}\label{eq:base-diff}
  \bigl\lvert f\bigl(\mathrm{proj}(\mathrm{pick}(O, u))\bigr) - f\bigl(\mathrm{proj}(\mathrm{pick}(O, v))\bigr) \bigr\rvert
  \le 256\,\sqrt{\mathrm{atBlock}_0(u)}.
\end{equation}
\end{lemma}

\begin{proof}
Because $\mathrm{Clear}_0(O, u)$ holds and $N > 32$, the map $\mathrm{proj}$ is injective on $\mathrm{cube}(u, 16)$ and at most $5$ points of $\mathrm{cube}(u, 16)$ map into $O$. By the pigeonhole principle, out of any family of at least $6$ pairwise disjoint subsets of $\mathrm{cube}(u, 16)$, at least one subset is completely disjoint from $\mathrm{proj}^{-1}(O)$ (Figure~\ref{fig:multiscale}(a)).

Applying this three times gives: (i) among the $3^d \ge 27 \ge 6$ points of $\mathrm{cube}(u, 1)$, at least one is free, so $\norm{u - \mathrm{pick}(O, u)}_\infty \le 1$ and $\mathrm{proj}(\mathrm{pick}(O, u)) \notin O$ (and likewise for $v$, so $\norm{u - \mathrm{pick}(O, v)}_\infty \le 2$); (ii) among the $6$ concentric $\ell^\infty$-shells $\mathrm{Shell}(u, r) = \{z \in \Z^d : \norm{u - z}_\infty = r\}$ for $r \in \{4, 5, 6, 7, 8, 9\}$, at least one shell $r$ is completely obstacle-free; (iii) for any free point $y$ with $\norm{u - y}_\infty \le 2$, the $2d \ge 6$ open axial rays leaving $y$ along $\pm e_i$ are pairwise disjoint, so at least one ray is completely obstacle-free inside $\mathrm{cube}(u, 16)$.

Follow that clean ray from $y$ until it hits $\mathrm{Shell}(u, r)$ at a point $z$; all points on the axis-aligned segment from $y$ to $z$ lie in $\mathrm{cube}(u, r) \subseteq \mathrm{cube}(u, 16)$ and are free, with $\norm{y - z}_\infty \le 2 + r \le 18$. Every free edge inside $\mathrm{cube}(u, 20)$ has squared difference at most $\mathrm{charge}_O(f; \mathrm{proj}(u), 20) = \mathrm{atBlock}_0(u)$, so walking from $y$ to $z$ changes $f \circ \mathrm{proj}$ by at most $18\sqrt{\mathrm{atBlock}_0(u)}$. Next, let $\mathrm{peak}(u, r) = u + (r, \dots, r) \in \mathrm{Shell}(u, r)$. Since $z \in \mathrm{Shell}(u, r)$, some coordinate $i$ has $\abs{u_i - z_i} = r$; choosing any axis $k \ne i$, every $w \in \mathrm{Box}(z, \mathrm{peak}(u, r))$ satisfying $w_i = z_i$ or $w_k = u_k + r$ lies in $\mathrm{Shell}(u, r)$ and is therefore free. Since $\norm{z - \mathrm{peak}(u, r)}_\infty \le 2r \le 18$, the two-face bound~\eqref{eq:two-face} gives
\[
  \abs{f(\mathrm{proj}(y)) - f(\mathrm{proj}(\mathrm{peak}(u, r)))}
  \le (18 + 18 d)\sqrt{\mathrm{atBlock}_0(u)} \le 128\sqrt{\mathrm{atBlock}_0(u)},
\]
using $d \le 4$. Applying this to $y = \mathrm{pick}(O, u)$ and $y = \mathrm{pick}(O, v)$ and using the triangle inequality yields~\eqref{eq:base-diff}.
\end{proof}

To construct coarse values at higher scales $j \ge 1$, fix $O \subseteq X$ and define for each $j \in \Nat$ and $u \in \Z^d$ a \emph{pivot} $\mathrm{piv}_j(u) \in \Z^d$: if there exists a failed child $w \in \mathrm{reg}(u)$ with $\neg \mathrm{Clear}_j(O, w)$, pick one such $w$ as $\mathrm{piv}_j(u)$; otherwise set $\mathrm{piv}_j(u) = B u$. Define the shifted center $\mathrm{shift}_j(u) \in \Z^d$ coordinatewise by
\[
  \mathrm{shift}_j(u)_i = \begin{cases}
    (B u)_i + 2 B & \text{if } \mathrm{piv}_j(u)_i \le (B u)_i, \\
    (B u)_i - 2 B & \text{if } \mathrm{piv}_j(u)_i > (B u)_i.
  \end{cases}
\]
Now define the multiscale values $v_j : \Z^d \to \R$ recursively by
\[
  v_0(u) = f\bigl(\mathrm{proj}(\mathrm{pick}(O, u))\bigr), \qquad
  v_{j+1}(u) = \frac{1}{\abs{\mathrm{cube}(0, B)}} \sum_{z \in \mathrm{cube}(0, B)} v_j\bigl(\mathrm{shift}_j(u) + z\bigr).
\]
Clearly, if $f$ is $[0, 1]$-valued, then every $v_j$ is $[0, 1]$-valued.

\begin{proposition}[Multiscale gradient contraction]\label{prop:decay}
Assume $3 \le d \le 4$,~\eqref{eq:range-ok}, and the scale-ratio bound
\begin{equation}\label{eq:ample}
  B \ge 81^4 \cdot 320^2.
\end{equation}
Then for every $0 \le j \le H$ and all $u, v \in \Z^d$ with $\norm{u - v}_\infty \le 1$ such that both $\mathrm{Clear}_j(O, u)$ and $\mathrm{Clear}_j(O, v)$ hold,
\begin{equation}\label{eq:decay}
  \abs{v_j(u) - v_j(v)} \le 256 \cdot 16^{-j} \sqrt{\mathrm{atBlock}_j(u)}.
\end{equation}
\end{proposition}

\begin{proof}
We proceed by induction on $j \le H$. The base case $j = 0$ is Lemma~\ref{lem:base-diff} (since $N \ge 1000 > 32$).

Assume~\eqref{eq:decay} holds at level $j$, and suppose $j + 1 \le H$ with $\mathrm{Clear}_{j+1}(O, u)$, $\mathrm{Clear}_{j+1}(O, v)$, and $\norm{u - v}_\infty \le 1$. First, for any $w \in \Z^d$ with $w + \mathrm{cube}(0, B) \subseteq \mathrm{reg}(u)$ and any $x \in X$, at most $81^4$ translates $z \in \mathrm{cube}(0, B)$ satisfy $\dist(\mathrm{proj}(B^j(w + z)), x) \le 20 B^j$. Indeed, if $z_1, z_2$ both satisfy this bound, then $\norm{B^j(w+z_1) - B^j(w+z_2)}_\infty \le 2 B^{j+1}$ while $2(2 B^{j+1}) < 1000 B^{j+1} \le N$, so local isometry of $\mathrm{proj}$ gives $\norm{z_1 - z_2}_\infty \le 40$. Thus all such $z$ lie in a single cube of radius $40$, whose cardinality is at most $81^d \le 81^4$. Moreover, $8 B^{j+1} + 20 B^j \le 20 B^{j+1}$, so summing the local charges over $z \in \mathrm{cube}(0, B)$ counts each edge at most $81^4$ times:
\begin{equation}\label{eq:block-sum}
  \sum_{z \in \mathrm{cube}(0, B)} \mathrm{atBlock}_j(w + z) \le 81^4\,\mathrm{atBlock}_{j+1}(u).
\end{equation}

Next, consider the slide average $g(w) = \abs{\mathrm{cube}(0, B)}^{-1}\sum_{z \in \mathrm{cube}(0, B)} v_j(w + z)$. Whenever $w$ and $w + e_r$ both have the property that $w + z, w + e_r + z \in \mathrm{reg}(u)$ are level-$j$ clear for all $z \in \mathrm{cube}(0, B)$, Cauchy--Schwarz, the induction hypothesis~\eqref{eq:decay}, and~\eqref{eq:block-sum} yield
\begin{align*}
  \abs{g(w) - g(w + e_r)}^2
  &\le \frac{1}{\abs{\mathrm{cube}(0, B)}} \sum_{z \in \mathrm{cube}(0, B)} \abs{v_j(w + z) - v_j(w + e_r + z)}^2 \\
  &\le \frac{(256 \cdot 16^{-j})^2 \cdot 81^4}{\abs{\mathrm{cube}(0, B)}}\,\mathrm{atBlock}_{j+1}(u).
\end{align*}
Here $d \ge 3$ and~\eqref{eq:ample} enter decisively:
\[
  \abs{\mathrm{cube}(0, B)} = (2B + 1)^d \ge B^3 \ge \bigl(81^4 \cdot 320^2\bigr) B^2 = 81^4 (320 B)^2,
\]
whence $\abs{g(w) - g(w + e_r)} \le (256 \cdot 16^{-j}) \sqrt{\mathrm{atBlock}_{j+1}(u)} / (320 B)$.

Finally, we connect $\mathrm{shift}_j(u)$ to $\mathrm{shift}_j(v)$ via the two-face bound~\eqref{eq:two-face} (Figure~\ref{fig:multiscale}(b)). Since $\mathrm{Clear}_{j+1}(O, u)$ holds, every failed child $w' \in \mathrm{reg}(u)$ lies within $\ell^\infty$-distance $256$ of $\mathrm{piv}_j(u)$. For every coordinate $i$ and every $z \in \mathrm{cube}(0, B)$, by construction of $\mathrm{shift}_j(u)$ we have $\abs{(\mathrm{shift}_j(u) + z)_i - \mathrm{piv}_j(u)_i} \ge 2 B - B = B > 256$, so $(\mathrm{shift}_j(u) + z)_i \ne w'_i$. The same holds for $v$. Because $\norm{\mathrm{shift}_j(u) - B u}_\infty \le 2B$ and $\norm{B u - B v}_\infty \le B$, we have $\norm{\mathrm{shift}_j(u) - \mathrm{shift}_j(v)}_\infty \le 5 B$, and every $w \in \mathrm{Box}(\mathrm{shift}_j(u), \mathrm{shift}_j(v))$ satisfies $w + \mathrm{cube}(0, B) \subseteq \mathrm{reg}(u) \cap \mathrm{reg}(v)$. Pick coordinate $i = 0$ and any $k \ne 0$: on the face $\{w_0 = \mathrm{shift}_j(u)_0\}$ every translate $w + z$ avoids all failed children of $u$, while on the face $\{w_k = \mathrm{shift}_j(v)_k\}$ every translate $w + z$ avoids all failed children of $v$. Thus every point on both faces has all translates $w + z$ clear and inside $\mathrm{reg}(u)$. Applying~\eqref{eq:two-face} with $M = 5 B$ and $d \le 4$ gives
\begin{align*}
  \abs{v_{j+1}(u) - v_{j+1}(v)}
  &= \abs{g(\mathrm{shift}_j(u)) - g(\mathrm{shift}_j(v))} \\
  &\le d \cdot (5 B) \cdot \frac{256 \cdot 16^{-j}}{320 B}\sqrt{\mathrm{atBlock}_{j+1}(u)}
   \le 256 \cdot 16^{-(j+1)} \sqrt{\mathrm{atBlock}_{j+1}(u)},
\end{align*}
completing the induction.
\end{proof}

\subsection{Summing the oscillations}\label{subsec:wide-sum}

We now connect every free point near a regular center up to the single common top-level value $z = v_H(0) \in [0, 1]$ and sum the squared oscillations over any wide set $A \in \mathcal W$.

For $R \in \Nat$, $x \in X$, and $0 \le j \le H$, set the patch charge and oscillation weight
\[
  \mathrm{patch}_j(x) = \mathrm{charge}_O(f; x, R + 30000 B \cdot B^j), \qquad
  \Lambda(B) = 4 \cdot (3000 B) \cdot 256,
\]
\[
  \mathrm{osc}(x) = \sum_{j=0}^{H} \Lambda(B)\,16^{-j}\sqrt{\mathrm{patch}_j(x)},
\]
and for any exponent $\kappa \in \Nat$ define the volume-independent energy budget
\begin{equation}\label{eq:budget-def}
  \mathrm{budget}(B, \kappa) = 4\,\Lambda(B)^2 \cdot 6 \cdot 8^{\kappa + 2}.
\end{equation}

\begin{theorem}[Common top-level comparison and wide-set summation]\label{thm:osc-sum}
Assume $3 \le d \le 4$,~\eqref{eq:range-ok}, and~\eqref{eq:ample}, and let $R = B^\kappa \le N$ for some $\kappa \in \Nat$. For every obstacle set $O \subseteq X$ and every $[0, 1]$-valued function $f : X \to [0, 1]$, the common value $z = v_H(0) \in [0, 1]$ and nonnegative weights $a(x) = \mathrm{osc}(x)$ satisfy:
\begin{enumerate}
  \item for every regular $x \in X$ and every $y \in X \setminus O$ with $\dist(x, y) \le R$, $\abs{f(y) - z} \le \mathrm{osc}(x)$;
  \item for every wide set $A \in \mathcal W$, $\sum_{x \in A} \mathrm{osc}(x)^2 \le \mathrm{budget}(B, \kappa)\,\cE_O(f)$.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), fix a regular center $x \in X$ and $y \notin O$ with $\dist(x, y) \le R$. Lift $y$ to $\tilde y \in \Z^d$ with $\mathrm{proj}(\tilde y) = y$ and $\norm{\mathrm{root}(x) - \tilde y}_\infty \le R$, and define the scale-$j$ anchor $a_j = \lfloor \tilde y / B^j \rfloor \in \Z^d$. Since $\mathrm{proj}(\tilde y) \notin O$, we have $v_0(a_0) = v_0(\tilde y) = f(y)$.

At any scale $0 \le j \le H$ and any $w \in \Z^d$ with $\norm{a_j - w}_\infty \le 3000 B$, we have
\[
  \norm{\mathrm{root}(x) - B^j w}_\infty
  \le R + B^j + 3000 B \cdot B^j \le R + 10000 B \cdot B^j,
\]
so regularity of $x$ guarantees $\mathrm{Clear}_j(O, w)$, and $\dist(x, \mathrm{proj}(B^j w)) + 20 B^j \le R + 30000 B \cdot B^j$, giving $\mathrm{atBlock}_j(w) \le \mathrm{patch}_j(x)$. By Proposition~\ref{prop:decay} and walking along the $d \le 4$ coordinate axes inside $\mathrm{Box}(a_j, v)$, every $v \in \Z^d$ with $\norm{a_j - v}_\infty \le 3000 B$ obeys
\begin{equation}\label{eq:anchor-compare}
  \abs{v_j(a_j) - v_j(v)} \le 4 \cdot (3000 B) \cdot 256 \cdot 16^{-j}\sqrt{\mathrm{patch}_j(x)}
  = \Lambda(B)\,16^{-j}\sqrt{\mathrm{patch}_j(x)}.
\end{equation}
For each $0 \le j < H$, we have $\norm{a_j - B a_{j+1}}_\infty \le 2 B$, and every $z' \in \mathrm{cube}(0, B)$ satisfies $\norm{B a_{j+1} - (\mathrm{shift}_j(a_{j+1}) + z')}_\infty \le 3 B$, so $\norm{a_j - (\mathrm{shift}_j(a_{j+1}) + z')}_\infty \le 5 B \le 3000 B$. Averaging~\eqref{eq:anchor-compare} over $z' \in \mathrm{cube}(0, B)$ gives $\abs{v_j(a_j) - v_{j+1}(a_{j+1})} \le \Lambda(B)\,16^{-j}\sqrt{\mathrm{patch}_j(x)}$. Finally, at the top scale $H$, using $R \le N < 1000 B^{H+1}$ and $\norm{\mathrm{root}(x)}_\infty \le N$ gives
\[
  \norm{B^H a_H - 0}_\infty \le B^H + R + N < 3000 B^{H+1},
\]
so $\norm{a_H - 0}_\infty \le 3000 B$, and~\eqref{eq:anchor-compare} gives $\abs{v_H(a_H) - v_H(0)} \le \Lambda(B)\,16^{-H}\sqrt{\mathrm{patch}_H(x)}$. Telescoping from $j = 0$ to $H$ proves~(1).

For~(2), Cauchy--Schwarz with weights $4^{-j}$ and $4^{-j}\sqrt{\mathrm{patch}_j(x)}$ (using $\sum_{j=0}^H 16^{-j} \le 2$) gives
\[
  \mathrm{osc}(x)^2 \le 2\,\Lambda(B)^2 \sum_{j=0}^{H} 16^{-j}\,\mathrm{patch}_j(x).
\]
Since $R = B^\kappa$ and $B \ge 100000$, we have $B^\kappa + 30000 B \cdot B^j \le (1 + 30000 B) B^{\kappa + j} \le B^{\kappa + 2 + j}$. For any wide set $A \in \mathcal W$ and any edge $e \in \cE$, the number of $x \in A$ with $\dist(x, e_-) \le B^{\kappa + 2 + j}$ is at most $6 \cdot 8^{\kappa + 2 + j}$. Summing over $x \in A$ therefore yields
\[
  \sum_{x \in A} 16^{-j}\,\mathrm{patch}_j(x)
  \le 16^{-j} \cdot 6 \cdot 8^{\kappa + 2 + j}\,\cE_O(f)
  = 2^{-j} \cdot 6 \cdot 8^{\kappa + 2}\,\cE_O(f).
\]
Summing $j = 0, \dots, H$ using $\sum_{j=0}^H 2^{-j} \le 2$ gives $\sum_{x \in A} \mathrm{osc}(x)^2 \le 4\,\Lambda(B)^2 \cdot 6 \cdot 8^{\kappa + 2}\,\cE_O(f) = \mathrm{budget}(B, \kappa)\,\cE_O(f)$.
\end{proof}

\subsection{Concentration and sparsity for large volumes}\label{subsec:fitting}

A \emph{global profile} for scale ratio $B \ge 100000$ consists of bootstrap levels $a = (p, \delta, m_*)$, a horizon $H_{\mathrm{hor}} = (u, R, \beta, \varepsilon)$, and an exponent $\kappa \in \Nat$ satisfying~\eqref{eq:ample}, $R = B^\kappa$, $\mathrm{budget}(B, \kappa) \le \beta$, $\mathrm{int}(B, p) \le 1/2$, $\mathrm{risk}(B, R, p) \le \varepsilon$, and $\mathrm{err}(H_{\mathrm{hor}}) \le \delta / 8$.

\begin{proposition}[Spatial fitting at all sufficiently large side lengths]\label{prop:fits}
Let $d \in \{3, 4\}$ and let $(B, a, H_{\mathrm{hor}}, \kappa)$ be a global profile. Then for all sufficiently large $L \in \Nat$, with $N = L + 3$, there exists $H \in \Nat$ satisfying~\eqref{eq:range-ok} and $R \le N$ such that the spatial structure $D = (\mathcal S, \mathcal W, \mathrm{bad})$ constructed in Sections~\ref{subsec:witness-trees}--\ref{subsec:wide-sum} on the periodic torus $V_{d,L}$ fits $a$.
\end{proposition}

\begin{proof}
Define the profile constants
\[
  \mu_a = \frac{1024 \cdot 24}{\delta} + \nu_0 + m_* > 0, \qquad
  \mathrm{cap}_a(H) = \mu_a\,2^H, \qquad
  \mathrm{tol}_a = \min\!\left(\frac{\delta^{m_*}}{2},\ \frac{\delta}{32}\right) > 0.
\]
Choose an integer $M \ge m_*$ large enough that $2\mu_a \le M$ and $\mu_a^2 \cdot 5^4 / \mathrm{tol}_a \le M$. For every $L \ge R + 1000 B^{2M}$, set $N = L + 3 \ge R$ and $H = \lfloor \log_B(\lfloor N / 1000 \rfloor) \rfloor \ge 2 M$. Then~\eqref{eq:range-ok} holds automatically, and setting $k = \lfloor H / 2 \rfloor \ge M$ gives $2k \le H \le 2k + 1$ together with $2^k > k \ge M$, whence
\begin{equation}\label{eq:room}
  m_* \le 6 \cdot 2^k, \qquad
  2\mu_a \le 2^k, \qquad
  \mu_a^2 \cdot 5^4 \le \mathrm{tol}_a\,2^k.
\end{equation}

\begin{itemize}
  \item \emph{Volume and capacity.} By~\eqref{eq:range-ok} and $d \ge 3$, $\abs{X} = N^d \ge B^{3 H}$. By~\eqref{eq:room} and $2 \le B$, $2\,\mathrm{cap}_a(H) \le 2^{k + H} \le B^{3H} \le \abs{X}$ and $2\,\mathrm{cap}_a(H) \le 2^{3k + 1} \le 6 \cdot 8^k$. In particular $\nu_0 \le \mathrm{cap}_a(H) < \abs{X}$. Moreover, since $\mathrm{diam}(X) \le 2N < 2000 B^{H+1} \le B^{H+2}$, every $T \in \mathcal S$ satisfies $\abs{T} = \abs{T \cap B(x_0, B^{H+2})} \le 6 \cdot 2^{H+2} = 24 \cdot 2^H$. Hence for every $\rho \ge \delta$, $K(\abs{T}, \rho) \le 1024 \cdot 24 \cdot 2^H / \delta \le \mathrm{cap}_a(H)$, giving $2 K(\abs{T}, \delta) \le 2\,\mathrm{cap}_a(H) \le \abs{X}$.
  \item \emph{Pair-collision factor.} Set $\mathrm{pf}(k) = (4 B^k + 1)^d / \abs{X}$. Since $d \le 4$ and $2k \le H$, we have $(4 B^k + 1)^d \le (5 B^k)^4 \le 5^4 B^{2H}$. Using $2^k (2^H)^2 \le 8^H \le B^H$,~\eqref{eq:room}, and $\abs{X} \ge B^{3H}$, we obtain for every $0 \le K \le \mathrm{cap}_a(H)$,
  \begin{equation}\label{eq:room-error}
    K^2\,\mathrm{pf}(k) \le \mathrm{cap}_a(H)^2\,\frac{5^4 B^{2H}}{B^{3H}}
    = \bigl(\mu_a^2 \cdot 5^4\bigr)\,\frac{(2^H)^2}{B^H}
    \le \mathrm{tol}_a\,\frac{2^k (2^H)^2}{B^H} \le \mathrm{tol}_a.
  \end{equation}
  \item \emph{Separation implies sparsity.} If a set $A \subseteq X$ satisfies $\abs{A} \le 6 b^k$ and $\dist(x, y) > 2 B^k$ for all distinct $x, y \in A$, then $A$ is $(B, b)$-sparse: for $j \ge k$, $\abs{A \cap B(x, B^j)} \le \abs{A} \le 6 b^j$, while for $j \le k$ every ball of radius $B^j$ has diameter at most $2 B^k$ and thus meets $A$ in at most $1 \le 6 b^j$ point.
  \item \emph{Few exceptions~\eqref{eq:few-exceptions}.} For $m_*$ independent uniform draws $f : \{1, \dots, m_*\} \to X$, if $\dist(f(r), f(s)) > 2 B^k$ for all $r \ne s$, then $f$ is injective and $\mathrm{im}(f)$ has size $m_* \le 6 \cdot 2^k$ and is therefore eligible. For each pair $r \ne s$, conditioning on $f(r)$ gives $\Pr(\dist(f(r), f(s)) \le 2 B^k \mid f(r)) = \abs{B(f(r), 2 B^k)}/\abs{X} \le \mathrm{pf}(k)$, so unconditionally $\Pr(\dist(f(r), f(s)) \le 2 B^k) \le \mathrm{pf}(k)$. Summing over the at most $m_*^2$ ordered pairs of distinct indices $r \ne s$ and applying~\eqref{eq:room-error} at $K = m_* \le \mathrm{cap}_a(H)$ yields $\Pr(\mathrm{im}(f) \text{ not eligible}) \le m_*^2\,\mathrm{pf}(k) \le \mathrm{tol}_a \le \delta^{m_*} / 2$.
  \item \emph{Rare bad centers and spatial bounds.} These follow immediately from Proposition~\ref{prop:witness-risk}(3), Theorem~\ref{thm:osc-sum}, and the profile inequalities.
  \item \emph{Typical failure fields.} Fix nonempty $T \in \mathcal S$ and $\rho \in [\delta, p]$, and set $K = K(\abs{T}, \rho) \le \mathrm{cap}_a(H) \le \abs{X}$. For an independent Bernoulli subset $F \subseteq X$ of density $q_F = K / \abs{X}$, we have $\E[\abs{F}] = K$ and $\E[\abs{F}^2] \le K(K + 1)$, hence $\operatorname{Var}(\abs{F}) \le K$. Because $x \notin [K/2, 2K]$ implies $K^2 \le 4(x - K)^2$, Chebyshev's inequality gives
  \[
    \Pr\bigl(\abs{F} < K/2 \text{ or } \abs{F} > 2K\bigr) \le \frac{4}{K}.
  \]
  Next, a union bound over $T$ gives $\Pr(F \cap T \ne \varnothing) \le \abs{T} q_F \le K^2 / \abs{X} \le K^2\,\mathrm{pf}(k)$ (since $\abs{T} \le K$), and a union bound over ordered pairs $(x, y)$ with $0 < \dist(x, y) \le 2 B^k$ gives $\Pr(\exists x \ne y \in F,\; \dist(x, y) \le 2 B^k) \le \abs{X}\,(4 B^k + 1)^d q_F^2 = K^2\,\mathrm{pf}(k)$. Whenever $\abs{F} \le 2K \le 6 \cdot 8^k$ and $F$ is $(2 B^k)$-separated, we have $F \in \mathcal W$. Combining these three failure events and invoking~\eqref{eq:room-error} gives
  \[
    \Pr\bigl(\neg \mathrm{failureOK}(T, K, F)\bigr)
    \le \frac{4}{K} + 2 K^2\,\mathrm{pf}(k)
    \le \frac{4}{K} + 2\,\mathrm{tol}_a
    \le \frac{4}{K} + \frac{\delta}{16}. \qedhere
  \]
\end{itemize}
\end{proof}

\section{Continuous-time limit and main theorems}\label{sec:assembly}

We now instantiate a single global parameter profile, couple equal-bin Bernoulli circuit meshes directly to the continuous-time Poisson clock space of Section~\ref{sec:clocks}, pass to the continuous-time limit at fixed $(s, L)$, and assemble Theorem~\ref{thm:main} and Corollary~\ref{cor:largest}.

\subsection{Choice of global parameters}\label{subsec:profile}

\begin{lemma}[Existence of a global profile]\label{lem:profile}
There exist an integer $B \ge 100000$ and a global profile $(B, a, H_{\mathrm{hor}}, \kappa)$ satisfying all hypotheses of Section~\ref{subsec:fitting}.
\end{lemma}

\begin{proof}
Set
\[
  B = \max\bigl(100000,\ 81^4 \cdot 320^2,\ 8^{111}\bigr),
\]
so $B \ge 100000$,~\eqref{eq:ample} holds, and $8^{111} \le B$. Write $A_B = 2\,\Gamma(B)^2$ and pick a positive integer $k$ strictly larger than $\max(4096,\, \mathrm{budget}(B, 0),\, A_B,\, \mathrm{win}(B)\,A_B)$. Set $t = B^k$. Because $B \ge 2$, we have $t = B^k \ge 2^k > k$, so $t$ strictly dominates all four quantities above; in particular $t \ge 4096$.

Define
\[
  p = t^{-100}, \quad \delta = t^{-104}, \quad
  u = t^{110}, \quad \kappa = 111 k, \quad R = B^{111 k} = t^{111}, \quad
  \beta = t^2, \quad \varepsilon = t^{-110},
\]
and choose an integer $m_* \ge 1$ large enough that $2 \cdot 2^{-m_*} < \delta / 8$. Every required inequality follows by direct exponent arithmetic from $t \ge 4096$:
\begin{itemize}
  \item $4096\,\delta = 4096\,t^{-104} \le t^4 t^{-104} = p < 1$, and $512\,u = 512\,t^{110} \le t \cdot t^{110} = R$;
  \item since $8^{111} \le B$, we have $8^{111 k} \le B^k = t$, so by~\eqref{eq:budget-def},
  \[
    \mathrm{budget}(B, 111 k) = \mathrm{budget}(B, 0)\,8^{111 k} \le t \cdot t = t^2 = \beta;
  \]
  \item $\mathrm{int}(B, p) = \Gamma(B)^2 t^{-600} = \frac{1}{2} A_B t^{-600} \le \frac{1}{2} t \cdot t^{-600} \le \frac{1}{2}$;
  \item $\mathrm{risk}(B, R, p) = \mathrm{win}(B)\,t^{444}\,A_B\,t^{-600} \le t \cdot t^{-156} \le t^{46} t^{-156} = t^{-110} = \varepsilon$;
  \item finally, since $8(40 t^2 + 12) \le 416 t^2 \le t^4 t^2 = t^6$,
  \[
    \mathrm{err}(H_{\mathrm{hor}})
    = \frac{40 t^2}{t^{110}} + 6\left(\frac{1}{t^{110}} + \frac{1}{t^{110}}\right)
    = \frac{40 t^2 + 12}{t^{110}}
    \le \frac{t^{-104}}{8} = \frac{\delta}{8}. \qedhere
  \]
\end{itemize}
\end{proof}

\subsection{The mesh limit}\label{subsec:mesh-limit}

Fix $d \in \{3, 4\}$, $s > 0$, $L \in \Nat$, and an integer mesh parameter $h \in \Nat$. Recall from Section~\ref{sec:clocks} that $\Prb_{d,s}$ partitions $[0, s]$ into $M_s = \lceil 16 s \rceil_+ + 1$ layers, each with mean ring count $\tau_s = s / M_s$ per bond. Subdivide the unit interval $[0, 1]$ of relative timestamps within each layer into $h + 1$ equal bins via
\[
  \mathrm{bin}_h(t) = \min\bigl(\lfloor (h + 1) t \rfloor,\ h\bigr) \in \{0, \dots, h\},
\]
assigning the single endpoint $t = 1$ to the final bin $h$. Each bin preimage $\mathrm{bin}_h^{-1}(\{r\})$ satisfies $[r/(h+1), (r+1)/(h+1)) \subseteq \mathrm{bin}_h^{-1}(\{r\}) \subseteq [r/(h+1), (r+1)/(h+1)]$ and therefore has Lebesgue measure exactly $1/(h + 1)$.

Define the finite switch index set $I_h = \{0, \dots, M_s - 1\} \times E_{d,L} \times \{0, \dots, h\}$. Given a clock sample $\omega \in \Omega_d$ from Section~\ref{sec:clocks}, define the Bernoulli occupancy bit $b_h(\omega) \in \{0, 1\}^{I_h}$ by setting $b_h(\omega)(i, e, r) = 1$ if bond $e$ has at least one ring in layer $i$ whose relative timestamp falls in bin $r$, and $0$ otherwise. Set
\[
  J_h = M_s(h + 1), \qquad \Delta_h = \frac{s}{J_h}, \qquad \lambda_h = 1 - \ee^{-\Delta_h}.
\]

\begin{lemma}[Exact product law of the equal-bin mesh]\label{lem:mesh-law}
Under $\Prb_{d,s}$, the occupancy bits $(b_h(\omega)(i, e, r))_{(i, e, r) \in I_h}$ are independent Bernoulli random variables with common success probability $\lambda_h = 1 - \ee^{-s / J_h}$.
\end{lemma}

\begin{proof}
For a single bond clock $c = (n, u) \sim \mu_s$ and any measurable $D \subseteq [0, 1]$, the void probability that no realized ring falls in $D$ is
\[
  \mu_s\bigl(\forall k < n,\ u_k \notin D\bigr)
  = \sum_{n=0}^{\infty} \ee^{-\tau_s}\,\frac{\tau_s^n}{n!}\bigl(1 - \operatorname{Leb}(D)\bigr)^n
  = \exp\bigl(-\tau_s \operatorname{Leb}(D)\bigr).
\]
For any disjoint partition into finite bins $r \in \{0, \dots, h\}$ with preimages $D_r = \mathrm{bin}_h^{-1}(\{r\})$ of measure $1/(h+1)$, the event that all bins in a subset $Z$ are empty equals the void event for $\bigsqcup_{r \in Z} D_r$, which has probability $\prod_{r \in Z} \exp(-\tau_s / (h+1)) = \prod_{r \in Z} \ee^{-\Delta_h}$ because $\tau_s / (h+1) = s / J_h = \Delta_h$. By inclusion--exclusion over the set of occupied bins (inducting on the number of occupied bins), every bit pattern on $\{0, \dots, h\}$ has exact product probability $\prod_r \lambda_h^{b_r}(1 - \lambda_h)^{1 - b_r}$. Independence across layers $i$ and bonds $e \in E_{d,L}$ under the product measure $\Prb_{d,s}$ completes the proof.
\end{proof}

Order the finite index set $I_h$ in increasing order of layer $i \in \{0, \dots, M_s - 1\}$, then bin $r \in \{0, \dots, h\}$, and within each bin by a fixed lexicographic order on the torus bonds $E_{d,L}$. This yields a linear schedule $S_h$ on $(I_h, V_{d,L})$ whose bond list consists of $J_h$ copies of this single ordering of $E_{d,L}$. Let $\psi_{h, \omega} \in \operatorname{Sym}(V_{d,L})$ denote its one-period spatial permutation driven by $b_h(\omega)$.

\begin{proposition}[Continuous-time torus lower bound]\label{prop:mesh-limit}
Let $d \in \{3, 4\}$ and let $(B, a, H_{\mathrm{hor}}, \kappa)$ be the global profile of Lemma~\ref{lem:profile}, with horizon parameter $u > 0$ and terminal pin count $\nu_0 = 1024 m_* / \delta$. For every sufficiently large $L \in \Nat$ and every real time $s \ge 8u$,
\begin{equation}\label{eq:physical-lower}
  \pprob(d, s, L) \ge \frac{1}{2\nu_0}.
\end{equation}
\end{proposition}

\begin{proof}
Fix any $L \in \Nat$ large enough that Proposition~\ref{prop:fits} provides a fitting spatial structure $D$ on $(V_{d,L}, E_{d,L})$ for $a$, and fix any real $s \ge 8u$. Notice that $L$ is chosen independently of $s$.

Because $\Delta_h = s / (M_s(h + 1)) \to 0$ as $h \to \infty$, for all sufficiently large $h$ we have $\Delta_h \le \min(u, 1/128)$ and $2\abs{E_{d,L}}\Delta_h \le \delta / 16$. Since $0 < \Delta_h \le 1$, elementary convexity gives $\Delta_h / 2 \le 1 - \ee^{-\Delta_h} = \lambda_h \le \Delta_h$. In particular, $0 < \lambda_h \le 1/128$, $2\abs{E_{d,L}}\lambda_h \le \delta / 16$, and $\lambda_h \le u$. Set $n_h = \lceil u / \lambda_h \rceil \ge 1$. Then
\[
  u \le n_h \lambda_h < u + \lambda_h \le 2 u.
\]
Moreover, using $s \ge 8u$ and $\lambda_h \ge \Delta_h / 2 = s / (2 J_h)$, we obtain
\[
  2 n_h \lambda_h \le 4 u \le \frac{s}{2} \le J_h \lambda_h,
\]
so $2 n_h \le J_h$. By Section~\ref{subsec:circuits}, the linear schedule $S_h$ decomposes every full tour into two disjoint $n_h$-sweep windows and a middle segment. By Lemma~\ref{lem:mesh-law} and Theorem~\ref{thm:one-point}, for all sufficiently large $h$,
\begin{equation}\label{eq:mesh-lower}
  \E_{d,s}\bigl[\pmass(V_{d,L}, \psi_{h, \omega})\bigr] \ge \frac{1}{2\nu_0}.
\end{equation}

Finally, we pass to the limit $h \to \infty$ at fixed $(s, L)$. By Proposition~\ref{prop:stabilization}(2), $\Prb_{d,s}$-almost surely all timestamps in every layer $\omega_i$ ($0 \le i < M_s$) are pairwise distinct. On this full-measure event, each pair of distinct realized timestamps in $\mathrm{ticks}(E_{d,L}, \omega_i)$ is eventually separated by $\mathrm{bin}_h$ as $h \to \infty$; since there are only finitely many such pairs across $0 \le i < M_s$, for all sufficiently large $h$ the map $\mathrm{bin}_h$ is strictly order-preserving on $\mathrm{ticks}(E_{d,L}, \omega_i)$ for every $0 \le i < M_s$. Whenever this holds, sorting the occupied slots of $b_h(\omega)$ in $(i, r, e)$ order recovers the exact chronological edge word of $\omega$ on $E_{d,L}$ without any collisions, so $\psi_{h, \omega}$ agrees with $\pi_{s,L}(\omega)$ on $V_{d,L}$, and thus $\pmass(V_{d,L}, \psi_{h, \omega}) = \pmass(V_{d,L}, \pi_{s,L}(\omega))$. Because $0 \le \pmass(V_{d,L}, \cdot) \le 1$, dominated convergence sends the left-hand side of~\eqref{eq:mesh-lower} to $\pprob(d, s, L)$ as $h \to \infty$, proving~\eqref{eq:physical-lower}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:main} and Corollary~\ref{cor:largest}}\label{subsec:final-proofs}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $d \in \{3, 4\}$ and let $(B, a, H_{\mathrm{hor}}, \kappa)$ be the global profile of Lemma~\ref{lem:profile}. Set $s_0(d) = 8 u > 0$. Fix any real time $s \ge s_0(d)$. Assertions~(1) and~(2) follow directly from Propositions~\ref{prop:clock-law} and~\ref{prop:stabilization}, which hold for every $s > 0$ and $d \le 4$.

For assertion~(3), Proposition~\ref{prop:mesh-limit} yields $\pprob(d, s, L) \ge (2\nu_0)^{-1} > 0$ for all sufficiently large $L \in \Nat$, while $\pprob(d, s, L) \in [0, 1]$ for all $L$. Taking $\liminf_{L \to \infty}$ and applying Proposition~\ref{prop:transfer} yields
\[
  0 < \frac{1}{2\nu_0}
  \le \liminf_{L \to \infty} \pprob(d, s, L)
  = \liminf_{L \to \infty} \E_{d,s}\!\left[\sum_C \left(\frac{\abs{C}}{(L+3)^d}\right)^2\right]
  \le \theta(d, s),
\]
establishing~\eqref{eq:main-chain}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:largest}]
Fix $d \in \{3, 4\}$ and $s \ge s_0(d)$, set $a = \liminf_{L \to \infty} \pprob(d, s, L) > 0$, and take any $\varepsilon \in (0, a/4]$. For each $L \in \Nat$ and $\omega \in \Omega_d$, abbreviate $V = V_{d,L}$ and $\pi = \pi_{s,L}(\omega)$. If $P_{d,s,L}^{(1)}(\omega) \ge \varepsilon$, then $\pmass(V, \pi) \le 1 < \varepsilon + 1$. Otherwise, every site $x \in V$ satisfies $\abs{\Orb_V(\pi, x)} < \varepsilon \abs{V}$, which gives $\pmass(V, \pi) \le \varepsilon$. Pointwise on $\Omega_d$, we therefore have
\[
  \pmass(V, \pi) \le \varepsilon + \1_{\{P_{d,s,L}^{(1)}(\omega) \ge \varepsilon\}}.
\]
Integrating under $\Prb_{d,s}$ yields $\pprob(d, s, L) \le \varepsilon + \Prb_{d,s}(P_{d,s,L}^{(1)} \ge \varepsilon)$. Since the lower limit of $\pprob(d, s, L)$ as $L \to \infty$ equals $a > a/2$, every sufficiently large $L$ satisfies $\pprob(d, s, L) > a/2$, and hence
\[
  \Prb_{d,s}\bigl(P_{d,s,L}^{(1)} \ge \varepsilon\bigr) \ge \pprob(d, s, L) - \varepsilon \ge \frac{a}{2} - \frac{a}{4} = \frac{a}{4}.
\]
Taking $\liminf_{L \to \infty}$ completes the proof.
\end{proof}

\section{Discussion}\label{sec:discussion}

At sufficiently large fixed times, infinite cycles are absent in dimensions one and two and occur with strictly positive probability at the origin in every dimension $d \ge 3$, as follows from the elementary one-dimensional argument, the companion two-dimensional theorem~\cite{Misaki2D}, Theorem~\ref{thm:main}, and the result of Elboim and Sly~\cite{ES}. Theorem~\ref{thm:main} and Corollary~\ref{cor:largest} also yield a macroscopic cycle on periodic tori in dimensions three and four with probability bounded uniformly away from zero.

It is instructive to see why $d = 3$ is the exact threshold of the proof in Section~\ref{sec:spatial}. Dimension $d \ge 3$ enters in two distinct geometric places (as well as in the volume lower bound $N^d \ge B^{3H}$). First, in the level-$0$ escape argument (Lemma~\ref{lem:base-diff}), a clear block admits up to $5$ obstacles in its radius-$16$ box, and escaping from a nearby free vertex to a clean shell requires $2d \ge 6$ disjoint axial rays. Second, and more fundamentally, in the multiscale averaging contraction (Proposition~\ref{prop:decay}), averaging over a cube of side $2B + 1$ divides the squared oscillation by $(2B + 1)^d$, whereas joining two adjacent shifted cubes requires a two-face coordinate path of length $O(B)$. In dimension two, the averaging factor $B^2$ merely cancels the squared path length $O(B^2)$ without providing a contraction; in dimensions $d \ge 3$, the volume $(2B + 1)^d \ge B^3$ provides an extra factor $B^{d - 2} \ge B$ that beats the path length by an arbitrary margin once $B$ is chosen large enough. The upper restriction $d \le 4$ enters through the explicit degree, volume, and witness-probability estimates (in particular, the check-window count scales as $R^d$); we have not optimized these estimates for higher dimensions, where the infinite-volume assertion for $d \ge 5$ is already settled in~\cite[Theorem~1]{ES}.

We highlight three open questions in dimensions three and four:
\begin{enumerate}
  \item \emph{Sharp phase transition.} Does there exist a unique critical time $s_c(d) \in (0, \infty)$ such that $\theta(d, s) = 0$ for $s < s_c(d)$ and $\theta(d, s) > 0$ for $s > s_c(d)$? This is the lattice case of Angel's Conjecture~9~\cite{Angel} (see also~\cite[Conjecture~2]{AK} in three dimensions and~\cite[Sec.~1.2.3]{ES}). Because adding a transposition can split as well as merge cycles, percolation monotonicity yields no monotonicity of $\theta(d, s)$ in $s$. (By contrast, at each fixed $s \ge s_0(d)$, spatial ergodicity and Theorem~\ref{thm:main} already imply almost-sure existence of an infinite cycle somewhere on $\Z^d$, though this consequence is outside the formal verification targets.)
  \item \emph{Higher ranks and the Poisson--Dirichlet limit.} What is the limiting joint law of the ranked cycle fractions $(P_{d,s,L}^{(1)}, P_{d,s,L}^{(2)}, \dots)$ as $L \to \infty$? For interchange started from the identity, the split-and-merge prediction of Goldschmidt, Ueltschi and Windridge~\cite[Sec.~8]{GUW} is formulated in~\cite[Conjectures~1(ii) and~2]{IT}: the limiting macroscopic mass $m(s) = \lim_{k \to \infty} \lim_{L \to \infty} \sum_{i=1}^k \E_{d,s}[P_{d,s,L}^{(i)}]$ should exist, and above the transition the ranked fractions divided by $m(s)$ should converge to the Poisson--Dirichlet law of parameter~$1$ (whereas~\cite[Theorem~1]{IT} treats stationary initial data). For $d \ge 5$, Elboim and Sly discuss the torus prediction in~\cite[Sec.~1.2.1]{ES} and announce macroscopic cycles with Poisson--Dirichlet statistics in two seminar abstracts~\cite{ElboimTalk,SlyTalk}.
  \item \emph{Quantitative thresholds and large-time behavior.} The threshold $s_0 = 8 t^{110}$ in Lemma~\ref{lem:profile} is far above the transition scale observed numerically in three dimensions~\cite{BBBU}. Using edge rate $1/2$ and time $\beta = 2s$, the SauersML preprint~\cite[Theorem~1]{SauersML} states the bound $1 - \theta(d, s) \le (5/(2s))^{10/11}$ for sufficiently large $s$ in our units. Determining the sharp large-$s$ asymptotics of $1 - \theta(d, s)$ and obtaining a realistic upper bound on the onset of macroscopic torus cycles remain open.
\end{enumerate}

\appendix
\section{Formal verification in Lean 4}\label{app:verification}

The accompanying standalone Lean~4.36.0~\cite{Lean4} repository (Mathlib~v4.36.0~\cite{Mathlib}, Lean commit \code{611c117bfaf7b7ae}, Mathlib commit \code{fc4f59e577feb1a4}, distributed under the Apache-2.0 license, publicly available at \url{https://github.com/takkyu2/interchange-3d4d-lean}, and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25551595}) formally proves the seven comparison targets and the auxiliary results used in their proofs from first principles. No external theorem from the probability or mathematical-physics literature is assumed as an axiom, and no numerical simulation or floating-point approximation enters any proof.

\subsection{Architecture and declaration concordance}\label{subsec:concordance}

The specification file \code{Challenge.lean} (271 physical lines, 13,573 bytes) imports only nine pinned \code{Mathlib} submodules, states 40 model definitions in the \code{Toth34} namespace, and places one intentional \code{by sorry} slot at each of seven public comparison targets. The proof entry point \code{Solution.lean} (39 lines) imports no part of \code{Challenge.lean}; it proves all seven targets across 87 implementation modules under \code{Toth34/} (10,535 lines total), starting from an independent copy of the 40 model definitions distributed across \code{Toth34/Cycles.lean}, \code{Model.lean}, \code{Locality.lean}, and \code{Stabilization.lean}. Across the repository there are 93 Lean files, each carrying a \code{module} header, with the longest file (\code{Toth34/Torus.lean}) at 356 physical lines.

Table~\ref{tab:concordance} lists the seven comparator-verified targets in \code{Challenge.lean} and \code{Solution.lean} alongside the corresponding statements in this paper. Several manuscript statements assemble more than one target: Theorem~\ref{thm:main} combines the construction and local-action targets \code{clock_construction} and \code{lattice_action} with \code{cycle_fraction}, \code{finite_to_infinite}, and \code{three_dimensions} (or \code{four_dimensions}), while the all-dimension clock laws and simple torus geometry are proved internally in \code{PeriodLaw}, \code{PeriodWords}, and \code{Torus}. Two minor notational adaptations were made for clarity of exposition: the terminal real mean pin count \texttt{Levels.N\textsubscript{0}} is written $\nu_0$ here to distinguish it from the torus side length $N = L + 3$, and the top multiscale index \code{J} in \code{Toth34/SparseTree.lean}--\code{Fitting.lean} is written $H$ here to distinguish it from the mesh sweep count $J_h$. Note also that in \code{Toth34.cycle_fraction}, negative values of $s \in \R$ truncate the Poisson rate to $0$ via \code{Real.toNNReal}; only strictly positive times $s > 0$ enter the physical theorems.

\begin{table}[htbp]
\centering\footnotesize
\caption{Related Lean targets in \code{Challenge.lean} / \code{Solution.lean} (namespace \code{Toth34}) and the results in this paper.}
\label{tab:concordance}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{3.9cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Manuscript statement & Related Lean target & Primary implementation modules\\
\midrule
Lemma~\ref{lem:cutoff} & \code{pairMass_le_tail} & \code{Cycles}\\
Propositions~\ref{prop:clock-law} \&~\ref{prop:stabilization} ($d \le 4$) & \code{clock_construction} & \code{Model}, \code{PeriodLaw}, \code{PeriodWords}, \code{Torus}, \code{Locality}, \code{Stabilization}, \code{Limits}, \code{Solution}\\
Proposition~\ref{prop:stabilization}(2) & \code{lattice_action} & \code{Locality}, \code{Stabilization}, \code{ClockTimes}, \code{LocalAction}\\
Proposition~\ref{prop:transfer}(1) & \code{cycle_fraction} & \code{Cycles}, \code{Torus}, \code{Bridge}, \code{Fractions}\\
Proposition~\ref{prop:transfer}(2) & \code{finite_to_infinite} & \code{Cycles}, \code{Torus}, \code{Limits}, \code{Bridge}, \code{Solution}\\
Theorem~\ref{thm:main}, existence \& positivity ($d = 3$) & \code{three_dimensions} & \code{PinTest}--\code{RandomTest}, \code{AddPins}--\code{Mass}, \code{Gate}--\code{Windows}, \code{Witness}--\code{Fitting}, \code{Powers}, \code{MeshTime}, \code{Conclusion}, \code{Solution}\\
Theorem~\ref{thm:main}, existence \& positivity ($d = 4$) & \code{four_dimensions} & Same modules specialized at $d = 4$ in \code{Solution}\\
\bottomrule
\end{tabularx}
\end{table}

Outside the submission proof graph, three standalone scripts provide additional checks: \code{scripts/Projection.lean} derives the first-rank lower bound of Corollary~\ref{cor:largest} (using $c = a/4$ in \code{Restated.rank_one} to establish \code{Restated.first_rank_both_dimensions}), the side-length-$N$ restatement, and the orbit and two-site sampling interpretations for injective maps and nonempty finite sets, respectively; \code{scripts/Schur.lean} verifies the matrix Schur-complement and Cramer's-rule identity of Remark~\ref{rem:schur} for arbitrary finite circuits; and \code{scripts/check_examples.py} performs exact integer and rational checks across all $720$ output permutations of three binary switches on six wires with two pin layouts and fixed rational biases ($11{,}520$ states in total), together with three counterexample controls.

\subsection{Local verification summary}\label{subsec:verif-record}

A clean local build on macOS (\code{scripts/verify.sh}) verified all seven target types and the body-for-body agreement of all 40 model definitions across separate Lake environments (\code{scripts/Interface.lean}), and executed \code{Axioms.lean} together with the three diagnostic scripts. The dependency audit covered 2,193 distinct local declarations (including 1,557 theorems and 545 definitions) and found only Lean's three standard axioms \code{[propext, Classical.choice, Quot.sound]} with zero \code{sorry} in any proof module. Dual-kernel replay via \code{lake comparator} (\code{scripts/compare.sh}) confirmed acceptance of all seven targets by both Lean's default kernel and the independent external checker \code{con-ron} (48,429 exported declarations, \texttt{-\/-verified}). The SHA-256 digest of the 93 Lean source files is
\[
  \text{\small\code{988c2298edfe896b5ccc4f5b320cc4241733af9bf9333bf17ba744242487e229}};
\]
complete build logs, timings, static packaging checks, and both the build-time and current 106-input manifest digests are recorded in \code{docs/Verification.md} of the accompanying repository.

\par\medskip\noindent\emph{Scope of verification.}\enspace
The summary above reports local self-assessment rather than hosted registry execution or independent peer review. As with any prose exposition accompanying a formalization, the human-readable proofs in Sections~\ref{sec:intro}--\ref{sec:discussion} have no separate machine certification independent of the Lean proof terms.

\end{document}